\documentclass[11pt,a4paper]{article}
\newcommand{\AuthorName}{Márton Hraboczki}
\newcommand{\PaperDate}{January 1, 2027}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=151mm,textheight=230mm,headheight=15pt,headsep=6mm,footskip=11mm,top=32mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,microtype,fancyhdr,titlesec}
\usepackage{tikz}
\usetikzlibrary{calc,positioning,arrows.meta,decorations.pathreplacing}
\usepackage[font=small,labelfont=bf,format=plain]{caption}
\usepackage[unicode,bookmarksnumbered,hidelinks]{hyperref}
\usepackage{bookmark}
\definecolor{sea}{HTML}{075958}
\definecolor{brick}{HTML}{9C431F}
\definecolor{paper}{HTML}{F1F6F5}
\definecolor{ink}{HTML}{253742}
\hypersetup{pdftitle={Uniform interpolation for distributed knowledge},
 pdfsubject={Uniform interpolation for distributed knowledge},
 pdfkeywords={distributed knowledge, uniform interpolation, modal depth, common knowledge, bisimulation, fixed points},
 pdfauthor={\AuthorName}}
\definecolor{linkink}{HTML}{174965}
\hypersetup{colorlinks=true,allcolors=linkink}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\thepage}}
\fancypagestyle{paper}{\fancyhf{}%
  \fancyhead[C]{\scriptsize Uniform interpolation for distributed knowledge}\fancyfoot[C]{\thepage}}
\titleformat{\section}{\fontsize{14.8}{18}\selectfont\bfseries\raggedright}{\thesection.}{.5em}{}
\titleformat{\subsection}{\fontsize{13}{16}\selectfont\bfseries\raggedright}{\thesubsection.}{.5em}{}
\titlespacing*{\section}{0pt}{31pt plus 4pt minus 3pt}{12pt plus 2pt}
\titlespacing*{\subsection}{0pt}{24pt plus 3pt minus 2pt}{8pt}
\makeatletter
\renewcommand{\l@section}[2]{\par\begingroup\parindent=0pt\parfillskip=0pt\leavevmode
  \hypersetup{linkcolor=black}\@tempdima=22.5pt #1\nobreak\hfill\nobreak\hb@xt@1.55em{\hss #2}\par\endgroup}
\renewcommand{\numberline}[1]{\hb@xt@\@tempdima{\hb@xt@1.45em{\hss\if\relax\detokenize{#1}\relax\else #1.\fi}\hfil}}
\renewcommand{\tableofcontents}{\par\bigskip\begingroup\hypersetup{linkcolor=black}%
  \begin{center}\normalsize\scshape Contents\end{center}\fontsize{10.5}{13.2}\selectfont
  \@starttoc{toc}\endgroup\clearpage}
\makeatother
\setlist{leftmargin=1.8em,topsep=3pt,itemsep=3pt,parsep=0pt}
\newtheoremstyle{journal}{7pt plus 2pt minus 1pt}{7pt plus 2pt minus 1pt}{\itshape}{}{\bfseries}{}{\newline}
 {\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\normalfont\bfseries #3}}
\newtheoremstyle{plainbody}{7pt plus 2pt minus 1pt}{7pt plus 2pt minus 1pt}{}{}{\bfseries}{}{\newline}
 {\thmname{#1}\thmnumber{ #2}\thmnote{\hspace{.8em}\normalfont\bfseries #3}}
\theoremstyle{journal}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{plainbody}
\newtheorem{defn}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{question}[theorem]{Question}
\newtheorem{example}[theorem]{Example}
\newcommand{\step}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\F}{\mathcal F}

\newcommand{\Ld}{\mathcal L_{\F}}
\newcommand{\Lc}{\mathcal L_{\F}^{C}}
\newcommand{\Kf}{\mathsf{K45}}
\newcommand{\Kd}{\mathsf{KD45}}
\newcommand{\Sf}{\mathsf{S5}}

\newcommand{\D}{\mathsf D}

\newcommand{\bx}[1]{[#1]}
\newcommand{\di}[1]{\langle #1\rangle}
\newcommand{\cD}{\widehat C}
\newcommand{\md}{\operatorname{md}}
\newcommand{\At}{\operatorname{At}}
\newcommand{\tp}{\operatorname{tp}}
\newcommand{\col}{\operatorname{col}}
\newcommand{\Reach}{\operatorname{Reach}}
\newcommand{\Pal}{\operatorname{Pal}}

\newcommand{\bb}{\mathsf{b}}
\newcommand{\len}{\ell_{\F}}

\newcommand{\Dist}{\operatorname{dist}}
\newcommand{\States}{\mathcal S}
\newcommand{\loss}{\operatorname{loss}}
\newcommand{\Sat}{\models}
\newcommand{\restr}{\mathord{\upharpoonright}}
\newcommand{\eps}{\varepsilon}
\newcommand{\zero}{\varnothing}

\newcommand{\eqr}[2]{\equiv^{#1}_{#2}}
\newcommand{\ind}[1]{\mathbf{1}_{#1}}

\newcommand{\typ}[2]{\tp^{#1}_{#2}}

\newcommand{\ms}{\mathsf{MSO}}

\numberwithin{equation}{section}
\renewenvironment{abstract}
  {\par\medskip\noindent\textbf{Abstract}\par\nobreak\smallskip\noindent\ignorespaces}
  {\par}
\begin{document}

\thispagestyle{plain}
\begin{center}
{\fontsize{17}{21}\selectfont\bfseries Uniform interpolation for distributed knowledge\par}
\vskip 10pt
{\large\AuthorName\par}
\vskip 4pt
{\normalsize\PaperDate\par}
\end{center}
\begin{abstract}
We characterize uniform interpolation for distributed knowledge over
\(\Kf,\Kd,\Sf\). With all individual modalities present, the named
groups must form a laminar family. Two crossing groups refute the
claimed result for the full three-agent language. In the positive
cases a tree metric gives the exact modal depth. With crossings
and only two letters, the largest finite minimum has exponential
tower height equal to the input depth up to an additive constant. For a fixed family
with crossings, deciding existence for a given input is
\(\mathsf{2EXPTIME}\)-complete, even at depth two with one forgotten
letter. A simultaneous greatest fixed point defines the bisimulation
projection. Eliminating it on finite models is equivalent to uniform
interpolation, while elimination on all models can fail. The
group modal \(\mu\)-calculus itself is closed under projection.
With unrestricted common knowledge even Beth definability and
Craig interpolation fail on finite two-agent equivalence frames.
\end{abstract}

\vspace{1.05\baselineskip}
\noindent\textbf{AI disclosure}\par\nobreak
\smallskip
\noindent The proofs and the manuscript were developed using GPT-6.3. Claude was used for
critical review and local corrections.

\medskip
{\small\noindent\textit{MSC 2020.} Primary 03B42. Secondary 03B45, 03B70.\par
\par}
\medskip
\begingroup\small
\makeatletter
\centerline{\textsc{Contents}}\smallskip
\@starttoc{toc}
\makeatother
\endgroup
\section{Introduction}\label{sec:intro}

Two investigators may each regard several explanations as possible,
but agree on just one after pooling their information. Distributed
knowledge describes what holds throughout the intersection of their
sets of possibilities. Suppose the description uses a provisional
classification \(p\) that will no longer be recorded. What single
statement in the remaining vocabulary preserves everything that
can still be inferred? The answer depends on which groups can pool
their information, even if the description has only two modal layers.

Let \(a,b,c\) be three agents. Write \(X\) for the knowledge distributed
between \(a\) and \(b\), and \(Y\) for that distributed between \(a\) and \(c\).
Consider the formula
\begin{equation}\label{eq:basic}
 \Phi=Xp\ \land\ K_a\bigl(p\to(\neg q\land Xp\land Yp)\bigr).
\end{equation}
Every \(X\)-step and every \(Y\)-step is an \(a\)-step. By transitivity of
the relation for \(a\), once \(p\) has been asserted at the \(X\)-successors,
it propagates along arbitrary further \(X\)- and \(Y\)-steps. In particular,
\[
 \Phi\ \Sat\ X\neg q,\qquad
 \Phi\ \Sat\ XY\neg q,\qquad
 \Phi\ \Sat\ XYX\neg q,\quad\ldots
\]
Forgetting \(p\) leaves a condition on reachability by two relations
\emph{inside a single information set}. No formula in the language of
distributed knowledge expresses all these consequences while following
from \(\Phi\). The proof uses a path of alternating two-element
equivalence classes and one additional point.

Wang and Fang \cite[Theorems 5.13 and 5.16]{WF} claim uniform interpolation
for the full distributed knowledge languages over \(\Kf,\Kd,\Sf\).
Their proposed construction for input depth \(d\geq 1\) uses depth
\(2d-1\). Section~7 of their preprint asks whether this is sharp.
Formula~\eqref{eq:basic} shows that the existence assertion already fails
at \(d=2\). The same obstruction applies to the extension with propositional
common knowledge, including the \(\Sf\) assertion and the
\(\Kd\) conjecture in \cite[Theorem 6.18 and \S6.3]{WF}.

The obstruction depends on which groups the language names.
With just two agents, the full language without common knowledge
preserves depth. With four
agents, allowing two disjoint pairs in addition to the individual
modalities gives exactly \(2d-1\). Allowing the two pairs to share an
agent destroys uniform interpolation. When a nonempty intersection is
missing, an even simpler obstruction can appear. Our classification
accounts for all these cases. When some individual modalities
are omitted, the order-theoretic version in Theorem~\ref{th:omit}
gives the exact criterion and depth in the language without common
knowledge.

\paragraph{From consequences to models.}
The obstruction in~\eqref{eq:basic} disappears if a greatest fixed
point can express propagation. In fact one finite system of positive
equations gives the exact bisimulation projection for every ordinary
input. An ordinary uniform interpolant exists precisely when the
system's answer can be expressed in the original language on
\emph{finite} models. Requiring the same description on arbitrary
models is stronger. In one example every finite model of a
depth-two interpolant contains a cycle. On an infinite ray the same
local tests hold but the cycle argument fails. The corresponding
projection can even be complete analytic on countable models
(Theorems~\ref{th:fixed} and~\ref{th:analytic}).
There is a distinction even between the two signatures \(a,b,c,ab,ac\)
and \(a,b,c,ab,ac,abc\). In the directed classes every uniform
interpolant in the first signature defines the projection on all
models. The second signature admits the ray example. The underlying
criterion sufficient for equality is acyclicity of the graph joining
agents that occur together in a named group
(Theorem~\ref{th:forestprojection}).

\paragraph{Related work.}
Ghilardi and Zawadowski \cite{GZ} showed failure of uniform
interpolation already with a single reflexive transitive modality
in \(\mathsf{S4}\). Here every individual \(\Sf\) modality collapses
successive repetitions. Our obstruction uses alternation of two
intersections inside a third equivalence class.
Fang, Liu and van Ditmarsch \cite{FLD} use canonical formulas and
literal elimination for multi-agent logics. We recover existence
for individual modalities in all three systems. In the two directed
systems with propositional common knowledge a four-point example
refutes the deletion rule of \cite[Theorem 8]{FLD}
(Proposition~\ref{prop:delete}).

Murai, Liu and Sano \cite[Theorems 5.5 and 6.8]{MLS} obtain Craig
interpolation and use a path construction for distributed knowledge.
A restriction of that construction gives our sharp depth bounds.
Craig interpolation allows a separate interpolant for each chosen
consequence. It survives for every group family in both base
languages, with potentially exponential depth. When common
knowledge takes arbitrary arguments, a finite two-agent construction
answers the \(\Sf\) question in Studer \cite[Section 4]{Studer}
negatively, even for Beth definability. The situation for an old
input is more rigid. Allowing arbitrary common knowledge only
in the interpolant and consequences preserves existence, and in
\(\Sf\) even the required depth outside common knowledge is
unchanged (Theorem~\ref{th:restore}). Our notion of interpolation
keeps the modalities fixed. For restrictions on agent symbols see
Su \cite{Su}.

D'Agostino and Hollenberg \cite{DH} established uniform interpolation
for the modal \(\mu\)-calculus. Their witnesses are unrestricted
transition systems. The named relations in this paper must be actual
intersections, and individual relations must satisfy their frame laws.
We transfer the result by interpreting saturated paths on raw labelled
trees. The construction also gives a version of the
Janin--Walukiewicz characterization \cite{JW} on these classes.
For the fragment with positive greatest fixed points we give a
direct construction preserving that fragment.

Otto \cite{Otto} proved that modal definability of a \(\mu\)-calculus
formula on arbitrary systems is \(\mathsf{EXPTIME}\)-complete.
See Jung and Kołodziejski \cite[Section 3.1]{JK} for a corrected proof.
Eliminating recursion over independent transitions would leave the
problem of interpreting the result on the constrained frames.
In addition, our uniformity question requires agreement only on
finite members of the class. The infinite ray separates this test
from agreement on all members.

Lutz and Wolter \cite[Theorems 12, 20 and 21]{LW} bound role depth
and obtain matching triply exponential size bounds for uniform
interpolants of \(\mathcal{ALC}\) TBoxes. Their existence problem
is \(\mathsf{2EXPTIME}\)-complete. Here the constraint in
\eqref{eq:basic} is local to one information set. A path in the
saturated tree can return to an ancestor and enter a different
subtree. Replacing a subtree on the strength of downward types
alone can therefore change which obligations can be met outside it.
Our proof records the costs of first returns. It gives the same
decision complexity and a triply exponential tree-size lower bound,
with one exponential still separating the size estimates.

\clearpage
\noindent\textbf{Guide to the proofs}\par
\smallskip
\begingroup\footnotesize
\noindent\emph{Classification and depth.}
Sections~\ref{sec:negative}--\ref{sec:metric} settle the uniform bounds.
For inputs that admit an interpolant despite a crossing, continue with
Sections~\ref{sec:rankone}--\ref{sec:machines}. The Craig bounds in
Section~\ref{sec:craig} use the pairwise test of Section~\ref{sec:approx}.
\par\smallskip
\noindent\emph{Projection and decision.}
After the tree construction in Section~\ref{sec:tree} and the finite
model argument in Section~\ref{sec:filtration}, start with the tables
in Section~\ref{sec:approx}. Section~\ref{sec:semantic} interprets them
as a fixed point. Sections~\ref{sec:verification} and~\ref{sec:cost}
use the same tables to test a proposed answer and decide existence.
\par\medskip
\newcommand{\entry}[3]{\hyperref[#1]{#2} & \hyperref[#1]{#3} & \pageref{#1}\\}
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}lr@{}}
\toprule
Question & Result & Page\\
\midrule
\entry{sec:setup}{Which groups allow forgetting?}{Theorems A--D}
\entry{prop:cross}{Why do three agents suffice for failure?}{Proposition~\ref*{prop:cross}}
\entry{sec:upper}{How are the optimal bounds proved?}{Sections~\ref*{sec:upper}--\ref*{sec:metric}}
\entry{th:rankone}{How does one test depth one?}{Theorem~\ref*{th:rankone}}
\entry{th:double}{How large can the depth become?}{Theorem~\ref*{th:double}}
\entry{th:pairsize}{How much does sharing save?}{Theorem~\ref*{th:pairsize}}
\entry{th:tower}{What if only one letter remains?}{Theorems~\ref*{th:tower}--\ref*{th:smallhard}}
\entry{th:pair}{Which consequences suffice?}{Theorem~\ref*{th:pair}}
\entry{th:craig}{What survives for Craig interpolation?}{Theorem~\ref*{th:craig}}
\entry{th:studer}{What changes with unrestricted common knowledge?}{Theorem~\ref*{th:studer}}
\entry{th:fixed}{When can the fixed point be eliminated?}{Theorem~\ref*{th:fixed}}
\entry{th:analytic}{How complex can projection be?}{Theorem~\ref*{th:analytic}}
\entry{th:cap}{What if the number of worlds is bounded?}{Theorem~\ref*{th:cap}}
\entry{th:restore}{Can extra common knowledge restore existence?}{Theorem~\ref*{th:restore}}
\entry{th:mu}{Can one forget inside the fixed point calculus?}{Theorem~\ref*{th:mu}}
\entry{th:verify}{How can one check a proposed answer?}{Theorem~\ref*{th:verify}}
\entry{th:forestprojection}{When do the two verification tests coincide?}{Theorem~\ref*{th:forestprojection}}
\entry{cor:decision}{Which of the three outcomes holds?}{Theorem~\ref*{cor:decision}}
\entry{sec:source}{Where does the earlier lifting argument fail?}{Appendix~\ref*{sec:source}}
\bottomrule
\end{tabular*}
\par\bigskip
\noindent\textbf{Notation used across sections}\par\smallskip
\renewcommand{\arraystretch}{1.03}
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}lr@{}}
\toprule
Symbols&Meaning&Section\\\midrule
\(A,\F,[G]\)&Agents, named groups, group box&\S\ref{sec:setup}\\
\(P,Q,U\)&Input alphabet, retained letters, forgotten letters&\S\ref{sec:setup}, \S\ref{sec:tables}\\
\(\Ld,\Lc\)&Base languages without and with propositional \(C\)&\S\ref{sec:setup}\\
\(\md,\ell_{\F},H,D,B\)&Depth, sharp bound and its three tree parameters&\S\ref{sec:setup}\\
\(\typ Qr,\Pal_Q\)&Visible type at rank \(r\), visible palette&\S\ref{sec:negative}\\
\(U_r\)&Strongest consequence over \(Q\) of depth at most \(r\)&\S\ref{sec:upper}\\
\(R(d,k)\)&Largest finite minimum for \(k\) retained letters&\S\ref{sec:twoletters}\\
\(V_t^j,A_j\)&Survival of table \(t\), disjunction at the root&\S\ref{sec:tables}\\
\(C^*,\mathcal L^*\)&Unrestricted common knowledge and its language&\S\ref{sec:unrestricted}, \S\ref{sec:restore}\\
\(\mathcal E_\varphi,\mathsf{Lift}_{\varphi,Q}\)&Projection and its fixed point definition&\S\ref{sec:semantic}\\
\(D_+,D_\pm\)&Codes with the two kinds of rejection certificate&\S\ref{sec:verification}\\
\bottomrule
\end{tabular*}
\par\smallskip
\noindent The subscript on \(U_r\) is a modal depth. The subscript
on \(A_j\) counts rounds of a test. Section~\ref{sec:exact} illustrates
the distinction on the opening example.
\endgroup
\clearpage

\section{Languages and main results}\label{sec:setup}

Let \(A\) be a nonempty finite set of agents, \(n=|A|\). Fix
\(\F\subseteq 2^A\setminus\{\zero\}\) containing every singleton.
A model consists of a nonempty set of worlds, an accessibility relation
\(R_i\) for each \(i\in A\), and a valuation of propositional letters. In
\(\Kf\) each \(R_i\) is transitive and right Euclidean. In \(\Kd\) each
is also serial, and in \(\Sf\) each is an equivalence relation. We call
the first two cases \emph{directed}. These conditions refer to the
individual relations. Intersections of serial relations can be empty.

The language \(\Ld\) contains the Boolean connectives, including constants,
and boxes \(\bx G\) for \(G\in\F\). We write \(K_i=\bx i=\bx{\{i\}}\)
and omit braces around other groups when convenient. The semantics is
\[
 R_G=\bigcap_{i\in G}R_i,\qquad
 M,x\Sat\bx G\theta\quad\Longleftrightarrow\quad
 \forall y\in R_G(x)\ \ M,y\Sat\theta .
\]
Write \(\di G=\neg\bx G\neg\). The extension \(\Lc\) also admits \(C\alpha\)
for propositional \(\alpha\). Its truth requires \(\alpha\) at all worlds
in \(\Reach(x)\), the endpoints of \emph{positive}-length paths from \(x\)
using individual relations. Write \(\cD=\neg C\neg\).
As in \cite[Definition 22]{FLD} and \cite[\S6]{WF}, the depth
\(\md\) counts the nesting of group boxes and their duals, with
\(\md(C\alpha)=0\). There is a single common knowledge operator, for
all agents together.

\begin{defn}[Uniform interpolation]\label{def:ui}
Fix the frame class, the family and one of the two languages. For finite
\(P\supseteq\At(\varphi)\) and \(Q\subseteq P\), a uniform interpolant of
\(\varphi\) over \(Q\) is a formula \(\psi\) over \(Q\) such that, for
every formula \(\chi\) omitting \(P\setminus Q\),
\begin{equation}\label{eq:UI}
 \varphi\Sat\chi\quad\Longleftrightarrow\quad\psi\Sat\chi .
\end{equation}
Consequence is local at the distinguished world. In particular,
\(\chi\) may contain fresh letters.
\end{defn}

Taking \(\chi=\psi\) gives \(\varphi\Sat\psi\), and two solutions are
equivalent. We allow unsatisfiable inputs, for which \(\bot\) is a
solution. The \emph{optimal bound} at \(d\) is the smallest depth that
suffices for all inputs of depth at most \(d\), over all finite alphabets
and all choices of letters to forget. Every lower bound below needs
only one forgotten letter \(p\).

\begin{defn}[Families of groups]\label{def:laminar}
A family is \emph{intersection-closed} if it contains every nonempty
intersection of two of its members. It is \emph{laminar} if any two
members are disjoint or comparable by inclusion. Two overlapping
incomparable members \emph{cross}.
\end{defn}

\begin{mainthm}[Classification]\label{th:class}
For each of \(\Kf,\Kd,\Sf\), in both \(\Ld\) and \(\Lc\), the first
depth at which an input can lack a uniform interpolant is given by
\[
\begin{array}{ll}
\toprule
\text{Family of groups} & \text{First failure}\\
\midrule
\text{Some nonempty intersection is missing} & 1\\
\text{Intersection-closed with a crossing pair} & 2\\
\text{Laminar} & \text{No failure}\\
\bottomrule
\end{array}
\]
In particular, the full language has uniform interpolation if and only if
\(n\leq 2\).
\end{mainthm}

To state the bound, take \(n\geq2\) and a laminar \(\F\).
Adjoin \(A\) if absent and order the resulting family by inclusion.
The parent of a proper member is its least strict superset. This gives
a rooted tree \(T_{\F}\) with root \(A\) and leaves the individual agents.
Give each edge length one. Let
\begin{align*}
 H &= \max_i\Dist(A,i),&
 D&=\max_{i,j}\Dist(i,j),\\
 B &= \max_{i\ne j}|E([A,i]\cup[A,j])|.
\end{align*}
Here \([u,v]\) in a tree denotes the unique path, and \(E\) its edge set.
Thus \(B\) counts the edges covered by two root-to-leaf paths, with
common edges counted once. Define
\begin{equation}\label{eq:depth}
 \len(1)=1,\qquad
 \len(2s+2)=1+H+sD,\qquad
 \len(2s+3)=1+B+sD\quad(s\geq0).
\end{equation}
We also use \(\len(1)=1\) for any intersection-closed family.

\begin{mainthm}[Optimal depth]\label{th:sharp}
At depth zero the bound is zero. For one agent and \(d\geq1\), it is
one in \(\Ld\) and zero in \(\Lc\).
For \(n\geq2\) and \(d\geq1\), whenever every input of depth at most
\(d\) has a uniform interpolant, the optimal bounds are
\[
 \begin{array}{lccc}
 \toprule
 & \Kf & \Kd & \Sf\\
 \midrule
 \Ld &\len(d)&\len(d)&\len(d)\\
 \Lc &\len(d)+1&\len(d)+1&\len(d)\\
 \bottomrule
 \end{array}
\]
They hold for simultaneous forgetting of any finite set of letters.
For \(n\geq2\) every positive bound displayed is attained using only
one retained and one forgotten letter, with input length linear
in the bound.
\end{mainthm}

For the full two-agent language, \(H=1\) and \(D=B=2\), so
\(\len(d)=d\). For two disjoint pairs covering four agents, with the
singletons also present, \(H=2\) and \(D=B=4\), giving
\(\len(d)=2d-1\). These values are unchanged if the grand coalition
is added.
Section~\ref{sec:spectrum} determines every possible triple and gives
a converse. The proposed \(2d-1\) is the exact bound at every positive
depth in \(\Ld\) precisely when the proper nonsingleton groups are
pairwise disjoint and there are at least two of them.

\begin{mainthm}[Existing interpolants]\label{th:exists}
For \(n\geq2\) and an arbitrary \(\F\), a depth-one input admitting
a uniform interpolant has one of depth at most one, or at most two
in the directed cases with propositional common knowledge.
If \(\F\) contains a crossing pair, then for every \(m\geq2\) there is
an input of depth two for which forgetting \(p\) has minimum interpolant
depth exactly \(m\). The input can have length \(O(\log m)\) with
unit-cost letter names. In the full three-agent language, using only
\(p,q,r\), every minimum from \(2\) through \(430\) occurs.
For every crossing pair and every \(u\geq1\), some input of depth two
and length \(O(u)\) has minimum depth \(2^u 2^{2^u}\).
For a fixed family with a crossing pair, let \(R(d,k)\) be
the largest finite minimum when inputs have depth at most \(d\),
one letter is forgotten and \(k\) are retained. For all
\(d\geq2,\ k\geq1\),
\[
             \log^* R(d,k)=d+\log^*k+O(1).
\]
Here \(\log^*\) counts iterations of the binary logarithm needed
to reach a value at most one. These assertions hold for all three
classes and both languages.
\end{mainthm}

For the question in \cite[\S7]{WF}, even the \emph{least equivalent}
depth of the input may be fixed at any \(d\geq2\). The output minimum
can independently be any nonnegative integer, and with just
\(p,q,r\) every value from zero through \(430\) occurs
(Theorem~\ref{th:prescribe}). Thus the supremum among inputs with
interpolants is infinite in the full language on three or more agents
if the alphabet can grow. Keeping both the alphabet and \(d\) fixed
gives finiteness, since there are only finitely many types of bounded
depth.

\begin{mainthm}[Individual formulas]\label{th:individual}
In each of the six settings above and for arbitrary \(\F\), one can
effectively form a sequence \(A_0,A_1,\ldots\) over \(Q\) with
\(\varphi\Sat A_{k+1}\Sat A_k\). For each \(\chi\) as in
Definition~\ref{def:ui},
\[
  \varphi\Sat\chi\quad\Longleftrightarrow\quad
  A_k\Sat\chi\ \text{for some } k.
\]
There is a computable sufficient index depending on \(\varphi,\chi\).
Uniform interpolation for the given input is equivalent to eventual
stabilization of this sequence up to logical equivalence. Existence
and verification of a proposed interpolant are decidable. In the
affirmative case an interpolant of minimum modal depth is computable.
For a fixed family, existence and verification are both in
\(\mathsf{2EXPTIME}\). Both are complete for that class in the
presence of a crossing pair, even at input depth two with one
forgotten letter. Whenever a uniform interpolant exists a triply
exponential bound on depth suffices in the input length.
\end{mainthm}

The time bounds concern decision, with no bound of the same order
asserted for writing out the answer. Theorems~\ref{th:fixed}
and~\ref{cor:decision} distinguish three possible outcomes.
A formula can lack an interpolant, it can have one that defines
the bisimulation projection only on finite and image-finite models,
or it can have one that defines the projection on all models.
The decision procedure separates these cases within the same time
bound.

\begin{center}
\begin{minipage}{.976\linewidth}
\small
\textbf{Quantitative bounds for existing interpolants.}
Fix the groups and count the input length including the alphabet.
An entry \(j\) in the table denotes a tower of \(j\) exponentials,
with a polynomial argument for the upper bounds and a linear
argument for the lower bounds under unit-cost letter names.
\[
\begin{array}{lccc}
\toprule
\text{Measure}&\text{Lower}&\text{Upper}&\text{References}\\
\midrule
\text{Modal depth}&2&3&
 \ref{th:double},\ \ref{th:elementary}\\
\text{Circuit size}&2&3&
 \ref{th:double},\ \ref{cor:size}\\
\text{Formula tree size}&3&4&
 \ref{th:pairsize},\ \ref{cor:size}\\
\bottomrule
\end{array}
\]
All three lower bounds hold for any crossing pair and depth-two
inputs. The tree-size bound uses the Boolean basis
\(\neg,\land,\lor\). For arbitrary fixed Boolean connectives see
Appendix~\ref{app:moreagents}.
\end{minipage}
\end{center}

\section{Two obstructions}\label{sec:negative}

We first record two facts that will also be used for the upper bounds.
In every frame under consideration,
\begin{equation}\label{eq:rows}
 y\in R_G(x)\quad\Longrightarrow\quad
 R_G(x)=R_G(y)\ \text{ and }\ y\in R_G(y).
\end{equation}
Transitivity gives one inclusion, and Euclideanness gives the reverse
inclusion and the loop. Both laws pass to intersections. In particular
two successor sets for the same group are disjoint or equal.

\begin{defn}[Colours and palettes]\label{def:palette}
For a finite alphabet \(B\), let \(\col_B(x)\subseteq B\) be the true
letters at \(x\), and put
\[
  \Pal_B(x)=\{\col_B(y)\mid y\in\Reach(x)\}.
\]
The rank-zero \(B\)-type of \(x\) is its colour in \(\Ld\), and the
pair consisting of its colour and its palette \(\Pal_B(x)\) in \(\Lc\).
\end{defn}
\begin{defn}[Finite types]\label{def:types}
For the rank-zero data in Definition~\ref{def:palette}, set
\begin{equation}\label{eq:type}
 \typ B{k+1}(x)=
 \left(\typ B0(x),\ \left(\{\typ Bk(y)\mid xR_Gy\}\right)_{G\in\F}\right).
\end{equation}
We write \(x\eqr Bk y\) for equality of these types, also across models.
\end{defn}
By induction, this is agreement on formulas over \(B\) of depth at most
\(k\). Indeed, there are only finitely many types at each rank. A colour
\(v\) has a defining minterm \(\beta_v\), and palette membership is expressed
by \(\cD\beta_v\). At the next rank, for each group one asserts the
existence of a successor of each listed type and excludes all other
types by a box. This constructs a characteristic formula even when a
successor set is empty. The same induction gives matching successors in
both directions with one less rank whenever the initial rank is positive.

\subsection{Two groups with a common agent}

\begin{prop}\label{prop:cross}
Let \(G,H\) cross and \(a\in G\cap H\). With \(X=\bx G\) and \(Y=\bx H\),
formula~\eqref{eq:basic} has no uniform interpolant forgetting \(p\).
\end{prop}
\begin{proof}
Every nonempty word \(w\) in \(X,Y\) starting with \(X\) satisfies
\(\Phi\Sat w\neg q\), by the argument in the introduction. Let \(w_m\)
be the alternating such word of length \(m\).

Use the worlds \(\star,0,1,\ldots,m\), with \(m\geq1\). Give every
agent in \(G\cap H\) the universal relation. For agents in
\(G\setminus H\), the nontrivial equivalence classes are the pairs
\(\{2j,2j+1\}\) contained in the path. For agents in \(H\setminus G\)
use \(\{2j+1,2j+2\}\) instead. All remaining agents have identity
relations. Put \(p\) only at \(\star\) and \(q\) only at \(m\).
All other letters are false. This is a finite \(\Sf\) model and hence
belongs to all three classes. At \(\star\) formula~\eqref{eq:basic}
holds, whereas \(0\) falsifies \(w_m\neg q\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.77cm,y=.95cm,
  v/.style={draw=ink,circle,fill=white,inner sep=0pt,minimum size=7.6mm},
  aedge/.style={very thick,sea},bedge/.style={very thick,brick,densely dashed}]
\node[v] (s) at (-1.24,0) {\(\star\)};
\foreach \x in {0,...,4} \node[v] (p\x) at (\x,0) {\(\x\)};
\foreach \x/\y in {0/1,2/3}
   \draw[aedge] (p\x) -- node[above]{\small \(b\)} (p\y);
\foreach \x/\y in {1/2,3/4}
   \draw[bedge] (p\x) -- node[above]{\small \(c\)} (p\y);
\node[below=1pt of s] {\(p\)};
\node[below=1pt of p4] {\(q\)};
\draw[decorate,decoration={brace,amplitude=4pt},ink]
  (-1.52,.62) -- (4.28,.62) node[midway,above=5pt]{\small one \(a\)-class};
\end{tikzpicture}
\caption{The model for \(G=ab,\ H=ac,\ m=4\). The two line styles mark
two-element classes. The points \(\star\) and \(0\) agree up to depth three
after deleting \(p\), but \(XYXY\neg q\) distinguishes them.}
\label{fig:path}
\end{figure}

For every \(i+r<m\), we have \(\star\eqr{\{q\}}r i\).
At rank zero both points lack \(q\), and common knowledge tests agree
because \(R_a\) is universal. Every named relation is universal, one
of the two pairings, or the identity. A universal step is answered
at the very same world. Any other step at \(\star\) stays there, and
any such step at \(i\) ends at some \(j\leq i+1\). Now
\(j+r-1<m\), proving the claim by induction in both directions.

If \(\psi\) were a uniform interpolant of depth \(r\), take \(m=r+1\).
Then \(\Phi\Sat\psi\) gives \(\psi\) at \(\star\), hence at \(0\).
Yet \(\psi\Sat w_m\neg q\), a contradiction.
\end{proof}

The proof still works if the language permits an unrestricted common
knowledge operator for the grand coalition. Its argument can be arbitrarily
complex, since the endpoints accessible by common knowledge are the same
from both points. This observation concerns the negative result only.

There is also a direct description on a fixed frame. At a root \(s\)
let \(U=R_G\), \(V=R_H\). A valuation of \(p\) making \(\Phi\) true exists
exactly when no \(q\)-world belongs to
\((U\cup V)^*[U(s)]\), where the star denotes reflexive transitive closure
and brackets denote relational image. The reachable set itself is the
least possible valuation. Proposition~\ref{prop:cross} uses actual
consequences, so it does not rely on a converse from failure of
definability on a fixed frame to failure of uniform interpolation.

\begin{prop}[Smallest path witnesses]\label{prop:smallest}
In \(\Sf\), suppose \(s\) satisfies \(\Phi\), \(t\) falsifies
\(w_m\neg q\), and \(s\eqr{\{q\}}{m-1}t\).
If the two points belong to one model, its size is at least \(m+2\).
For separate models the respective lower bounds are \(m\) and \(m+1\).
All three bounds are attained in \(\Ld\). In \(\Lc\) the same
holds except that the separate good model needs two points for \(m=1\).
\end{prop}
\begin{proof}
Measure distance to \(q\) using \(G,H\) in any order, with value
\(\infty\) if no such path exists. Since \(s\) is its own
\(G\)-successor it has \(p\), so its distance is infinite.
Distance at most \(k\) is visible at depth \(k\). Hence \(t\) has
distance exactly \(m\), and a shortest path from \(t\) visits
\(m+1\) different points of distances \(m,m-1,\ldots,0\).
None can be \(s\). This proves the common-model bound, attained
in Figure~\ref{fig:path} and its variants.

For \(m\geq2\) all these points are \(a\)-successors of \(t\).
Rank agreement forces \(a\)-successors of \(s\) at each of the
distances \(0,\ldots,m-2\). These are distinct from \(s\), proving
the remaining bound. At \(m=1\) the bound is immediate.

For attainment take as the bad model just the path \(0,\ldots,m\)
from Proposition~\ref{prop:cross}. In the good model take \(\star\)
and the suffix \(2,\ldots,m\), keeping the inherited relations.
For \(m\geq2\) both palettes are the same. At rank \(k\leq m-1\)
pair corresponding suffix points and also every pair of points
whose distances to \(q\) both exceed \(k\). A universal move can be answered at the same
suffix point, or at \(\star\) for the discarded positions \(0,1\),
since one rank has been spent. In the reverse direction answer a
universal move to \(\star\) at \(0\). For the nonuniversal steps the
only new case at corresponding points is a step from \(2\) to \(1\)
in the bad model. Answer by staying at \(2\) in the good model.
Both distances then exceed \(k-1\). For any pair whose distances
exceed \(k\), a nonuniversal step decreases distance by at most
one and can be answered by staying put. This proves the matching
by induction.

When \(m=1\), in \(\Ld\) the singleton good model suffices. In \(\Lc\)
the good model must see both colours. Add one \(q\)-point in the
universal \(a\)-class, using singleton classes for the two pairings.
The good root still satisfies \(\Phi\). This gives the stated exception.
\end{proof}

\begin{remark}[Number of letters]\label{rem:atoms}
In \(\Sf\), if a satisfiable input uses only \(p\), forgetting it gives
\(\top\). Take a product of a witness with an arbitrary model, reading
\(p\) in the first factor and the other letters in the second.
Reflexivity makes both projections lift all group steps.
This proves the assertion even for consequences using fresh letters.

In the full three-agent directed logics, one letter already suffices
for failure. In~\eqref{eq:basic} replace \(q\) by \(\bx{bc}\bot\).
For odd \(m\) replace the terminal \(c\)-loop at \(m\) by an edge to
a new point having just itself as \(b\)- and \(c\)-successor. Keep
\(a\) universal. This is a \(\Kd\) frame. Exactly \(m\) has no
\(bc\)-successor. The preceding induction for \(i+r<m\) is unchanged.
Choosing odd \(m>r\) excludes a letter-free interpolant of depth \(r\).
\end{remark}

\subsection{A missing intersection}

\begin{prop}\label{prop:meet}
If \(I=G\cap H\ne\zero\) and \(I\notin\F\) for \(G,H\in\F\), there
is a depth-one input without a uniform interpolant.
\end{prop}
\begin{proof}
Choose distinct maximal members \(U,V\) of \(\F\) contained in \(I\).
There are at least two, since the singletons cover \(I\) and \(I\) is
absent. No member of \(\F\) inside \(I\) contains \(J=U\cup V\).
Put
\[
 \Phi'=\bx U p\land\bx V(q\to\neg p).
\]
The endpoint of any nonempty path following \(G,H\) is an \(i\)-successor
of the root for every \(i\in I\), by transitivity. Therefore
\(\Phi'\Sat w\neg q\) for every nonempty word \(w\) of the two boxes.

Use worlds \((z,k)\in\{0,1\}^J\times\{0,\dots,m\}\).
Agent \(i\in J\) tests equality of bit \(i\), and the remaining agents
of \(I\) have universal relations. Agents in the two set differences
use the corresponding pairings of Proposition~\ref{prop:cross} within
each fixed vector. Outside \(G\cup H\) use the identity. Put
\[
 p(z,k)\ \Longleftrightarrow\ z\restr U=0,\qquad
 q(z,k)\ \Longleftrightarrow\ k=m\ \text{and \(z\) has odd parity}.
\]
At \((0,0)\), all \(U\)-successors have \(p\) and a \(V\)-successor
with \(p\) has zero vector. Thus \(\Phi'\) holds. At \((z,0)\) for
odd \(z\), the alternating length-\(m\) consequence fails.

Any two worlds at the same position \(k\) agree without \(p\) to rank
\(r\) if \(k+r<m\). For a named group inside \(I\), at least one bit
is free. Answer a move at the same target position with the same target
parity. The new points are related by an automorphism of the visible
model, given by translation by an even vector. All other moves preserve
the vector and change the position by at most one, so induction applies.
The common knowledge tests are constant, since \(|J|\geq2\) and the
individual bit relations connect the model. The same contradiction
as in Proposition~\ref{prop:cross} now applies.
\end{proof}

\section{Interpolation by matching reduced paths}\label{sec:upper}

We now assume that \(\F\) is laminar, or that \(d=1\) and \(\F\) is
intersection-closed. The principal issue is the number of moves in
the visible model needed to match one move of the original model.
For example, after a step labelled \(a\), a step labelled \(ab\) can
create a new obligation without leaving the same \(a\)-component.
We first count such moves with words. Section~\ref{sec:metric}
will identify the answer with~\eqref{eq:depth}.

\subsection{The projection criterion}

For an input \(\varphi\) over \(P\), let \(U_r\) be the disjunction of
the characteristic formulas of those rank-\(r\) \(Q\)-types that occur
at points satisfying \(\varphi\). It is the strongest consequence of
depth at most \(r\) over \(Q\). Existence of a uniform interpolant of
depth at most \(r\) is equivalent to \(U_r\) being one. Indeed, any such
interpolant is implied by \(U_r\), and implies it by~\eqref{eq:UI}.

\begin{defn}[Bounded morphism]\label{def:morphism}
A map of frames is a \emph{bounded morphism} for \(\F\) if it preserves
all \(G\)-steps and lifts every \(G\)-step from an image point, for each
\(G\in\F\). A pointed map must send the distinguished point to the
distinguished point. No surjectivity outside the generated part is required.
\end{defn}
For letters read along the map, truth is preserved and reflected.
This includes \(C\), since finite individual paths can be lifted
step by step.

\begin{lemma}[Sufficient lifting condition]\label{lem:lift}
Suppose that whenever \((M,s)\eqr Qr(N,t)\), there is a pointed model
\((T,o)\) in the same class with
\begin{equation}\label{eq:lift}
 (T,o)\eqr Pd(M,s),\qquad f\colon(T,o)\longrightarrow(N,t)
\end{equation}
where \(f\) is a bounded morphism reading all letters outside
\(P\setminus Q\) from \(N\). Then \(U_r\) is a uniform interpolant
for every input over \(P\) of depth at most \(d\).
\end{lemma}
\begin{proof}
Every point of \(U_r\) matches some point of \(\varphi\) at visible
rank \(r\). Apply~\eqref{eq:lift}. The new root satisfies \(\varphi\)
and transfers all its consequences omitting \(P\setminus Q\) to the
given point. The converse follows from \(\varphi\Sat U_r\).
\end{proof}

\subsection{Saturated relations on a tree}\label{sec:tree}

\begin{defn}[Pseudo-model and tree saturation]\label{def:pseudo}
A \emph{pseudo-model} has one primitive relation \(S_G\) per \(G\in\F\).
They satisfy \(S_H\subseteq S_G\) if \(G\subseteq H\). All are transitive
and Euclidean, all are reflexive in the \(\Sf\) case, and the singleton
relations are serial in the \(\Kd\) case. They need not be literal
intersections. Common knowledge, when used, follows the singleton
relations.

Take a rooted tree whose edges are labelled by members of \(\F\).
For each agent \(i\), keep precisely the edges whose labels contain \(i\)
and take their undirected connected components, including isolated nodes.
In an \(\Sf\) tree each such component is a complete equivalence class.
In a directed tree, all its nodes see precisely the component minus its
top, the node closest to the root. This gives transitive Euclidean
individual relations. We call this operation \emph{saturation}.
It is the component description of the path construction used in
\cite[Theorem 6.8]{MLS}. All group relations on the resulting tree
are actual intersections.
\end{defn}

\begin{lemma}[Tree paths]\label{lem:tree}
A group step \(xR_G^T y\) exists precisely if every edge on the unique
tree path from \(x\) to \(y\) has label containing \(G\), with the
additional requirement in the directed cases that \(y\) have an incoming
edge whose label contains \(G\).

Suppose the tree maps to a pseudo-model \(N\), sending each downward
edge labelled \(H\) to an \(S_H\)-step. The map preserves all saturated
group steps. For lifting it suffices that, at each node \(z\) with no
incoming edge labelled by a superset of \(G\), every \(S_G\)-successor of
its image occurs as the image of a \(G\)-child.
\end{lemma}
\begin{proof}
The path criterion holds for each agent separately. Intersecting the
criteria gives the statement because the path is unique. In a component
of edges labelled by supersets of \(G\), the \(S_G\)-row of the image
is constant by~\eqref{eq:rows}. Every possible target has a
\(G\)-reflexive image, by reflexivity or by its incoming edge. Hence all
steps are preserved.

Starting at \(x\), climb as long as the incoming label contains \(G\).
The resulting top \(z\) has the same image row for \(G\) as \(x\).
Every direct \(G\)-child of \(z\) is accessible from \(x\). The stated
condition supplies every required image.
\end{proof}

In particular the tree of all finite paths from a given point of a
pseudo-model, with edges recording the group used, maps by the last
point to that pseudo-model. The lemma gives a bounded morphism and
also ensures seriality whenever required. We will use the same observation
for restricted trees.

\subsection{The number of visible steps}\label{sec:words}

\begin{defn}[Reduced words and blocks]\label{def:word}
A word \(G_1\cdots G_m\) over \(\F\) is \emph{reduced} if
\(G_{j+1}\not\subseteq G_j\) for each adjacent pair. For laminar
\(\F\), consecutive letters either strictly increase or are disjoint.
Start a new block at each disjoint change. Let \(\bb(w)\) be the number
of blocks, with \(\bb(\emptyset)=0\) for the empty word. Define
\begin{equation}\label{eq:word}
 L(d)=\max\{|wG|\mid wG\text{ is reduced},\ \bb(w)<d\}.
\end{equation}
The maximum is finite because every block strictly increases. We set
\(L(1)=1\) also for intersection-closed families with crossings. In
particular, we count the last letter without charging for the rest
of its block. This is the source of the constant term in
\eqref{eq:depth}.
\end{defn}

\begin{prop}[Bounded lifting]\label{prop:upper}
For \(n\geq2\), \(d\geq1\), let \(\F\) be laminar, or let \(d=1\) and
\(\F\) be intersection-closed. Put
\[
  \eps=\begin{cases}
  1&\text{in \(\Lc\) on \(\Kf\) or \(\Kd\)},\\
  0&\text{otherwise}.
  \end{cases}
\]
Then~\eqref{eq:lift} holds with \(r=L(d)+\eps\).
\end{prop}
\begin{proof}
Fix \((M,s)\eqr Qr(N,t)\). We build a tree with reduced root words.
An edge labelled \(G\) is permitted at the root and after any incoming
label not containing \(G\). Every node \(x\) has an image \(n_x\)
in \(N\). At the root \(o\) set \(n_o=t\). At every permitted label,
each \(G\)-successor of \(n_x\) will occur as the image of a direct
\(G\)-child, possibly more than once. We always take all indicated
choices as separate children. Lemma~\ref{lem:tree} will therefore
give the desired bounded morphism to \(N\).

\step{Interior nodes}
For a laminar family a node is interior if its word \(w\) has
\(\bb(w)<d\). For \(d=1\) the only interior node is the root.
At an interior node store a second image \(m_x\) in \(M\), starting
with \(m_o=s\), such that
\[
                 (M,m_x)\eqr Q{r-|w|}(N,n_x).
\]
For each permitted \(G\) take as children all pairs of \(G\)-successors
agreeing on \(Q\) to rank \(r-|w|-1\). This covers both successor
sets, since a permitted extension has \(|w|+1\leq L(d)\).
If the child is interior the same rule applies again.

\step{Boundary nodes}
Let \(z\) be interior and \(u\) a first noninterior child with incoming
label \(S\). Keep \(u\) and both its images. A descendant \(y\) of \(u\)
is on the boundary while the intersection \(I_y\) of the labels from
\(z\) to \(y\) is nonempty. This includes \(u\) with \(I_u=S\).
For a laminar family these labels strictly increase as long as their
intersection is nonempty, and \(I_y=S\). For \(d=1\) the intersection
may shrink, but it belongs to \(\F\).

For each further boundary step take all allowed \(N\)-successors
along its actual edge label. For the other image take all
\[
       m_y\in R_{I_y}^M(m_z)
       \quad\text{with}\quad (M,m_y)\eqr Q\eps(N,n_y).
\]
Such images exist. Indeed \(n_z R_{I_y}^N n_y\) by transitivity,
and at \(z\) the rank of agreement is at least \(1+\eps\).
In particular, this choice returns to the fixed node \(z\) and
consumes no further rank along the boundary.

\step{The remaining nodes}
Once that intersection becomes empty, continue with all permitted
\(N\)-successors, without an \(M\)-image. Read every letter outside
\(P\setminus Q\) from \(N\). On the interior and boundary read
the letters of \(P\setminus Q\) from \(M\). In \(\Ld\) the remaining
values are arbitrary. For \(\Lc\) they are specified below.

\step{Matching the \(M\)-steps}
Consider an interior node \(x\) of block count \(b<d\), and any group
\(G\). The top of its \(G\)-component is an interior ancestor. Below
the top all labels in the component contain \(G\), so a descending
segment there adds at most one block. For \(d=1\) such a segment
stays on the boundary and we assign every boundary node count one.
Thus all \(G\)-successors of \(x\) have images in \(M\) and count
at most \(b+1\).

Along the interior part the \(M\)-images have equal \(G\)-rows.
Any boundary descendant in this component is assigned directly from
the last interior ancestor \(z\) using \(I_y\supseteq G\), so the row
continues to agree and the assigned target is \(G\)-reflexive. As in
Lemma~\ref{lem:tree}, every tree step from \(x\) projects to an
\(M\)-step. Conversely the top of the component has direct \(G\)-children
covering the whole required \(M\)-row. It follows by induction on the
remaining rank that at any node of count \(b\leq d\) the \(P\)-type
agrees with its \(M\)-image up to rank \(d-b\), provided the rank-zero
types agree. This concludes the proof for \(\Ld\).

\step{Keeping the palettes in \(\Lc\)}
For every interior \(x\) write \(\Pi_x=\Pal_P^M(m_x)\). On the entire
subtree starting at a first boundary child \(u\), put
\(\Pi_y=\Pi_u=\Pal_P^M(m_u)\). For a boundary point \(y\) choose
\(i\in I_y\). Both \(m_u\) and \(m_y\) are \(i\)-successors of \(m_z\)
and can reach each other. Hence \(\Pi_y=\Pal_P^M(m_y)\) and
\(\col_P^M(m_y)\in \Pi_y\).
Beyond the boundary take a separate copy of every required
\(N\)-successor for every colour in \(\Pi_u\) extending its \(Q\)-colour.
There is at least one such colour because the successor is reachable
from \(n_u\), and \(m_u,n_u\) agree on the visible palette.

Every individual tree step \(xR_i^T y\) satisfies
\(\Pi_y\subseteq \Pi_x\) and \(\col_P^T(y)\in \Pi_x\).
For a component with interior top this follows from the preceding
projection argument, which gives the same row for the images of the
whole component and reflexivity for each eligible target. Every other
component is contained in a single subtree with constant \(\Pi_u\).
Consequently \(\Pal_P^T(x)\subseteq \Pi_x\).

\step{Realizing each prescribed colour}
Let \(x\) be on the boundary below \(z,u\), choose \(i\in I_x\), and
take \(\lambda\in \Pi_x\). A direct singleton \(i\)-child of \(z\) is
permitted because \(z\) is the root or \(S\) began a disjoint block.
The point \(x\) sees all these children by \(i\). Their \(M\)-images
cover \(R_i^M(m_z)\), and each is itself a first boundary child.

In the directed cases follow a positive path from \(m_x\) to colour
\(\lambda\). If it uses only \(i\), the preceding children suffice.
Otherwise let \(e\) be the point just before its first \(j\ne i\)
step. We have \(e\in R_i^M(m_z)\). Choose a direct \(i\)-child \(v\)
of \(z\) with \(m_v=e\). The visible agreement at \(v\) has rank at
least one, so the \(j\)-step can be matched in \(N\) with equality of
visible palettes at the targets. The \(Q\)-part of \(\lambda\) occurs
in that palette even if the \(j\)-step ended the chosen path, since
its target is \(j\)-reflexive. Thus an \(N\)-path to the required
visible colour starts with \(j\) at \(n_v\).

In \(\Sf\), take \(v\) with \(m_v=m_x\). The rank-zero agreement
at \(v\) already supplies a visible path to the required colour.
Prepend a reflexive step by any \(j\ne i\).

In either case contract adjacent repetitions of an agent by transitivity.
The resulting path starts with \(j\ne i\), so it can be followed by
direct singleton children from \(v\). Its first step leaves the boundary,
and at its end we may choose the copy with colour \(\lambda\), since
\(\Pi_v=\Pi_x\). This gives all the required colours at \(x\).
For an interior node lift a finite \(M\)-path to the desired colour
until it ends or first reaches a boundary node. In the latter case the
argument just given supplies any still required colour. This establishes
the missing rank-zero agreement and proves~\eqref{eq:lift}.
\end{proof}

\subsection{Depth zero and a single agent}\label{sec:zero}

In \(\Ld\), depth zero is ordinary propositional elimination. For
\(\Lc\), assume \(s\eqr Q0t\). For every \(y\in\Reach_N(t)\) make one
copy of \(y\) for each \(P\)-colour in \(\Pal_P^M(s)\) with the right
\(Q\)-part. Copy all visible letters from \(N\). Between these copies
lift every individual edge of \(N\) in all possible ways. In \(\Sf\)
use as root a copy of \(t\) with the colour of \(s\). In the directed
cases add a separate root of that colour, projecting to \(t\), with
no incoming edges and with precisely the copies of the original
\(i\)-successors as \(i\)-successors. The rows agree along edges, and
seriality is retained where required. Every group step lifts. Each
specified colour is reached by lifting a path to a matching visible
colour and choosing the desired last copy. This proves~\eqref{eq:lift}
at \(r=d=0\).

For one agent, \(\Reach(x)=R_a(x)\). The present colour and the
set of successor colours determine truth at every depth by
\eqref{eq:rows}. In \(\Lc\) this information is at rank zero.
In \(\Ld\) it is at rank one, and the copy construction just given
works with successor colours in place of palettes. The lower bound
one in \(\Ld\) follows from \(p\land K_a q\) on models with the same
root colour but different successor colours.

Together with Propositions~\ref{prop:cross} and~\ref{prop:meet},
this proves Theorem~\ref{th:class}. It also recovers the depth-one
and two-agent conclusions of \cite[Corollary 5.17 and Proposition 5.20]{WF}
in \(\Ld\), independently of the general lifting claims there.

\section{Sharpness with only two letters}\label{sec:lower}

Assume \(n\geq2\). We will attain the bounds of
Proposition~\ref{prop:upper} with a single hidden bit \(p\) and a single
visible bit \(q\). In particular the growing alphabet of
Section~\ref{sec:machines} is unnecessary for the positive part of
the classification. We construct a pair of short formulas so that
the same examples also give the sharp Craig bounds.

Choose a word \(G_1\cdots G_m\) witnessing \(m=L(d)\) in
\eqref{eq:word}. At \(m=1\) use a singleton. For \(m>1\) replace the
last group by \(\{h\}\) for \(h\in G_m\setminus G_{m-1}\).
This is permitted since the prefix is unchanged, and the last
letter is now disjoint from the preceding one. The prefix has
\(d-1\) blocks. Otherwise the new word could be extended by another
disjoint singleton. Thus we have \(d-1\) nonempty increasing
blocks followed by a last singleton, called block \(d\).

\subsection{Compressing an alternating string of boxes and diamonds}

In block \(j<d\) write the labels locally as
\(U_1\subsetneq\cdots\subsetneq U_k\). Use alternating diamonds and
boxes on these labels, ending with a diamond. Put \(E_j=q\) for
odd \(j\) and \(E_j=\neg q\) for even \(j\), also for \(j=0,d\).
Guard the first move of the block by \(E_j\). This changes the first
diamond to \(\di{U_1}(E_j\land\cdot)\), or the first box to
\(\bx{U_1}(E_j\to\cdot)\). Write \(\mathcal W_j^+\) for this composition and
\(\mathcal W_j^-(\theta)=\neg \mathcal W_j^+(\neg\theta)\) for its dual. The superscripts
refer to the two signs in the proof. 

\begin{defn}[A mark for one block]\label{def:blockmark}
Choose one of the two strings \(\mathcal W_j^\sigma\) and a private letter
\(t\). Put \(Z=E_j\land t\). For an input \(\theta\) at the next
boundary define \(F_j^\sigma(\theta)\) by the following conjunction.
The initial requirement is
\[
 I_j^\sigma=
 \begin{cases}
  \di{U_1}Z &\text{for an initial diamond},\\
  \bx{U_1}(E_j\to Z)&\text{for an initial box with \(k=1\)},\\
  \bx{U_1}(E_j\to\di{U_2}Z)&\text{for an initial box with \(k>1\)}.
 \end{cases}
\]
Conjoin \(\bx{U_1}(Z\to\theta)\) and, for each internal box at
position \(1<i<k\), the clause
\begin{equation}\label{eq:branch}
 \bx{U_1}\big((Z\to\di{U_i}Z)\land
             (\di{U_i}Z\to\di{U_{i+1}}Z)\big).
\end{equation}
For a final box with \(k>1\) also conjoin
\(\bx{U_1}(Z\to\bx{U_k}Z)\).
\end{defn}

\begin{lemma}\label{lem:block}
In each of the three frame classes,
\[
 F_j^\sigma(\theta)\Sat \mathcal W_j^\sigma(\theta),\qquad
 \md(F_j^\sigma(\theta))\leq \max(2,1+\md(\theta)).
\]
The continuation \(\theta\) occurs only once.
\end{lemma}
\begin{proof}
Every point reached inside the block is a \(U_1\)-successor of
its source, by transitivity and inclusion. The initial test provides
a marked point for the first diamond, also if that diamond follows
a guarded box. At a marked point before an internal box the first
part of~\eqref{eq:branch} gives a marked \(U_i\)-successor. By
\eqref{eq:rows} every \(U_i\)-successor sees this mark. There the
second part gives a marked \(U_{i+1}\)-successor for the next diamond.
The clause for a final box requires all its targets to be marked.
In the single-box case the initial requirement does this for the
guarded targets. Every final mark implies \(\theta\). The extra
first conjunct inside~\eqref{eq:branch} allows this argument even
when a marked point has no \(U_i\)-loop. The syntactic bounds
follow by inspection.
\end{proof}

\begin{example}[A block of length three]\label{ex:mark}
For \(a,ab,abc\), write \(Z=q\land p\). The three clauses
\[
 \di a Z,\quad K_a(Z\to\theta),\quad
 K_a\big((Z\to\di{ab} Z)\land(\di{ab} Z\to\di{abc} Z)\big)
\]
imply \(\di a(q\land\bx{ab}\di{abc}\theta)\).
One marked \(ab\)-class must meet the marked set in each of its
\(abc\)-subclasses. In the example the first guard is \(q\).
\end{example}

\subsection{Two trees of choices}\label{sec:signs}

For the positive string take \(t=p\), for the negative one
\(t=p'\) fresh. Define
\begin{align*}
 \Theta_d^+&=\di h E_d,&\Theta_d^-&=\neg\Theta_d^+,\\
 \Theta_j^\sigma&=F_j^\sigma(\Theta_{j+1}^\sigma)
                                      &&(1\leq j<d).
\end{align*}
The positive visible formula \(D\) is obtained from \(\Theta_1^+\)
by using \(\mathcal W_j^+\) in place of each \(F_j^+\).

\begin{lemma}[One shared letter]\label{lem:branch}
The implication \(\Theta_1^+\Sat\neg\Theta_1^-\) holds. Both inputs
have depth at most \(d\) and length \(O(m)\). Any Craig interpolant
for this implication has depth at least \(m\), also in \(\Lc\).
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:block} and monotonicity of each string in its
argument, \(\Theta_1^+\Sat D\) and \(\Theta_1^-\Sat\neg D\).
The syntactic bounds follow from the single occurrence of the
continuation. For \(d=1\) use two \(\neg q\)-points in different
\(h\)-classes, only one of which sees a \(q\)-point, and make a
second agent universal. This gives agreement at rank zero even in
\(\Lc\). One may conjoin \(p\) to the positive input if needed.

\step{The abstract choices}
For \(d>1\) build two finite trees of height \(m\), with root signs
\(+\) and \(-\). Use one edge level for each operator of \(D\),
including its last \(h\)-diamond. According to the next operator
in the positive string, give each node one child of each indicated
sign.
\[
 \begin{array}{c|cc}
     &\text{parent \(+\)}&\text{parent \(-\)}\\\hline
 \text{diamond}& +,- & -\\
 \text{box}    & + & +,-
 \end{array}
\]
Only the root and the ends of complete blocks are worlds. Intermediate
abstract nodes specify partitions of the next set of worlds.

\step{The equivalence relations}
For one block starting at a world \(x\), call the worlds reached at
the end of the block its leaves. An agent first appearing in \(U_i\)
acts as follows. If \(i=1\), make \(x\) and all these leaves a class.
If \(i>1\), partition just the leaves by their common prefix of
\(i-1\) choices within the block. The last singleton block is treated
by the first rule. Complete all unassigned classes by singletons.
At a shared boundary there is no conflict. An agent relating the
boundary to points in the next block lies in its first group, which
is disjoint from the preceding last group.

On the leaves the \(U_i\)-classes for \(i>1\) are exactly the
prefix classes of length \(i-1\), since some agent first appears
at \(i\). A \(U_1\)-step from \(x\) can reach the source and all
leaves. In general every group relation at a boundary point is
either identity there, a preceding prefix class, or a full class
consisting of a source and its leaves. Indeed the classes from
the same block are nested at the point, and classes from the two
adjacent blocks intersect only in that point.

\step{Valuations}
At the end of block \(j<d\) assign the bit making \(E_j\) true,
including \(E_0\) at the root. On final leaves let \(E_d\) hold
exactly at positive ones. In the first tree mark by \(p\) the
successive block ends before the last block along the always-positive
abstract path. In the other tree use \(p'\) on the always-negative
path. Leave the marks false elsewhere.

In either tree the selected path has the following property for the
string of its own sign. A diamond can follow the path, and at a
box the selected abstract parent has just one child. Thus in an
initial box all leaves have the same first choice, and the guard
excludes the source. At an internal box, any leaf in the marked
prefix class also shares the next prefix with the mark. This
verifies~\eqref{eq:branch}. For a final box that prefix class consists
only of the selected leaf. The guard keeps the mark at the source
from imposing a continuation there. Backward induction gives
\(\Theta_1^+\) at the first root and \(\Theta_1^-\) at the second.
For the last block a positive parent has a positive child, and
a negative one has no positive child and fails \(E_d\) itself.

\step{Matching the visible types}
Relate worlds at the same abstract level if their signs along the
two paths can differ only at levels
\begin{equation}\label{eq:inv}
                                i<m-r ,
\end{equation}
where \(r\) is the remaining rank. At rank zero their visible
colours agree. Each tree is connected and has both colours, already
at the root and the first boundary, so all palettes match too.

For a move to a block source truncate both paths. For a move into
a set of leaves retain the same required prefix, possibly empty
within that block, and reproduce the new suffix of signs. There
can be one exception at its first step. If a positive child is
missing at a diamond, use a negative child. If a negative child
is missing at a box, use a positive child. In either case, if the
suffix continues, the next operator alternates within this block.
The replacement child then has both options. All remaining signs
can be copied exactly. A first discrepancy of this kind requires
a prior difference at the parent, so the possible disagreement
advances by at most one abstract level. This proves~\eqref{eq:inv}
with \(r-1\) in both directions. The roots are related for \(r=m-1\).
Any interpolant has to separate them.
\end{proof}

In particular any uniform interpolant of the positive input after
forgetting \(p\) must imply \(\neg\Theta_1^-\), since \(p'\) is
allowed in a consequence. Its depth is at least \(m\). The proof
uses only a single visible bit even when the height of the inclusion
tree is large.

\subsection{A one-step obstruction in directed frames}\label{sec:four}

For \(n\geq2\) and a fixed agent \(h\), set
\begin{equation}\label{eq:Omega}
 \Omega=K_h(q\to p)\land\di h\cD(q\land\neg p),
 \qquad
 \Lambda=\di h\left(\bigvee_{j\ne h}\di j\cD q\right).
\end{equation}

\begin{prop}\label{prop:omega}
In the directed cases, \(\Lambda\) is a uniform interpolant of \(\Omega\)
of minimum depth two in \(\Lc\), even with only the individual modalities
and propositional common knowledge.
\end{prop}
\begin{proof}
A path witnessing \(q\land\neg p\) after the first \(h\)-step must use
some \(j\ne h\), since a run of \(h\)-steps collapses to one. Contract the
initial \(h\)-segment. At the target of the first different step,
\(\cD q\) is true even if the witness is that target, by its loop.
Thus \(\Omega\Sat\Lambda\).

For the reverse transfer take any model satisfying \(\Lambda\) and form
two copies indexed by \(0,1\). An \(h\)-step keeps the index.
Every other individual step can go to either index. Projection is a
bounded morphism for all groups, since a step keeping the index always
lifts. The frame laws are preserved. Put \(p\) exactly on copy zero.
From the root in copy zero, take the indicated \(h\)-step, change the
index at \(j\), and keep index one on the remaining path. This realizes
\(\Omega\) and preserves all \(p\)-free truth.

For the lower bound use four worlds. For each \(j\ne h\) use the
same column in the following table. Entries are unique successors.
\begin{equation}\label{eq:four}
\begin{array}{c|cc|cc|c}
 x & R_h & R_j & p & q & \Pal_{\{q\}}(x)\ \text{as truth values}\\
 \hline
 0&0&1&1&1&\{0,1\}\\
 1&2&1&0&1&\{0,1\}\\
 2&2&3&0&1&\{0,1\}\\
 3&3&3&0&0&\{0\}
\end{array}
\end{equation}
Both columns are idempotent functions, giving a \(\Kd\) frame.
The \(h\)-successors of \(0,1\) have the same visible rank-zero type,
the other individual successors coincide, and any intersection involving
both columns is empty at both points. Hence \(0\eqr{\{q\}}1 1\).
Point \(0\) satisfies \(\Omega\), whereas \(1\) falsifies \(\Lambda\),
since its \(h,j\)-path ends at \(3\).
\end{proof}

\begin{prop}[Failure of literal deletion]\label{prop:delete}
On both \(\Kf\) and \(\Kd\), with at least two individual modalities
and propositional common knowledge, deletion of the \(p\)-literals in
a depth-one canonical formula need not give a uniform interpolant.
It can also fail to define the bisimulation projection.
\end{prop}
\begin{proof}
In the singleton language take the depth-one pc-canonical formula
\(\delta\) of point \(0\) over \(\{p,q\}\) in~\eqref{eq:four}, using
\cite[Definition 22]{FLD}. The formula obtained by deleting the \(p\)
literals describes exactly the visible type. This follows by projecting
the colour and the sets of successor colours and reachable colours
in the canonical formula. The same projection principle holds at higher
ranks by recursion. Consequently \(1\Sat\delta^p\), while
\(\delta\Sat\Omega\Sat\Lambda\) and \(1\not\Sat\Lambda\).
Thus deletion even permits a point violating a visible consequence,
so that point cannot be bisimilar off \(p\) to any model of \(\delta\).
This disproves the deletion identity in \cite[Theorem 8]{FLD}.
\end{proof}

The example also tests \cite[Lemma 3]{FLD} with agent \(h\).
In the proposed \(h\)-cluster every point must have \(p\land q\) and
must reach a \(q\land\neg p\) point. A cluster bisimilar off \(p\)
to the \(h\)-successors of \(1\) can leave the cluster by another
agent only into a region permanently without \(q\). Thus the required
reachable colour cannot be supplied. The conclusion about existence
in \cite[Corollary 5]{FLD} for these systems follows instead from
Proposition~\ref{prop:upper}.

\subsection{Forcing the extra step at every positive depth}

\begin{prop}\label{prop:pc-lower}
In the two directed classes the optimal bound in \(\Lc\) in
Proposition~\ref{prop:upper} is \(L(d)+1\). Two letters suffice,
with input length \(O(L(d))\).
\end{prop}
\begin{proof}
Proposition~\ref{prop:omega} handles \(m=L(d)=1\).
For \(m>1\) use the first \(d-1\) blocks of Lemma~\ref{lem:branch}.
In \(\Omega,\Lambda\) replace the visible \(q\) by the literal \(E_d\).
In the recursion for the two signs take these final continuations
instead,
\[
                  \Theta_d^+=\Omega,\qquad
                  \Theta_d^-=\neg\Lambda .
\]
The implication \(\Theta_1^+\Sat\neg\Theta_1^-\) remains valid by
Lemma~\ref{lem:block} and \(\Omega\Sat\Lambda\). The two depths
are at most \(d,d+1\), respectively.

Use the signed models through abstract level \(m-1\). At each last
old world \(x\), the former \(h\)-class was a singleton because
\(h\notin G_{m-1}\). Replace the loop by \(xR_h y_x\), with
\(y_x\) a new \(E_d\)-world whose only \(h\)-successor is itself.
For each \(j\ne h\) give \(y_x\) the same private successor set \(V_x\).
It contains one \(\neg E_d\)-world and, exactly for positive \(x\),
one \(E_d\)-world. At each member of \(V_x\) give every agent other
than \(h\) the row \(V_x\), and use identity for \(h\).
This gives serial transitive Euclidean relations.
Keep the original marks at old worlds. In the first tree mark all
\(y_x\) by \(p\) and no member of \(V_x\).

At the selected positive \(x\), \(\Omega\) holds.
At the selected negative \(x\), \(\Lambda\) fails. The earlier block
tests still hold. In particular at the final old block its first
group is disjoint from \(h\), so the new points do not enter its row.
Consequently the roots satisfy the respective inputs.

All old points have the same visible palette in both models. Each
\(y_x\) also sees both colours, using its loop for \(E_d\). For old
points use~\eqref{eq:inv} with \(i<m+1-r\), starting with \(r=m\).
Old moves match as before. A move from \(x\) to \(y_x\) must be by
the singleton \(h\). If the signs disagree at level \(m-1\), at
most one move remained, so agreement at rank zero of the new points
suffices. When the signs agree the extensions are isomorphic.
This gives rank \(m\) agreement and proves the extra step.
\end{proof}

\section{A closed formula for the optimal depth}\label{sec:metric}

For a laminar family the search through reduced words has a simple
metric form. Write \(o\) for the root of \(T_{\F}\), \(h_i=\Dist(o,i)\)
for the depth of leaf \(i\), and \(d_T(x,y)\) for tree distance.
For two distinct leaves put
\[
  w(i,j)=|\{G\in\F\mid i\in G,\ j\notin G\}|
         =\frac{h_i-h_j+d_T(i,j)}{2}.
\]
It counts edges from \(i\) to the least common ancestor of \(i,j\).
Let \(M_k\) be the largest sum of weights over \(k\) transitions of
leaves with distinct neighbours, and \(M_0=0\).

\begin{lemma}\label{lem:weights}
For \(n\geq2\), \(L(d)=1+M_{d-1}\).
\end{lemma}
\begin{proof}
For \(d=1\) the identity is immediate. Otherwise take a longest word.
Its penultimate group is proper, since \(A\) admits no reduced
continuation. Replace the final group by a singleton outside the
penultimate one. The resulting last block has one letter. There must be \(d\) blocks,
since otherwise we could append a distinct singleton. For each block
choose a leaf in its first group. All groups of a nonfinal block
contain the chosen leaf \(i\) and omit the next chosen leaf \(j\).
There are at most \(w(i,j)\) of them. Conversely list all these
groups in increasing order for each transition and finish with the
last singleton. Each list starts at \(i\), and its largest member
is disjoint from the next singleton. This realizes the sum.
\end{proof}

We give the metric argument because the diameter alone does not determine
the two initial positive values. First, \(M_1=H\), since for any leaf
one can choose a second leaf in another root branch. Next,
\[
 M_2=\max_{i\ne j}\bigl(w(i,j)+h_j\bigr)=B.
\]
Both maxima can start at a fixed deepest leaf \(a\). For \(M_2\), take
a maximizing pair \(i,j\). The root paths to \(i,j\) separate at
their least common ancestor. The path to \(a\) can follow at most one
of the two branches beyond this vertex. Thus for some \(v\in\{i,j\}\)
the common prefix of the root paths to \(a,v\) is at most as long as
that for \(i,j\).
Keeping \(v\) and replacing the other leaf by \(a\) cannot diminish
the union of the two paths. The same argument starting with a diameter
pair shows that \(a\) is an endpoint of a diameter.

\begin{lemma}[Removing two transitions]\label{lem:tree-metric}
For all \(k\geq3\), \(M_k=M_{k-2}+D\).
\end{lemma}
\begin{proof}
The lower bound follows inductively with a maximizing sequence starting
at \(a\). Prepend a trip from \(a\) to a diametrically opposite leaf
and back. Its weight is \(D\).

For the upper bound we prove that for tree points \(x,y\) and leaves
\(u,v,w\),
\begin{align}
 &d_T(x,u)+d_T(u,v)+d_T(v,w)+d_T(w,y)\notag\\
 &\hspace{22mm}\leq 2D+
    \max_{z\ {\rm leaf}}\bigl(d_T(x,z)+d_T(z,y)\bigr).
 \label{eq:shorten}
\end{align}
Let \(c\) be a diameter midpoint, allowing an interior point of an
edge, and let \(R=D/2\). Every point \(t\) has \(r_t=d_T(c,t)\leq R\),
as is seen by measuring distances to the two endpoints. Write \(a(s,t)\)
for the common length of the paths from \(c\) to \(s,t\).
Using \(d_T(s,t)=r_s+r_t-2a(s,t)\), it suffices to find a leaf \(z\)
such that
\begin{align*}
 R-r_z+a(x,z)+a(z,y)
 \ \leq\ &
 \sum_{t\in(u,v,w)}(R-r_t)\\
 &{}+a(x,u)+a(u,v)+a(v,w)+a(w,y).
\end{align*}
Here the sum counts occurrences. Call the components after deleting
\(c\) branches. If \(x,y\) are in the same branch, or one equals
\(c\), take a diameter endpoint in a different branch. The left side
is zero. Otherwise \(x,y\) have distinct branches. Any of \(u,v,w\)
outside both branches will do. If \(u\) is on the \(x\)-side take
\(u\), and if \(w\) is on the \(y\)-side take \(w\).
In the remaining case \(u\) is on the \(y\)-side and \(w\) on the
\(x\)-side. If \(v\) is on the \(y\)-side, take whichever of \(u,v\)
has smaller overlap with \(y\). This overlap is at most \(a(u,v)\)
by uniqueness of tree paths. On the \(x\)-side use \(v,w\) in the
same way. This proves~\eqref{eq:shorten}.

For any sequence \(i_0,\dots,i_k\), twice its weight is
\[
 d_T(o,i_0)+\sum_{\nu=1}^k d_T(i_{\nu-1},i_\nu)-h_{i_k}.
\]
Apply~\eqref{eq:shorten} to \(o,i_0,i_1,i_2,i_3\). This removes two
transitions at a cost of at most \(2D\) in the doubled expression.
The maximizing replacement leaf can be taken different from \(i_3\),
since some other leaf is off the path from \(o\) to \(i_3\).
Thus \(M_k\leq M_{k-2}+D\).
\end{proof}

Lemmas~\ref{lem:weights} and~\ref{lem:tree-metric} give
\(L(d)=\len(d)\). Together with the preceding two sections this proves
Theorem~\ref{th:sharp}. The next example shows why the initial odd value depends on \(B\)
as well as the diameter controlling the later increments.

\begin{example}[A shared first edge]\label{ex:tree}
Take the singletons on \(a,b,c,d,e\) and add \(ab,cd,abcd\).
In the tree below the root \(A\) is added only for the calculation.
The path to \(a\) has length three. The longest path between leaves
has length four, for instance from \(a\) to \(c\). The two paths
from the root to \(a,c\) use five different edges since the first
edge is shared.
\begin{center}
\begin{tikzpicture}[x=1.17cm,y=.91cm,
 v/.style={rounded corners=2pt,draw=ink,minimum width=7mm,fill=white,inner sep=2.5pt},
 tr/.style={thick,ink!48},hot/.style={very thick,sea}]
\node[v,dashed] (A) at (0,0) {\(A\)};
\node[v] (l) at (-1,-1) {\(abcd\)};
\node[v] (e) at (1.55,-1) {\(e\)};
\node[v] (u) at (-2.45,-2) {\(ab\)};
\node[v] (v) at (.45,-2) {\(cd\)};
\foreach \x/\i in {-3.2/a,-1.7/b,-.3/c,1.2/d} \node[v] (\i) at (\x,-3) {\(\i\)};
\draw[tr] (A)--(e) (u)--(b) (v)--(d);
\draw[hot] (A)--(l) (l)--(u) (l)--(v) (u)--(a) (v)--(c);
\node[anchor=west] at (2.12,-1.15) {\(\begin{aligned}
 H&=3\\D&=4\\B&=5\end{aligned}\)};
\end{tikzpicture}
\end{center}
The two highlighted paths attain \(B\). Any pair involving \(e\)
covers at most four edges. Equation~\eqref{eq:depth} gives
\(\len(1),\ldots,\len(5)=1,4,6,8,10\), respectively.
At input depth two in the directed systems, propositional common
knowledge raises the required depth from four to five.
\end{example}

\subsection{Which depth sequences occur?}\label{sec:spectrum}

We can invert the formula. This gives a direct answer to the proposed
\(2d-1\) bound in the cases where uniform interpolation holds.

\begin{theorem}[Depth sequences for a fixed number of agents]\label{th:spectrum}
For \(n\geq2\) the triples occurring for laminar families on \(n\)
agents are exactly the integer triples with \(H\geq1\) and
\begin{equation}\label{eq:triples}
          H+1\leq D\leq B\leq
                 \min\{n,H+\lfloor D/2\rfloor\}.
\end{equation}
The least number of agents realizing a given feasible triple is \(B\).
Thus the first three values \(\len(2),\len(3),\len(4)\) determine
the entire sequence, and~\eqref{eq:triples} tests whether they can occur.
\end{theorem}
\begin{proof}
A deepest leaf and a leaf in a different root branch give
\(D\geq H+1\). A diameter path is included in the union of its
two root paths, giving \(D\leq B\). Such a union has length the
greater of the two leaf depths plus the shorter tail below their
least common ancestor. This tail has length at most \(\lfloor D/2\rfloor\).
Every internal vertex of the full tree has at least two children
because the singletons are present. A union with \(B\) edges has
two leaves, one vertex of outdegree two, and \(B-2\) vertices with
one child in the union. Each of the latter needs a separate leaf
off the union, proving \(B\leq n\).

Conversely, put \(s=B-D\). From the root take a path of length \(s\)
and then split it into two tails of lengths
\[
                            H-s,\qquad B-H .
\]
Both are positive, and \(s+B-H\leq H\) by~\eqref{eq:triples}.
The two endpoints give height \(H\), distance \(D\) and union size
\(B\). Add one leaf to each vertex with only one child and any further
leaves needed at the root. The first operation gives exactly \(B\)
leaves. An added leaf has depth at most \(H\). If two leaves lie
in different tails, neither tail length can increase. For a pair
lying along a single root path with one leaf branching off earlier,
the union has at most \(H+1\) edges, as does a pair involving a
new root leaf. Thus none of the maxima increases. Take as groups
the sets of descendant leaves of the resulting vertices.
\end{proof}

\begin{cor}\label{cor:extremal}
Over all laminar families on \(n\geq2\) agents, the smallest and
largest possible \(\len(d)\), simultaneously at all \(d\geq1\), are
\[
                       d,\qquad n\lfloor d/2\rfloor+(d\bmod 2).
\]
The bound \(\len(d)\leq2d-1\) holds for every \(d\geq1\) exactly
when all proper nonsingleton groups are pairwise disjoint.
Equality holds at every positive depth exactly when there are also
at least two such groups.
\end{cor}
\begin{proof}
The extremal triples in coordinatewise order are \((1,2,2)\) and
\((n-1,n,n)\). The latter is realized by a chain of initial segments
together with all singletons. The bound at \(d=2\) requires \(H\leq2\),
which in a laminar family means precisely the disjointness condition.
Then \(D,B\leq4\), which suffices by~\eqref{eq:depth}. Equality at
every depth requires \((H,D,B)=(2,4,4)\), equivalently two distinct
root branches of height two and no deeper branch.
\end{proof}

The corollary applies as written in \(\Ld\) and in \(\Lc\) over
\(\Sf\). In the directed cases of \(\Lc\) one adds one to the two
extremal values, and \(2d-1\) already fails at \(d=1\).

\subsection{If individual operators may be omitted}\label{sec:omit}

In this subsection alone let \(\F\) be any nonempty family of nonempty
subsets of \(A\). Use only Boolean operations and its named boxes.
The classification then depends on the inclusion order. For example,
the two groups \(ab,ac\) alone behave like two separate modalities.
Adding the single modality for \(a\) changes the answer.

Call a lower bound of \(G,H\) a member of \(\F\) contained in both.
Say that the order is a forest if the groups containing any fixed
member form a chain. We use \emph{leaf} for a minimal member.

\begin{theorem}\label{th:omit}
In \(\Ld\) over any of the three frame classes, uniform interpolation
holds exactly for forests. The first failure has depth one if some
pair has lower bounds but no greatest lower bound. Otherwise the
first failure for a nonforest has depth two.

In a forest write \(t\) for the number of members containing every
leaf. If there are at least two leaves, adjoin a virtual root when
there are several maximal elements, and take as \(o\) the least
common ancestor of all leaves. Compute \(H,D,B\) in the subtree
rooted at \(o\). Then at \(d\geq2\) the optimal bound is
\begin{equation}\label{eq:omit}
     \max(1,t)+
       \begin{cases}
        H+sD&d=2s+2,\\
        B+sD&d=2s+3 .
       \end{cases}
\end{equation}
For a single leaf the bound at \(d\geq2\) is the chain length
\(|\F|\). At depths zero and one the respective bounds for a forest
are zero and one.
\end{theorem}
\begin{proof}
\step{Obstructions}
Two incomparable members \(G,H\) above a named \(U\) give
Proposition~\ref{prop:cross} with \(K_a\) replaced by \(\bx U\).
Every step is still a \(U\)-step and the same model works. If
there are lower bounds but no greatest one, take two distinct
maximal ones \(U,V\). The construction of Proposition~\ref{prop:meet}
uses only the fact that no named subgroup of \(G\cap H\) contains
\(U\cup V\). It therefore gives the stated failure at depth one.

\step{Realizing the named relations}
Apply the tree construction of Lemma~\ref{lem:tree} with labels
in \(\F\), still saturating each underlying individual relation.
The path criterion holds verbatim for the named groups. In \(\Kd\)
there is one extra point to check. A missing successor for an
individual \(i\) whose singleton is unnamed can be supplied at such
a node \(x\) by a fresh private point, reached by \(i\) only, having
just its own loops for all agents. Before this addition \(x\) had
no incoming \(i\)-edge either, by Euclideanness. Use a separate
point for every such deficiency. This restores seriality and creates
no named edge from any old point. It therefore preserves all
\(\Ld\)-truth there. Singleton labels in \(\F\) have their ordinary
lifting requirement and hence already supply seriality.

\step{Upper bounds}
Keep the definition of a reduced word. Start a block when consecutive
labels have no lower bound. In a forest every other reduced change
is a strict increase. Use~\eqref{eq:word} with these blocks. The
interior construction of Proposition~\ref{prop:upper} is unchanged.
On the boundary, instead of testing a nonempty set intersection,
require that the labels since the last interior point have a common
lower bound. Use their greatest lower bound as \(I_y\). It exists
in the depth-one case by successive binary meets whenever a common
lower bound exists, and in a forest it is the first label of the
increasing segment. When no lower bound exists, continue with just
the visible model. At depth one this construction uses only the
root as interior, also for nonforests with the stated meet condition.

Indeed, every segment in a named \(G\)-component has labels containing
\(G\), so its descending part stays inside one block in the forest
case. At depth one it retains \(G\) as a common lower bound. Thus
each move from an interior node still has the required full image,
using \(G\subseteq I_y\) on the boundary. The top of the component
supplies all lifts in the reverse direction. This is precisely the
rank induction in Proposition~\ref{prop:upper} without the palette
part. After the seriality adjustment the old points still form a
submodel closed under all named steps. The projection there transfers
the visible consequences.

\step{Lower bounds}
For a longest reduced word, complete blocks as in the definition
above. If the last block is a single letter and there are \(d\)
blocks, use the construction of Lemma~\ref{lem:branch} with that
letter in place of \(h\). Otherwise there are at most \(d-1\)
blocks, since deleting the last letter still leaves fewer than \(d\).
Apply the same compression to \emph{all} blocks and end with a
fresh visible atom in place of the last diamond. Assign this atom
on the final leaves exactly for positive sign and false elsewhere.
The last block costs depth at most two and every preceding block
adds at most one. The matching proof counts all \(m\) choices,
including the last one, so still gives agreement at rank \(m-1\).
At \(d=1\), a single box on one visible letter already suffices.

There is one change to the models in this argument. Two successive
blocks might have an unnamed agent in common. First build a
pseudo-model, assigning the prefix classes in
Lemma~\ref{lem:branch} directly to each named \(G\). Use as entry
position the least \(i\) with \(G\subseteq U_i\), if any. A named
group cannot occur in the preceding last label and the next first
label, by the block rule. This is a consistent family of equivalences
nested under inclusion of the labels. For a smaller group the entry
position can only be earlier, so its partition is coarser. Thus all
the required evaluations and matching steps hold. The full saturated
path tree and seriality repair above transfer them to genuine models
by a bounded morphism on the named part. This proves sharpness.

\step{Evaluating the maximum}
For one leaf the order is a chain, so a reduced word strictly increases,
and the entire chain is available at \(d=2\). Otherwise define \(w(i,j)\)
as the number of named groups containing leaf \(i\) but not leaf \(j\).
It is the length from \(i\) up to the least common ancestor of \(i,j\)
in the reduced tree rooted at \(o\). The number of groups containing
\(i\) is \(h_i+t\), with \(h_i=d_T(o,i)\), and \(\max_{j\ne i}w(i,j)=h_i\).

A word with exactly \(d\) blocks has a final block of length one
by~\eqref{eq:word}. Its greatest possible length is \(M_{d-1}+1\)
by the listing argument of Lemma~\ref{lem:weights}. For a word with
\(b\leq d-1\) blocks the last block may instead use its entire chain.
The greatest length is then
\[
  \max_{i_1,\dots,i_b}
   \left(\sum_{j=1}^{b-1}w(i_j,i_{j+1})+h_{i_b}+t\right)=M_b+t ,
\]
where neighbours must differ. The upper estimate uses a leaf in the
first group of each block. For attainment list the groups counted by
each weight and take all ancestors in the last block. Successive lists
have no common lower bound across the join, since the next list starts
at a minimal member omitted by the preceding list. The numbers \(M_b\)
increase, so the two alternatives give \(M_{d-1}+\max(1,t)\).
The proof of Lemma~\ref{lem:tree-metric} and the formulas for \(M_1,M_2\)
use only that the root has at least two branches. Unary vertices below
it are harmless. This proves~\eqref{eq:omit}.
\end{proof}

All subsequent sections again assume that every individual modality
is present.
\section{Finite models and a relative size bound}\label{sec:filtration}

The upper bounds above use infinite trees. To compute \(U_r\) and to
pass between arbitrary and finite consequence, we need a finite model
argument that preserves genuine intersections. A quotient that keeps
each individual edge separately can create unintended group edges.
We attach one bit to each incidence of a group box with one of its
agents. Agreement of all participants then preserves the box. A related
finite representation problem for epistemic pseudo-models is discussed
in Baltag's workshop abstract \cite{Baltag}. We include the full
construction needed here, in particular the directed case and the
bound relative to a prescribed target.

Let \(\Sigma\) be finite, closed under subformulas, using boxes as
primitives. For every \(C\alpha\in\Sigma\) also include
\(\bx i(\alpha\land C\alpha)\) for \(i\in A\) and their subformulas.
This enlarges a finite set only finitely. Set
\[
  b(\Sigma)=|\Sigma|+n+
        \sum_{\bx G\theta\in\Sigma}(|G|-1).
\]

\begin{lemma}[Finite fibres]\label{lem:filter}
Let \(f\) take the worlds of a model \(M\) to a frame \(N\) in the same
class, preserving each individual edge. There is a model \(M'\) over
\(N\) with at most \(2^{b(\Sigma)}\) worlds over each point, such that
every world of \(M\) has representatives over its image agreeing on
\(\Sigma\). If \(f\) is a bounded morphism for \(\F\), so is the new
projection. Any letters read through \(f\) can still be read through
the new projection.
\end{lemma}
\begin{proof}
For each \(x\) let \(t_x\) be its truth assignment on \(\Sigma\).
Start with all pairs \((f(x),t_x)\). A copy of \((u,t)\) also specifies
a set \(J\subseteq A\) and bits \(e_{\sigma,i}\) for each
\(\sigma=\bx G\theta\in\Sigma\) and \(i\in G\). Impose
\begin{align}
  G\subseteq J,\ t(\bx G\theta)=1&\ \Longrightarrow\ t(\theta)=1,
     \label{eq:mask}\\
  \sum_{i\in G}e_{\sigma,i}&=t(\sigma)\pmod 2 .
     \label{eq:parity}
\end{align}
In \(\Sf\) use just \(J=A\), which is admissible by reflexivity.
Otherwise \(J=\zero\) is always admissible. Use all copies satisfying
the conditions. This gives the stated bound because one bit per box
is determined by the others. Read letters in \(\Sigma\) from \(t\),
and any designated pulled-back letters from \(u\), consistently on
the overlap.

For \(z=(u,t,J,e)\) and \(z'=(u',t',J',e')\) put
\[
 zR'_i z'\quad\Longleftrightarrow\quad
 uR_i^N u',\quad i\in J',\quad
 e_{\sigma,i}=e'_{\sigma,i}\text{ for every box involving }i.
\]
Use the literal intersections for all groups. The \(i\)-rows are equal
along \(i\)-edges by~\eqref{eq:rows}, and the new relations are reflexive
in \(\Sf\). If \(zR'_Gz'\), equation~\eqref{eq:parity} preserves the
truth bit of every \(G\)-box, and~\eqref{eq:mask} gives its body at
the target when the bit is one.

Every original \(G\)-step \(xR_G^M y\) lifts from \emph{each} copy
of \((f(x),t_x)\) to a copy of \((f(y),t_y)\). In the directed cases use
target mask \(G\), since \(y\) has all loops for subgroups of \(G\).
In \(\Sf\) keep mask \(A\). Copy all bits indexed by agents in \(G\).
For a box indexed by \(H\subseteq G\), all its bits are forced,
and their parity is correct by~\eqref{eq:rows} for \(H\). For any
other box at least one bit remains free, so its parity can be set
independently. This proves lifting, in particular seriality in \(\Kd\).
If \(f\) has the back property, first lift a step from \(N\) to \(M\)
and then use this construction. The new projection has that property too.

Truth on \(\Sigma\) now follows by induction. Positive boxes use
\eqref{eq:mask}--\eqref{eq:parity} and negative ones lift a witnessing
step. A false \(C\alpha\) lifts its witnessing path. For a true
\(C\alpha\), every recorded \(\bx i(\alpha\land C\alpha)\) is true.
Along any new \(i\)-step, the target assignment must therefore contain
both \(\alpha\) and \(C\alpha\). Iteration proves that all positive
endpoints satisfy \(\alpha\), using the induction hypothesis only for
\(\alpha\). There is no induction on the larger auxiliary boxes here.
\end{proof}

\begin{cor}\label{cor:finite}
Satisfiability, consequence and equivalence in the two languages are
decidable for each finite family and each of the three frame classes.
Local consequence is unchanged by restriction to finite models, and
so are uniform interpolation and its minimum depth. For fixed \(r\),
\(U_r\) can be computed effectively.
\end{cor}
\begin{proof}
Map every point to the sole world of the all-reflexive one-point frame
and apply Lemma~\ref{lem:filter}. Preservation of edges suffices for
this application. Enumerate models up to the resulting finite bound
for the tested formula. For \(U_r\), enumerate the finitely many
formal types given by~\eqref{eq:type} and test consistency of each
characteristic formula with \(\varphi\). Finally~\eqref{eq:UI} uses
only instances of local consequence.
\end{proof}

The relative version gives more than equivalence of consequence
relations. In the positive cases of Lemma~\ref{lem:lift}, if a finite
\(N,t\) satisfies \(U_r\), there is a model of \(\varphi\) mapping to it
as in that lemma with at most \(2^{b(\Sigma)}|N|\) points, taking
\(\Sigma\) to be the indicated closure of \(\varphi\). Here we require
truth of \(\varphi\) and preservation of the visible theory, without
requiring preservation of all other rank-\(d\) input formulas.

\section{Deciding the depth-one case for every family}\label{sec:rankone}

Suppose some nonempty intersection is missing. By
Proposition~\ref{prop:meet} some inputs of depth one have no uniform
interpolant. Could other inputs of that same depth have interpolants
of arbitrarily high minimum depth? The answer changes between depths
one and two.

\begin{theorem}[Depth-one dichotomy]\label{th:rankone}
Let \(n\geq2\) and \(\md(\varphi)\leq1\). For any family \(\F\),
existence of a uniform interpolant is decidable by a finite test.
If one exists, its minimum depth is at most \(1+\eps\), where
\(\eps=1\) for the directed classes in \(\Lc\) and \(0\) otherwise.
Moreover, the interpolant then defines the class of points admitting
a bounded morphism lift satisfying \(\varphi\), preserving all letters
outside \(P\setminus Q\).
\end{theorem}

We give the test and its proof. The issue at depth one is simultaneous
colour assignment at an endpoint subject to several root boxes.
Along a path, the set of agents common to all its labels can shrink.
As long as that set persists, all its named subgroups still impose
their original boxes.

\subsection{Data seen from the root}

Let \(\pi\) restrict \(P\)-colours to \(Q\). For a realizable
rank-one \(P\)-type \(T\), write \(X_G(T)\) for the set of
\(P\)-colours in its \(G\)-row. In \(\Lc\) write \(\Pi_i(T)\) for
the common \(P\)-palette of the individual \(i\)-successors, using
the empty set for an empty row. This is well-defined by mutual
accessibility. The root palette is the union of the \(\Pi_i(T)\),
since every individual successor has a loop. If \(X_G(T)\ne\zero\)
then all \(\Pi_i(T)\) for \(i\in G\) coincide.

\begin{defn}[Root data and admissibility]\label{def:data}
The \emph{visible data} \(\sigma\) at a point consist of the rank-one
\(Q\)-type and, only in the directed cases of \(\Lc\), the sets
\begin{equation}\label{eq:exits}
 E_i=\left\{v\subseteq Q\ \middle|\
      \di i\bigvee_{j\ne i}\di j\cD\beta_v\text{ holds at the point}\right\}.
\end{equation}
Recall that \(\beta_v\) is the minterm for \(v\). Thus a specification
of the data has depth at most \(1+\eps\). Write \(Y_G\) for the
visible colours of the \(G\)-row in \(\sigma\).

Call \(T\) \emph{admissible} for \(\sigma\) if it satisfies \(\varphi\),
its restriction to \(Q\) is the specified rank-one type and, when
the exit sets are included,
\begin{equation}\label{eq:admissible}
      \pi\bigl(\Pi_i(T)\setminus X_{\{i\}}(T)\bigr)\subseteq E_i
                        \qquad(i\in A).
\end{equation}
We use \(\pi\) also for direct image of sets of colours.
\end{defn}
The actual type of a point of \(\varphi\) is admissible. Indeed a
colour reachable from its \(i\)-row but absent in that row needs a
change of agent. Contract the initial \(i\)-steps and use the loop
at the first different target if the witnessing path ends there.

Let \(\mathcal I\) consist of all nonempty intersections of nonempty
subfamilies of \(\F\). For \(I\in\mathcal I\), put
\[
  W_I(T)=\bigcap_{\substack{H\in\F\\ H\subseteq I}} X_H(T),\qquad
  D_I(\sigma)=
  \begin{cases}
    \displaystyle\bigcap_{\substack{H\in\F\\ H\subseteq I}}Y_H
          &\text{if some \(G\in\F\) contains \(I\) and \(Y_G\ne\zero\)},\\[2pt]
    \zero&\text{otherwise.}
  \end{cases}
\]
On a path of positive length with labels all containing \(I\), every
endpoint must be a successor of the root for each named \(H\subseteq I\).
Hence its visible colour belongs to \(D_I(\sigma)\). In a model with
full type \(T\) that colour must also belong to \(\pi W_I(T)\).
For \(I\in\F\), admissibility gives equality of the two sets.
Projection need not commute with the intersection for other \(I\).

\begin{prop}[Finite test]\label{prop:testone}
For every visible data value \(\sigma\) occurring at a point satisfying
\(\varphi\), ask whether there exists one admissible \(T\) such that
\begin{equation}\label{eq:depthonetest}
                 D_I(\sigma)\ \subseteq\ \pi W_I(T)
                 \qquad(I\in\mathcal I\setminus\F).
\end{equation}
If every answer is positive, the disjunction of those occurring
data values is a uniform interpolant with the lifting property of
Theorem~\ref{th:rankone}. If any answer is negative, there is no
uniform interpolant.
\end{prop}

\begin{example}[A colour that has two incompatible extensions]\label{ex:rankone}
Take the singletons on \(a,b,c,d\) together with \(abc,abd\).
Only the intersection \(I=ab\) is missing. In \(\Ld\) let
\(\varphi=K_a p\land K_b(q\to\neg p)\). Use three points \(o,x,y\)
in \(\Sf\), with \(a\)-class \(\{o,x\}\), \(b\)-class \(\{o,y\}\),
and all other classes singletons. Make \(q\) true at \(x,y\) and \(p\)
true at \(o,x\). Then \(o\Sat\varphi\). For the data \(\sigma\) at \(o\)
over \(Q=\{q\}\) we obtain
\[
\begin{array}{c|c|c}
  H &Y_H&\text{possible value of \(p\) at a \(q\)-point in the row}\\
  \hline
  a&\{0,1\}&1\\
  b&\{0,1\}&0\\
  abc,abd&\{0\}&\text{no such point}
\end{array}
\]
Here \(0,1\) denote the two visible colours. Hence \(1\in D_{ab}(\sigma)\).
For \emph{every} admissible \(T\), the two boxes force opposite
extensions of colour \(1\). Thus \(1\notin\pi W_{ab}(T)\).
One occurring data value suffices to reject existence. If the second
box is changed to \(K_b(q\to p)\), setting \(p\) true everywhere
works on every frame, so the test passes with interpolant \(\top\).
\end{example}

\subsection{Why passing the test suffices}

Take \((N,x)\) with occurring data \(\sigma\) and choose \(T\) as in
the test. Use the full saturated path tree of \(N,x\). Give the root
the \(P\)-colour of \(T\). For a nonempty path whose labels have
nonempty intersection \(I\), use all extensions of its final
\(Q\)-colour in \(W_I(T)\), as separate copies. There is at least one
by~\eqref{eq:depthonetest} and the observation for \(I\in\F\).
For a path with empty intersection choose arbitrary extensions in
\(\Ld\). In \(\Lc\), let \(i\) belong to the first label and use
all matching extensions in \(\Pi_i(T)\). They exist by equality of the
visible successor palettes. Make the choices independently at every
successive node and pull all other visible letters back from \(N\).
The resulting projection is a bounded morphism.

Every \(G\)-successor of the root has colour in \(X_G(T)\) by the
path criterion, including the root itself in \(\Sf\). Every colour
in that set is obtained using a direct \(G\)-child, since
\(W_G(T)=X_G(T)\). In \(\Lc\) all points below an initial edge
labelled \(G\) have colours in the common palette for \(i\in G\).
An individual step between two different first branches requires a
common agent in their initial labels, so these palettes coincide.
A return to the root is possible only in \(\Sf\), where all palettes
agree and include the root colour. Thus no successor sees an
unprescribed colour.

To obtain all of \(\Pi_i(T)\) from any \(i\)-successor, first use the
direct \(i\)-children for the colours of \(X_{\{i\}}(T)\). For any
remaining colour, condition~\eqref{eq:admissible} gives a visible path
starting with \(i,j\) for \(j\ne i\), ending at its projection.
In \(\Sf\) use reflexive steps \(i,j\) followed by a path to the
required visible colour. The full tree supplies the path starting
at a direct \(i\)-child, reachable from every \(i\)-successor.
The intersection after the first two steps is empty, so the desired
extension is available at the end. This realizes the palettes at all
successors and at the root. The root therefore has type \(T\).
The lifting argument of Lemma~\ref{lem:lift} proves the assertion.

\subsection{Why failure cannot be repaired at any larger rank}

Fix a failing \(\sigma\), witnessed by a model \((M,s)\) of \(\varphi\)
with full type \(T_0\). We construct, for each \(r\), two points of the
same visible rank-\(r\) type. The first has type \(T_0\). The second
has data \(\sigma\) and realizes \emph{every} colour from \(D_I(\sigma)\)
at the end of a chosen path with labels containing \(I\), simultaneously
for all missing intersections. We work with pseudo-models. The full
path construction of Lemma~\ref{lem:tree} then transfers all formulas
at either point to genuine models.

Index the following construction by the finite set of pairs
\[
 \mathcal J=\{(I,v)\mid I\in\mathcal I\setminus\F,\quad
                               v\in D_I(\sigma)\}.
\]
For \(e=(I,v)\) choose a list of labels with intersection \(I\) whose
first label \(G_e\) has nonempty \(Y_{G_e}\). One can prepend that label
to any list witnessing the intersection. Repeat the list periodically
to obtain a word \(w_e\) of length \(m_e\). If its period is \(l_e\),
take a multiple \(m_e>(r+1)l_e\). Every \(l_e\) consecutive labels
intersect in \(I\). Choose \(g_e\in X_{G_e}(T_0)\).

\step{The base tree}
Use a root \(o\). In the directed cases call \(i\) inactive if it
belongs to no group \(G\) of size at least two with \(Y_G\ne\zero\).
There are no inactive agents in the construction for \(\Sf\).
\begin{itemize}
\item Add a direct \(G\)-child of colour \(\lambda\) for every
\(\lambda\in X_G(T_0)\), omitting singleton labels for inactive agents.
\item Add a branch with word \(w_e\) for every \(e\in\mathcal J\),
initially with constant colour \(g_e\). Only its last colour will
change in some copies.
\item In \(\Lc\) for each noninactive \(i\) with nonempty row, use
one of its direct singleton children. Give it children labelled by
a fixed singleton \(j\ne i\), one of every colour in \(\Pi_i(T_0)\).
\end{itemize}
For each \(H\in\F\) use the components of tree edges carrying \(H\).
In \(\Sf\) use the complete relation in each component. In the
directed cases take all targets in the component \emph{except the
original root \(o\)}, even for components whose top is elsewhere.
These primitive relations are nested, with equal rows along edges.
Their nonroot points have loops. For each inactive agent attach a
separate copy of \(M\), giving \(o\) its original \(i\)-row in this
copy and no other steps into it. There are no steps back. This is
consistent since every nonsingleton root row involving \(i\) was
empty. The resulting base is a pseudo-model in the required class.

\step{Copies and colours}
For \(e=(I,v)\), let \(\mathcal K_e\) be the maximal named subgroups
of \(I\). Use copies of the entire base indexed by
\[
                 z\in\prod_{e\in\mathcal J}\{0,1\}^{\mathcal K_e}.
\]
An \(H\)-step between copies must project to a base \(H\)-step.
It may change exactly those coordinates \((e,K)\) for which
\(H\subseteq K\), in the sense that any subset of these bits may be
flipped. This is a product with nested equivalence relations, so
the pseudo-frame laws persist.

Keep the root colour of \(T_0\) in each copy. At the endpoint of
branch \(e=(I,v)\), keep \(g_e\) if the block \(z_e\) has even parity.
For odd parity, choose a bit \(K\) of this block which is one and
assign a colour of \(X_K(T_0)\) projecting to \(v\), possible since
\(v\in D_I(\sigma)\). Keep all remaining colours as before.

\step{The two roots}
At the all-zero root the full type is \(T_0\). To check the only
possible new colour constraint, suppose the changed endpoint of
branch \(e\) is an \(H\)-successor of this root. Then \(H\subseteq I\),
and every one-bit of \(z_e\) belongs to a \(K\) containing \(H\).
Thus the chosen colour is in \(X_H(T_0)\). Unchanged branch points
meet all their root boxes by \(H\subseteq G_e\). Direct children and
attached copies supply the required rows.

At every copy of \(o\) the visible data are \(\sigma\).
For the visible row condition, an endpoint seen by \(H\) has either
the original colour projected to \(Q\) or \(v\in Y_H\).
For \(\Lc\), each branch stays within the palette of its initial
label. At a changed endpoint this follows from \(K\subseteq G_e\)
and a common agent in \(K\). Branches joined by an individual step
have the same prescribed palette. The extra children at the singleton
branches realize every required colour from the corresponding row.
Inactive rows retain their original palettes and exits, since the
projection from their attached copies onto \(M\) lifts every step.
For each noninactive \(i\) in the directed case the exit set is
already the entire visible \(i\)-palette in \(M\), using a successor
shared with some \(j\ne i\) and its \(j\)-loop. The additional children
give that same exit set in the construction. This also verifies the
full palette assertion for the all-zero root.

Choose the second root with odd parity in every block. By keeping
its index throughout each branch, the prescribed \(w_e\)-path to
colour \(v\) is realized for every \(e=(I,v)\).

\step{Matching to arbitrary rank}
For a base point \(y\) put \(h_e(y)\) equal to its position on
branch \(e\), or zero elsewhere. Compare copies of the same point
with indices \(z,z'\). With \(k\) moves left require
\[
       h_e(y)+k l_e<m_e
       \quad\text{whenever \(z_e,z'_e\) have different parity}.
\]
This holds initially for \(k=r\), and gives equal visible colours.
In \(\Lc\) the visible palettes agree too. All tree points in a given
first branch see its prescribed palette, since individual steps within
the branch can be reversed away from the root. For attached points use
the projection onto \(M\).

Copy any base \(H\)-step in either direction of the comparison.
If \(H\subseteq I\), a bit of block \(e\) can be changed to match
the resulting parity because some \(K\in\mathcal K_e\) contains \(H\).
If \(H\not\subseteq I\), the block cannot change on either side.
Then no segment of \(l_e\) consecutive branch edges carries \(H\),
so \(h_e\) can increase by at most \(l_e\). The requirements are
preserved with \(k-1\) moves left, proving the rank agreement.

\step{A separating consequence}
For each \(e=(I,v)\) let \([w_e]\) be the composition of its boxes.
Write \(\widehat\sigma\) for a formula specifying the visible data.
We claim that \(\varphi\) entails
\[
 \widehat\sigma\ \longrightarrow\
 \bigvee_{T\ {\rm admissible\ for}\ \sigma}
 \ \bigwedge_{\substack{e=(I,v)\in\mathcal J\\ v\notin\pi W_I(T)}}
                    [w_e]\neg\beta_v .
\]
Indeed use the actual full type at a point of \(\varphi\) with
data \(\sigma\). At the second root each disjunct fails, since every
admissible \(T\) fails at least one inclusion and every corresponding
path is present. Thus no interpolant of depth \(r\) exists. This proves
Proposition~\ref{prop:testone}. All satisfiability and occurrence tests
in it are effective by Corollary~\ref{cor:finite}, completing the proof
of Theorem~\ref{th:rankone}.

The bound is attained for every family with \(n\geq2\), using the
examples of Section~\ref{sec:lower}. Hence the discontinuity at depth
two in Theorem~\ref{th:exists} persists even if one disregards \emph{all}
inputs without a uniform interpolant.
\section{How deep can an existing interpolant be?}\label{sec:finite}

We now turn to the depth-two assertions of Theorem~\ref{th:exists}.
The present section gives the exact range of output depths when
the alphabet may grow and a finite interval for a small alphabet.
Section~\ref{sec:machines} then relates this to input length and
gives the joint estimate for depth and alphabet size.
Section~\ref{sec:rankone} handles depth one. Throughout this section,
\(G,H\) cross, \(a\in G\cap H\), \(X=\bx G\) and \(Y=\bx H\).
We use the following sufficient test. Suppose a visible formula is a
consequence of the input and every model of it can be made a model of
the input at the same point by changing just \(p\). Then it is a
uniform interpolant, since every \(p\)-free formula keeps its truth value.
For a lower bound it now suffices to separate two points by the visible
formula and to match their types up to the preceding rank.

\subsection{An exponential gap in the input length}\label{sec:counter}

Fix \(m\geq2\). Use \(s=\lceil\log_2m\rceil\) visible letters
\(x_0,\dots,x_{s-1}\) as bits in increasing order of significance and
\(s\) more letters \(c_j\) for the carries. Let \(Z,E\) be the bit
minterms for \(0,m-1\), respectively. Define
\begin{align*}
 T\theta&=(\neg x_0\to Y(x_0\to\theta))
                 \land(x_0\to X(\neg x_0\to\theta)),\\
 B_0&=c_0\land\bigwedge_{j=0}^{s-2}(c_{j+1}\leftrightarrow(c_j\land x_j)),
 &u_j&=x_j\mathbin{\oplus}c_j .
\end{align*}
Thus \(T\) quantifies over opposite-parity successors along a relation
chosen by the current parity. The following visible constraint requires
them to increment the counter whenever the value is different from \(m-1\).
\[
 \Pi=K_a\left(B_0\land\left(\neg E\to
     \bigwedge_{j<s}\big((u_j\to T x_j)\land(\neg u_j\to T\neg x_j)\big)
                                      \right)\right).
\]
Only runs from zero will be used. No overflow occurs on them before
the designated final value. With a further visible letter \(q\), put
\begin{align}
 \Phi_m&=\Pi\land X(Z\to p)\land
   K_a\bigl(p\to((E\to\neg q)\land(\neg E\to Tp))\bigr),\label{eq:counter-in}\\
 \Psi_m&=\Pi\land X(Z\to T^{m-1}\neg q).\label{eq:counter-out}
\end{align}
Each bit contributes a bounded number of symbols to~\eqref{eq:counter-in}.
The input has depth two.

Starting with a zero-valued \(X\)-successor, every designated step before
the last value increases the counter by one. All visited points remain
\(a\)-successors of the root. Thus \(\Phi_m\Sat\Psi_m\). Conversely, mark by
\(p\) the zero-valued \(X\)-successors and all points reached from them by
at most \(m-1\) designated steps. The counter fixes the number of steps
to each marked point. At step \(m-1\), \(\neg q\) follows from
\eqref{eq:counter-out}. Before that step all designated successors are
marked. This proves uniform interpolation by the test above.

For sharpness take two paths \(0,\ldots,m\) as in
Proposition~\ref{prop:cross}, with one common universal relation for
each agent of \(G\cap H\) and the two pairings separately on each path.
At position \(i\) put the value \(\max(0,i-1)\) with correct carries.
Only the second terminal point has \(q\). At position zero the only
\(Y\)-successor has the same parity. From position one up to \(m-1\)
the designated step goes forward. Both roots satisfy \(\Pi\), and
\(\Psi_m\) holds just at the first root among the two. The matching of
equal positions up to rank \(r\) for \(i+r<m\) works as before. In
particular, the visible roots agree to rank \(m-1\), proving optimality.

\subsection{Two retained letters can force depth 62}\label{sec:profiles}

Let \(A=\{a,b,c\}\), \(G=ab\) and \(H=ac\). The following construction
uses one forgotten letter \(p\) and \(k\geq2\) visible letters. It stores
a finite control state in the colours visible to an individual and a
group. In particular it uses both \(K_b\) and \(X\), and both \(K_c\)
and \(Y\).

\begin{prop}\label{prop:profiles}
Put \(h=2^{k-1}\). Every minimum depth in the interval
\begin{equation}\label{eq:interval}
 2\ \leq\ m\ \leq\ 2+2h\,3^{h-1}(3^h-2^h)
\end{equation}
is attained by forgetting one letter from an input of depth two with
\(k\) visible letters. This also holds with propositional common knowledge.
\end{prop}
\begin{proof}
Divide the \(2h\) visible colours into two palettes
\(E_0,\ldots,E_{h-1}\) and \(O_0,\ldots,O_{h-1}\), using the colour names
also for their minterms. The \(X\)-profile at a point gives each colour
one of three digits,
\[
\begin{array}{cl}
 0&\text{absent among the \(b\)-successors},\\
 1&\text{present among the \(b\)-successors but absent among the \(ab\)-successors},\\
 2&\text{present among the \(ab\)-successors}.
\end{array}
\]
Define the \(Y\)-profile using \(c,ac\). A profile test has depth one.
By~\eqref{eq:rows}, an \(X\)-step preserves the \(X\)-profile and a
\(Y\)-step preserves the \(Y\)-profile. This holds on directed frames too.

\step{An ordered list of states}
A state specifies a destination colour and one profile. Its modality is
\(X\) for an \(E\)-destination and \(Y\) for an \(O\)-destination.
For a destination of index \(j\), take every profile with digit 2 there
and with digit 2 at some opposite-palette colour. Select as source the
first such opposite colour in cyclic order starting at index \(j\).
Treat this state as a directed edge from source to destination. Parallel
edges represent different profiles.

Each destination has indegree \(3^{h-1}(3^h-2^h)\). Simultaneous cyclic
shifts of both palettes and interchange of the palettes act transitively
on the colours and preserve this assignment. Thus the outdegree has the
same value. There is an edge in each direction between each pair of
opposite colours, by choosing a profile with just one opposite digit 2.
Consequently the multigraph has an Euler circuit starting at \(E_0\).

Prepend one exceptional state, with destination \(E_0\), digit 2 on
the entire \(E\)-palette and 0 on the \(O\)-palette. It differs from
all circuit states. Start the resulting walk at \(E_1\) and use the
first \(l=m-1\) states. Write \(L_i\) for the destination colour,
\(D_i\) for the modality and \(T_i\) for the prescribed profile test at
step \(i\). Thus \(D_1,D_2,\ldots\) alternate between \(X,Y\), and
\(L_0=E_1\). Each prescribed profile has digit 2 at both \(L_{i-1}\)
and \(L_i\). The state predicates
\[
  S_i=L_i\land T_i\qquad (1\leq i\leq l)
\]
are mutually exclusive. Indeed the colour determines which profile is
being tested, and no state repeats.

\step{The formulas}
Continue the alternating modalities by one, and choose \(L_*\) in the
palette opposite to \(L_l\). Define
\begin{align*}
 J_i&=T_{i+1}\land D_{i+1}(L_{i+1}\to p) &&(i<l),\\
 J_l&=D_{l+1}\neg L_*,\\
 \Theta&=T_1\land D_1(L_1\to p)\land
 K_a\left(p\to\bigvee_{i=1}^{l}(S_i\land J_i)\right).
\end{align*}
This has depth two. The visible formula is \(H_1\), where
\begin{equation}\label{eq:profile-out}
 H_{l+1}=D_{l+1}\neg L_*,
 \qquad H_i=T_i\land D_i(L_i\to H_{i+1})\quad(1\leq i\leq l).
\end{equation}
A point reached at step \(i\) with colour \(L_i\) inherits \(T_i\)
from its predecessor. It therefore satisfies \(S_i\). In a model of
\(\Theta\) all such points along a prescribed run have \(p\). They
are \(a\)-successors of the root, so they satisfy the unique applicable
\(J_i\). This proves \(H_1\). Conversely, starting from \(H_1\), put
\(p\) on exactly the points reached by prefixes of lengths \(1,\ldots,l\)
following the required modalities and destination colours. They have
the corresponding \(S_i\) and satisfy \(J_i\) by~\eqref{eq:profile-out}.
Thus \(H_1\) is a uniform interpolant.

\step{Exact depth}
Build two rows with positions \(0,\ldots,l\) bearing colours \(L_0,\dots,L_l\).
Only the second row has an additional position \(l+1\) of colour \(L_*\).
All these positions are in one \(a\)-class. For the edge from \(i-1\)
to \(i\), give the endpoints a common \(b\)-class for \(D_i=X\), or
a common \(c\)-class for \(D_i=Y\). The classes are separate for each
edge and row. For \(i\leq l\) add the following points to that class,
one for each required colour other than the two endpoints.
\begin{itemize}
\item For digit 2, put the new point in the common \(a\)-class.
\item For digit 1, give the new point its own singleton \(a\)-class.
\item For digit 0, add nothing.
\end{itemize}
The unused individual relation at a new point is a singleton class.
All unspecified classes are singletons. The extra edge on the second
row has just its two endpoints.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.65cm,y=1cm,
 v/.style={draw=ink,circle,minimum size=8mm,inner sep=0pt,fill=white}]
\draw[rounded corners=5pt,fill=paper,draw=sea!65]
 (-.58,-.55) rectangle (4.75,.65);
\node[anchor=west,sea] at (4.94,0) {\small main \(a\)-class};
\draw[rounded corners=13pt,draw=brick,dashed,very thick]
 (-.38,-.40) -- (3.15,-.40) -- (3.15,1.81) -- (1.9,1.81) -- (1.9,.45) -- (-.38,.45) -- cycle;
\node[v] at (0,0) {\(E_0\)};
\node[v] at (1.25,0) {\(O_1\)};
\node[v] at (2.55,0) {\(O_0\)};
\node[v] at (2.55,1.24) {\(E_1\)};
\node[anchor=east,brick] at (1.82,1.24) {\small one \(c\)-class};
\node[anchor=west] at (3.28,1.24) {\small separate \(a\)-class};
\node[anchor=west] at (3.31,0) {\small\(\cdots\)};
\end{tikzpicture}
\caption{A \(Y\)-step from \(E_0\) to \(O_1\) with profile
\((2,1,2,2)\) in the order \(E_0,E_1,O_0,O_1\). The \(c\)-class
contains all four colours. Its intersection with the main \(a\)-class
omits \(E_1\).}
\label{fig:profile}
\end{figure}

Each required destination colour occurs exactly once in its class.
Thus the two roots differ on \(H_1\), the difference being the last
edge. To match types, assign index \(i\) to each new point on edge \(i\)
and index \(i\) to position \(i\). Pair corresponding points of the
two rows. For every pair of index \(i\) with \(i+r\leq l\) the visible
types agree to rank \(r\). An \(a\)-move from the main class can be
answered at the identical point, and one from a singleton can be
answered at the corresponding singleton. Every move involving \(b\)
or \(c\) goes up by at most one index and can be copied to the other
row whenever \(r>0\). The whole model is connected, so the common
knowledge tests agree as well. This proves the claim by induction.
The roots hence agree to rank \(l\), while \(H_1\) has depth \(l+1\).
\end{proof}

For \(k=2\), the circuit has \(60\) edges and the extra state gives
\(61\) distinct obligations before the final test. For \(k=3\) the
upper end of~\eqref{eq:interval} is \(14\,042\). These are lower bounds
on the maximum possible minimum for a fixed alphabet. The construction
does not determine that maximum.

\subsection{Using the forgotten letter outside the common class}\label{sec:hidden}

The preceding construction works by changing the valuation on a given
frame. For uniform interpolation one can do more. At an \(ab\)-step
one can use \(b\)-successors outside the root's \(a\)-row as storage
for \(p\). The formula under \(K_a\) does not impose its continuation
requirements at these points. We also remove the restriction that the
destination colour determine the modality.

\begin{theorem}\label{th:430}
In the full three-agent language let \(v=2^k\) be the number of colours
on \(k\geq1\) retained letters. Put
\begin{equation}\label{eq:hiddenbound}
 \mathfrak b_v=2+2\left(\binom v2 5^{v-2}+
                      \sum_{j=3}^v j\binom vj 5^{v-j}\right).
\end{equation}
For each \(2\leq m\leq \mathfrak b_v\) there is a depth-two formula with one
additional letter \(p\) for which forgetting \(p\) has minimum depth
\(m\). This holds in all six settings. In particular,
\[
                 \mathfrak b_2=4,\qquad \mathfrak b_4=430,\qquad \mathfrak b_8=2\,353\,978.
\]
In every case the two roots witnessing the depth bound have the
same visible colour.
\end{theorem}

The proof in Appendix~\ref{app:digits} allows six possible states
for each colour, distinguished by occurrence in the inner and outer
rows and by the hidden bit. An Euler circuit orders the available
steps. The construction uses extra copies of points to keep the
outer marks separate. The number in~\eqref{eq:hiddenbound} is an
attained lower bound for the largest possible minimum, with no
claim of optimality.

\subsection{Prescribing both minimum depths}\label{sec:prescribe}

Write \(\mu(\theta)\) for the least depth of a formula equivalent
to \(\theta\) over the same alphabet. The following strengthens the
conclusion about exact input depth. Even the least equivalent depth
of the input can be prescribed independently of that of the output.

\begin{theorem}\label{th:prescribe}
Fix a crossing pair. For every \(d\geq2\) and every \(m\geq0\)
there is an input \(\theta\) with
\(\md(\theta)=\mu(\theta)=d\) for which forgetting \(p\) has minimum
depth \(m\). The length can be \(O(d+\log(m+2))\) with unit-cost
letter names. Nonexistence is possible at each such \(d\) as well.

In the full three-agent language the same assertions, without the
length requirement, hold with at most \(k\geq1\) visible letters for
all \(0\leq m\leq \mathfrak b_{2^k}\), as well as for nonexistence. In particular,
over \(p,q,r\) one can prescribe any \(d\geq2\) and any \(m\)
from zero through \(430\). All statements hold in each of the six
settings.
\end{theorem}
\begin{proof}
Let \(w_d\) be the alternating word in \(X,Y\) starting with \(X\).
Take a contingent propositional test \(h\) on the visible letters
and an input \(\eta\) of depth at most two. Set
\[
             \theta=(h\land\eta)\lor(\neg h\land w_d p).
\]
On the models of Proposition~\ref{prop:cross} of path length \(d\),
give all visible letters constant values falsifying \(h\), and make
\(p\) true everywhere except at the terminal point. The two roots
agree on the entire alphabet to rank \(d-1\), while \(w_d p\)
distinguishes them. Thus \(\mu(\theta)=d\).

If \(\eta\) has uniform interpolant \(\xi\), then \(\theta\) has
uniform interpolant \(\neg h\lor\xi\). Indeed, \(w_dp\) can be
realized by making \(p\) everywhere true. On the other branch, for
each \(p\)-free consequence \(\chi\) use
\(\eta\Sat h\to\chi\) and hence \(\xi\Sat h\to\chi\).
To retain a lower bound it suffices to have \(h\) true at both
points witnessing the minimum for \(\xi\).

For unrestricted alphabets and \(m\geq2\), use \(\Phi_m\) and \(h=Z\)
from~\eqref{eq:counter-in}. For the fixed alphabet use \(\Gamma\)
and \(h=L_1\) from~\eqref{eq:outerin} in Appendix~\ref{app:digits}. In both cases the corresponding
two roots satisfy the test. For \(m=0\) use \(h=q,\eta=\bot\).
For \(m=1\) use \(h=q,\eta=K_a q\). Take two \(q\)-points in
different \(a\)-classes, only one of which sees a \(\neg q\)-point
by \(a\), and make a second agent universal. They agree at rank
zero even with common knowledge.

Finally take \(h=\neg q,\eta=\Phi\) for nonexistence. The two roots
of each path model in Proposition~\ref{prop:cross} satisfy \(h\).
The good root satisfies \(\theta\) and the other violates its
\(p\)-free consequence \(h\to w_j\neg q\) for path length \(j\).
The same rank argument rules out every finite depth.
\end{proof}
\section{Long computations with one forgotten letter}\label{sec:machines}

The binary counter of Section~\ref{sec:counter} uses visible letters
to record the current state. By storing a state in a group of worlds
we can hide an entire computation using the single letter \(p\).
This gives a larger separation between input length and interpolant
depth, and a complexity lower bound.

\subsection{Finite control on a path}\label{sec:control}

Use \(G_0=G,\ G_1=H\) for any crossing pair and \(a\in G\cap H\).
Consider a finite automaton given by \(s\) Boolean state bits, an
initial predicate \(I(b)\), a success predicate \(F(b,x)\) and a
continuation predicate \(T(b,x,b')\), where \(x\) is the current
input symbol. The nonempty finite alphabet is coded by propositional
letters. We use Boolean formulas for the predicates. For a finite
word \(x_1\cdots x_l\) a \emph{success} consists of states
\(b_1,\ldots,b_l\) with
\[
 I(b_1),\qquad T(b_i,x_i,b_{i+1})\ (i<l),\qquad F(b_l,x_l).
\]
An infinite continuation has an initial state and satisfies every
transition test. Success on a prefix may use different choices of
states from a continuation on the same word.

Use a visible letter \(M\) for main points, and one visible bit with
minterms \(E_0,E_1\) for the phase. To provide \(s\) distinct marker
colours use \(v_0=\top,\ v_s=\bot\) and new visible letters
\(v_1,\ldots,v_{s-1}\), with \(s\geq1\). Put
\begin{align*}
 L_j&=\neg M\land v_{j-1}\land\neg v_j &&(1\leq j\leq s),\\
 \Pi&=K_a\left(\bigwedge_{j=1}^s(v_j\to v_{j-1})\land
                    (M\to\operatorname{Symbol})\right),\\
 D_i&=\bigwedge_{j=1}^s\di{G_i}L_j,&
 b^i_j&=\di{G_i}(L_j\land p) &&(i=0,1).
\end{align*}
Here \(\operatorname{Symbol}\) tests a legal symbol code. The marker
predicates are mutually exclusive in the \(a\)-row. Each bit of
\(b^i\) is unchanged by a \(G_i\)-step by~\eqref{eq:rows}.
With \(\bar i=1-i\), define
\begin{align}
 P_{\mathcal A}={}&\Pi\land D_0\land I(b^0)
             \land\di{G_0}(M\land E_0\land p)\notag\\
 &{}\land K_a\bigwedge_{i=0,1}
 \left((M\land E_i\land p)\to
       \left(F(b^i,x)\ \lor\
       \left(T(b^i,x,b^{\bar i})\land D_{\bar i}\land
       \di{G_{\bar i}}(M\land E_{\bar i}\land p)\right)\right)\right).
 \label{eq:machine}
\end{align}
The depth is two. With unit-cost letter names, the length is linear in
\(s\) and the total size of the tests. Boolean circuits can be used
instead, at the same linear overhead. For each gate use a separate
extra bit of the current state and impose its Boolean equation within
the corresponding test, with the output required true. An outgoing
test reads only the original data bits of the next state. No constraint
is placed on auxiliary bits of that next state until it is processed.
Use disjoint gate bits for the three tests. This is equivalent for both
finite successes and infinite continuations.

Call a path \emph{admissible} if its successive steps use
\(G_0,G_1,G_0,\ldots\), with \(D_i\) at the source of each \(G_i\)-step
and \(M\land E_i\) at its target. It reads the symbols at the targets.
The existence of a finite admissible path reading a given word of
length \(l\) is expressed by a visible formula of depth \(l\).
At each position conjoin the availability test \(D_i\) with the
diamond for the next main point, its phase, its symbol and the rest
of the word.

\begin{lemma}[One-letter encoding]\label{lem:encode}
A visible point admits a bounded morphism lift satisfying
\(P_{\mathcal A}\) exactly when it satisfies \(\Pi\) and has an
admissible path reading either a successful finite word or an infinite
continuation.
\end{lemma}
\begin{proof}
In a model of~\eqref{eq:machine}, start with the marked main point
in the first diamond. Every subsequent selected main point is still
in the root's \(a\)-row. The state bits at the source and target of
each chosen step agree for that group. Thus one can stop at success
or continue as required. Projecting such a path along a bounded
morphism retains all visible conditions.

Conversely, form the full path tree from the given point. Lift the
chosen path by direct children, marking the main targets with \(p\).
At the source of each step by \(G_i\), for each one-bit of the state
to be read at its target, mark a direct \(G_i\)-child with the
corresponding marker colour. These children exist by \(D_i\).
Leave \(p\) false elsewhere. Distinct marker predicates are disjoint
and no marker is a main point.

The only marked markers seen by \(G_i\) at this source are those
chosen for the present step. Indeed the tree path to a marker for
a different step includes an edge of the opposite group, which does
not contain \(G_i\). This applies also to the preceding and the
following steps. By Lemma~\ref{lem:tree} the same statement holds
after saturation. The state vectors on the chosen main path are
therefore exactly the specified ones. Only marked main targets incur
the obligations under \(K_a\). The root satisfies~\eqref{eq:machine},
and the projection preserves all letters except \(p\).
\end{proof}

\begin{theorem}[A word criterion]\label{th:word}
For the input~\eqref{eq:machine} a uniform interpolant forgetting
\(p\) exists precisely if every infinite continuation has a successful
prefix. If it exists its minimum depth is the maximum length \(l\)
of a successful word with no shorter successful prefix, with value
zero when there is no success. In particular \(l\leq 2^{2^s}\).
\end{theorem}
\begin{proof}
After a prefix keep the set of possible continuing states. On reading
the next symbol, first test whether any current state can succeed,
then update the set by all continuations. A repeated set before a
first success yields an infinite word by repeating the intervening
segment, with no successful prefix. The repeated set is nonempty,
since a later success is possible. There is an infinite run by finite
branching of the tree of partial runs. There are at most \(2^{2^s}\)
sets. This proves the asserted bound when there is no such infinite
word. In that case Lemma~\ref{lem:encode} gives an interpolant,
namely \(\Pi\) conjoined with the disjunction of the admissible path
formulas for the minimal successful prefixes. An empty disjunction
gives \(\bot\).

For the lower bound on \(l>0\), use one row reading a shortest-prefix
success of length \(l\) that attains the maximum, and a second row
reading its prefix of length \(l-1\). Each row starts with a nonmain
root. Give step \(i\) from position \(i-1\) to \(i\) the class of
\(G_{(i-1)\bmod 2}\) as follows. All agents of \(G\cap H\) are
universal on the two rows together. Those of \(G\setminus H\)
use disjoint classes for the \(G_0\)-steps and those of
\(H\setminus G\) for the \(G_1\)-steps. Each such class contains the
two endpoints and one fresh marker per bit. All unassigned individual
classes are singletons. Give each main point its required phase and
symbol, and give the markers consistent \(v_j\)-values. Only the
forward path is admissible from either root, up to taking prefixes.
The phase test excludes a loop and the incoming edge uses the other
group. The first root admits a lift, the second fails the displayed
interpolant.

As in Section~\ref{sec:profiles}, give each marker on step \(i\)
index \(i\). Positions of the same index \(j\), and corresponding
markers, agree to rank \(r\) whenever \(j+r<l\). A universal move
can be answered identically, and all other moves increase the index
by at most one. The common knowledge palettes are identical. In
particular, the two roots agree up to rank \(l-1\).

If there is an infinite continuation without a successful prefix,
use an infinite first row reading that word and truncate the second
after \(r\) steps. The first root admits a lift. A necessary visible
consequence of~\eqref{eq:machine} is the disjunction of success on
an admissible word of length at most \(r\) and existence of an
admissible path of length \(r+1\). This fails at the second root.
The same matching gives rank \(r\) agreement. Taking every \(r\)
proves nonexistence.
\end{proof}

\subsection{A doubly exponential minimum}\label{sec:long}

\begin{theorem}\label{th:double}
Fix a crossing pair. For every integer \(u\geq1\), put \(N=2^u\).
There is a formula of length \(O(u)\) and depth two for which forgetting
just \(p\) has minimum depth
\[
                            L=N\,2^N .
\]
This holds for all three classes in both languages.
\end{theorem}
\begin{proof}
Let \(W\) be the binary word of length \(L\) formed by writing the
\(N\)-bit expansions of \(0,1,\ldots,2^N-1\) consecutively, least
significant bit first. Use a finite control that can succeed on the first
difference from \(W\), cannot succeed on any genuine prefix, and cannot
continue after reading \(W\).

The state before reading a bit \(x\) contains a \(u\)-bit address
\(j\) within the block, a first-block flag \(f\), and a bit \(c\)
which says that all lower bits of this block were one. Initially
\(j=0,\ f=c=1\). With \(e\) denoting \(j=N-1\), require
\[
 j'=j+1\bmod N,\qquad
 f'=f\land\neg e,\qquad c'=e\lor(c\land x).
\]
Forbid every continuation when \(e\land c\land x\) holds. This is
the last bit of an all-one block.

There is also a waiting flag, initially off, a saved address \(k\)
and a saved expected bit \(z\). While idle the control may remain
idle or start waiting with \(k'=j,\ z'=x\oplus c\). While waiting
and \(j\ne k\), it must keep waiting with the same saved data.
On reaching \(j=k\) in waiting mode it has no continuation. Its
success predicate, including the test for the first block, is
\[
             (f\land x)\ \lor\
             (\text{waiting}\land j=k\land x\ne z).
\]
The next occurrence of the saved address is exactly one block later.
The expected bit is the corresponding bit after adding one.
Consequently no prefix of \(W\) permits success. On the first
difference in block zero the first test succeeds. On any later first
difference, wait from the corresponding address of the preceding
block. That block and all earlier ones were correct and had not yet
reached the final value. This gives success at the differing bit.
All runs on \(W\) stop by its last bit. Thus every infinite continuation
has a successful prefix, and changing only the last bit of \(W\)
gives a minimal successful prefix of length \(L\).

The state uses \(O(u)\) bits. Address increment, comparisons and
the indicated selections have linear-size Boolean circuits. For
example the increment uses \(d_0=1,\ d_{j+1}=d_j\land b_j\) on
the address bits \(b_j\), with outputs \(b_j\oplus d_j\). Applying
Lemma~\ref{lem:encode} and Theorem~\ref{th:word} proves the assertion.
\end{proof}

There is a further distinction between word length and alphabet size.
Use binary marker names instead of the chain \(v_1,\ldots,v_{s-1}\).
Then the mutually exclusive \(L_j\) are the conjunction of \(\neg M\)
and the corresponding binary minterm. Only \(\lceil\log_2 s\rceil\)
marker letters are needed. The input length is now \(O(u\log(u+1))\).
Since \(s=O(u)\), for every sufficiently large number \(k\) of
retained letters one can take \(u\geq c\,2^k\) for an absolute \(c>0\),
reserving a constant number of letters for \(M\), the phase and the
bit being read. The maximum minimum depth for a fixed alphabet of
\(k\) retained letters is therefore at least
\[
                           2^{\,2^{\,c\,2^k}} .
\]
This asymptotic estimate and the four-colour construction in
Section~\ref{sec:profiles} serve different purposes. The latter uses
no additional letters for control or marker names.

\subsection{The cost of deciding existence}\label{sec:hard}

The word criterion also provides a way of testing computations on
branching structures. We give a lower bound for arbitrary inputs and
then an exact complexity result for the restricted word problem.
Here \(\mathsf{2EXPTIME}\) denotes deterministic doubly exponential
time with a polynomial in the inner exponent. Reductions are
polynomial-time many-one reductions.

\begin{theorem}\label{th:hard}
For every fixed family with a crossing pair, the following promise problem is
\(\mathsf{2EXPTIME}\)-hard. Given a depth-two input and a visible
formula of depth at most two, distinguish cases (a) and (b).
\begin{enumerate}[label=\textup{(\alph*)}]
 \item The supplied formula defines the projection by bounded morphisms
 and in particular is a uniform interpolant.
 \item The input has no uniform interpolant.
\end{enumerate}
Only one letter is forgotten. The result holds in both languages and
on all three classes.
\end{theorem}
\begin{proof}
We reduce from the complement of acceptance by an alternating
exponential-space decider. We use the characterization by Chandra,
Kozen and Stockmeyer \cite[Theorems 3.3 and 3.4]{CKS} and closure
of deterministic time classes under complement. For each language
in the class one may fix a machine for its complement. Use a single
tape of \(N=2^{u}\) cells with \(u\) polynomial in the input length,
a fixed alphabet and two possible instructions at each nonhalting
configuration, duplicating an instruction if necessary. One may
assume all branches halt. Indeed, the least accepting set of the
finite configuration game stabilizes within the number of configurations.
A binary clock of \(O(N)\) bits suffices to reject when that bound
is exceeded, with a constant enlargement of the space bound. Ordinary
single-tape simulation preserves exponential space and halting.

\step{Encoding a computation}
One block of \(N\) symbols describes a configuration. Its main data at
each position are a tape letter and, at the head position, the machine
state. Each symbol carries three additional bits.
\begin{itemize}
 \item a slot bit \(t\), used at the first cell of a block for the
 instruction from a universal predecessor,
 \item a choice bit \(e\), used at the last cell of a block to specify
 the instruction from an existential configuration,
 \item a stop bit \(h\), required exactly at the last cell of an
 accepting configuration.
\end{itemize}
The slot bit elsewhere and unused choices do not affect the computation.
A rejecting head is an error. When a predecessor is existential its
choice is therefore made before passing to the next block. When it
is universal the next slot makes the choice.

For an input word to the machine, build a control of the form
in~\eqref{eq:machine} that can succeed on an error. It uses
polynomially many bits and polynomial-size Boolean tests.
No continuation is allowed on a symbol with \(h=1\).
The following details justify the size and the detection property.

\begin{enumerate}
\item Keep a \(u\)-bit cell index, a flag for block zero, and flags
for a previous head and an accepting head in this block. Counting
modulo \(N\) and testing the final cell are polynomial-size operations.
Test the specified initial contents in block zero by comparing the
index with the positions of the input, using blank elsewhere.
A second head, a rejecting head, absence of any head at the end of
the block, or an erroneous \(h\) permits success. The test at the
last cell includes that cell's head information.
\item Independently, a run may select one block at its start and guess
a \(u\)-bit cell address. While scanning the block save the three
symbols at this address and its two neighbours, with fixed end
sentinels at the tape boundaries. Keep the type of the control state
read at the head and the choice bit at the block end. Read the next
slot at the following block start. These data determine the expected
tape and head contents at the selected address of the next block by
the local machine rule. At that address a mismatch permits success.
For address zero the new slot is read in the very comparison step.
A nondeterministic guess before reading the initial block is allowed
by \(I\). Later guesses are made at the preceding block end.
\end{enumerate}

The control can defer its guess through any number of blocks before
a stop. Thus every violation along a path before or at its first
stop permits success on some prefix, and a correct stopped accepting
path permits neither success nor a continuation past its stop.
For the local transition test it is enough to consider the first
incorrect block, whose predecessor is well formed. This procedure is
the usual local check of a computation history, here performed by
the marker bits of a single forgotten letter. Denote the resulting
formula~\eqref{eq:machine} by \(P_{\rm err}\).

\step{Forcing both branches}
Introduce a fresh visible letter \(z\) for a separate path and a
visible letter \(q\). Let \(t_0,t_1\) denote the two slot tests.
The visible premise is
\begin{align*}
 \Pi_*={}&\Pi\land D_0\land\di{G_0}(M\land E_0)
                    \land K_a(z\to\neg M)\\
 &{}\land K_a\bigwedge_{i=0,1}
  \left((M\land E_i\land\neg h)\to
    \left(D_{\bar i}\land
       \bigwedge_{j=0,1}\di{G_{\bar i}}(M\land E_{\bar i}\land t_j)
    \right)\right).
\end{align*}
If a model of \(\Pi_*\) has no admissible path with a successful error
test, it describes an accepting computation tree. Start at the initial
main point. Within each block follow any permitted choices of slot.
No wrong initial or subsequent cell is possible. At a boundary after
a universal configuration retain both slots. After an existential
configuration use the choice already recorded, following either slot.
The local tests ensure that all resulting configurations are genuine
successors. The only possible stops are accepting. There are no
infinite computation branches by the halting assumption. This gives
an accepting tree.

Finally let
\begin{align*}
 D_p={}&\bx{G_0}(z\to p)\ \land\
 K_a\left((z\land p)\to
   \left(\neg q\land\bigwedge_{i=0,1}\bx{G_i}(z\to p)\right)\right),\\
 \varphi_*={}&\Pi_*\land(P_{\rm err}\lor D_p).
\end{align*}
Both disjuncts use the \emph{same} forgotten letter. If the machine
does not accept, every model of \(\Pi_*\) has an admissible error
path. Lemma~\ref{lem:encode} then gives a lift for \(P_{\rm err}\)
preserving \(\Pi_*\). Since \(\varphi_*\Sat\Pi_*\), case (a) holds.

\step{Separating the roots on acceptance}
Suppose the machine accepts. Take a finite accepting tree and encode
its configurations as chains of main points. At every nonstopped
symbol provide two successor copies, one for each slot. Within a block
duplicate the required next data and its entire continuation.
At a universal boundary use the two required successor computations.
At an existential boundary copy the chosen successor into both slots.
This produces a finite tree, possibly much larger than the formula.
All its paths to a leaf are correct stopped histories.

Use two identical copies, attached to separate nonmain roots.
The first main point at each root is reached by \(G_0\).
At a nonterminal main point of phase \(i\), give it and its two
children a common outgoing class for the agents of
\(G_{\bar i}\setminus G_i\). Put a marker of each required kind in
each such class and in the two initial classes. As before all agents
in \(G\cap H\) are universal over the \emph{whole} model. Each main
point's incoming and outgoing classes use opposite groups. Thus legal
main paths follow exactly the intended child steps, with no transfer
between the two trees.

At each root attach also a path of length \(m\) with groups
\(G_0,G_1,G_0,\ldots\). Its first step shares the initial class
with the first main point and its markers. All later classes on
these paths are fresh. Put \(z\) just on the two paths, roots included,
and \(q\) only at the end of the second. Give these nonmain path points
legal marker codes and complete unspecified relations by singleton
classes. Both roots satisfy \(\Pi_*\). No new main path arises from
the attachment since the new points have \(\neg M\). At the first
root \(D_p\) holds by marking just its own \(z\)-path.

Take \(b\) greater than the height of the finite main trees including
their initial steps. The visible consequence of \(P_{\rm err}\)
given by success by step \(b\) or an admissible path of length \(b+1\)
fails at both roots. On the other hand \(D_p\) entails the visible
condition that every alternating path of length \(m\) starting by
\(G_0\) with \(z\) at all its targets ends in \(\neg q\).
This fails at the second root. The disjunction of these visible
conditions is a consequence of \(\varphi_*\) distinguishing the roots.

To see rank-\((m-1)\) agreement, give every computational point and
marker index zero, and the two additional paths their ordinary
position indices. Pair corresponding points. Any move other than a
universal move changes index by at most one. A universal move can be
answered at the identical point, and the palettes agree everywhere.
The induction of Proposition~\ref{prop:cross} applies. Since \(m\)
is arbitrary, case (b) holds. All formulas in the reduction have
polynomial size and the stated depths.
\end{proof}

\begin{cor}\label{cor:space}
For inputs specified by the word template~\eqref{eq:machine}, with
Boolean formulas or circuits as tests, existence of a uniform
interpolant is \(\mathsf{EXPSPACE}\)-complete.
\end{cor}
\begin{proof}
Use the graph of nonempty subsets of the Boolean state space from
Theorem~\ref{th:word}. Retain transitions on symbols allowing no
success from the current set. A counterexample is exactly a reachable
cycle from the initial set. Each vertex needs \(2^s\) bits and
adjacency can be computed in exponential space. Reachability with
a path length bound equal to the vertex count is decided by recursive
bisection, enumerating a midpoint at each call. There are at most
\(2^s+1\) recursion levels with exponentially many bits per level.
This proves the upper bound.

For hardness fix a deterministic exponential-space decider for any
language in the class. Use the same error tests for initial data and
successive blocks as in Theorem~\ref{th:hard}, dispensing with slot,
choice and stop bits. Let an accepting head be an error and give a
rejecting configuration a permanent self-loop. Include an idle mode
that can continue on every symbol forever. Every infinite word without
a successful prefix must be the unique correct computation, continued
forever at rejection. Conversely this infinite word has no successful
prefix. Thus every infinite continuation has a successful prefix
exactly on acceptance. Apply Theorem~\ref{th:word}.
\end{proof}

\subsection{The cost of writing out the interpolant}\label{sec:lower-size}

A depth lower bound applies even to expressions in which repeated
subformulas are shared. Counting occurrences in a syntax tree gives a
different question. We show that unfolding can cost another exponential
even on an input of depth two. The argument combines the computation
above with a path separation argument related to the divergent pairs
of French, van der Hoek, Iliev and Kooi \cite[Section 3.2]{French}.
Here the separating formula has access to all group intersections.
We will account for each of these modalities.

\begin{defn}[Two measures of size]\label{def:size}
Tree size counts the nodes of the syntax tree, with one node per
letter, constant or connective, allowing the usual fixed Boolean
basis and the named modalities. Circuit size counts the gates and
wires of an acyclic expression with sharing. Letter names and the
modalities of the fixed family have unit cost. A path in either
representation contains at least as many nodes as its modal depth.
\end{defn}

\begin{theorem}[Size for every crossing pair]\label{th:pairsize}
For any crossing pair in any of the six settings let \(N=2^u\),
\(L=N2^N\), with \(u\geq1\). There is an input of depth two and
length \(O(u)\) for which forgetting a single letter requires
\begin{enumerate}
\item depth exactly \(L\),
\item circuit size between \(L\) and \(L\,2^{O(u)}\),
\item at least \(2^{\lfloor\sqrt L\rfloor}\) leaves in a formula
tree over the Boolean basis \(\neg,\land,\lor\).
\end{enumerate}
In particular the tree-size lower bound is triply exponential,
even for the full three-agent language. It applies at arbitrary
output depth and permits all group boxes and diamonds.
\end{theorem}

\begin{proof}
\step{An error test and a choice of quantifier}
Use the word \(W\) of Theorem~\ref{th:double} and the same marker
coding. Besides the symbol \(x\) add three visible bits. The bit
\(\sigma\) chooses between an existential and a universal step. The bit
\(z\) forbids continuation, while \(y\) means success.
In the control of Theorem~\ref{th:double} allow one extra success
test \(e\land c\land x\land\neg z\), with the same address-end bit
\(e\) and lower-bit flag \(c\). Call the formula of this control
\(P_{\rm err}\). Its transition relation has not changed. Its
visible projection under \(\Pi\) says there is an admissible path
with a first symbol error by \(L\), or a path reading \(W\) with
\(z\) false at its final position. Indeed, along a correct prefix
the extra success test can apply only at the last bit of \(W\).
An idle run reaches that bit. Every infinite continuation has an
earlier error. Write \(E_{\rm err}\) for the visible path test, of
depth at most \(L\). The recursion along the fixed word uses \(O(L)\)
gates apart from the shared marker tests. This uses exactly the
reasoning of Lemma~\ref{lem:encode}.

For \(H_i=M\land E_i\), \(i=0,1\), put
\[
  B_i(\theta)=D_i\land
  \left((\sigma\land\di{G_i}(H_i\land\theta))\ \lor\
    (\neg\sigma\land\di{G_i}H_i\land\bx{G_i}(H_i\to\theta))\right).
\]
In particular a universal step needs at least one eligible target.
Use as input
\begin{align*}
 P_{\rm play}&=B_0(p)\land
 K_a\bigwedge_{i=0,1}\big((p\land H_i)\to
       (y\lor(\neg z\land B_{1-i}(p)))\big),\\
 \xi&=\Pi\land(P_{\rm err}\lor P_{\rm play}).
\end{align*}
Sharing the letter \(p\) between the two alternatives is harmless.
The gate encoding of Section~\ref{sec:control} keeps the input
length linear in \(u\). In particular all marker tests in both
alternatives use exactly the same list of bits.

\step{A visible definition}
Define \(T_i^0=y\) and
\[
     T_i^{r+1}=y\lor(\neg z\land B_{1-i}(T_{1-i}^r)).
\]
We claim that the semantic projection of \(\xi\) is
\begin{equation}\label{eq:sizeinterp}
                   \Pi\land(E_{\rm err}\lor B_0(T_0^{L-1})).
\end{equation}
In the absence of an error, every admissible path of length \(L\)
ends at a point with \(z\). Thus a play witnessing \(P_{\rm play}\)
must reach \(y\) by that step on every branch. Backward induction
gives the displayed formula. All steps of the play remain in the
initial \(a\)-row. Conversely a point satisfying the second
alternative can be expanded by putting \(p\) on main points of
phase \(i\) satisfying some \(T_i^r\) for \(r<L\). Monotonicity
of \(B_i\) verifies the obligations. The error alternative gives
a lift by the control construction. This proves the claim.
The formula has depth at most \(L\) and a circuit with the stated
upper bound, using two continuation gates per level apart from a
constant number of Boolean and modal operations.

\step{A finite model for each sequence of signs}
For \(\epsilon_1,\ldots,\epsilon_L\in\{+1,-1\}\) make levels
\(0,\ldots,L\), each with two vertices \(v_j^+,v_j^-\).
The vertices index equivalence classes. \emph{Worlds are edges}
between vertices of opposite parity, together with the auxiliary
edges specified below. For every \(j=1,\ldots,L\) put in the two
straight edges and one additional edge, as indicated here.
\begin{center}
\begin{tikzpicture}[x=1.5cm,y=.9cm,
 dot/.style={draw=ink,circle,minimum size=5.8mm,fill=white,inner sep=0pt},
 edge/.style={thick,ink!75}]
\foreach \x/\title/\st/\en in {0/{\epsilon_j=+1}/1/0,4/{\epsilon_j=-1}/0/1}{
 \begin{scope}[shift={(\x,0)}]
 \node at (1,1.9){\(\title\)};
 \foreach \k/\sign in {0/-,1/+}{
  \node[dot] (s\k) at (0,\k){\(\sign\)};
  \node[dot] (t\k) at (2,\k){\(\sign\)};
  \draw[edge] (s\k)--(t\k);
 }
 \draw[very thick,sea] (s\st)--(t\en);
 \node[below] at (0,-.35){\small \(j-1\)};
 \node[below] at (2,-.35){\small \(j\)};
 \end{scope}
}
\end{tikzpicture}
\end{center}
Thus for \(+1\) the extra edge goes from plus to minus, and for
\(-1\) from minus to plus. Two worlds are related by the first
moving equivalence when they share their even vertex and by the
second when they share their odd vertex. Use these relations for
all agents of \(G\setminus H\) and \(H\setminus G\), respectively.
Agents in the intersection are universal and outside agents have
identity. Add two nonmain root edges incident with \(v_0^+,v_0^-\)
and sharing one fresh odd vertex. At each level \(j<L\), for each
marker kind, add one marker edge at each of \(v_j^+,v_j^-\), with
their other endpoint a common fresh vertex of the opposite parity.
Each pair of added edges has its own fresh vertex. Make the marker
codes consistent with \(\Pi\).

The edges from level \(j-1\) to \(j\) are the main points. Give
them phase \((j-1)\bmod 2\), symbol \(W_j\), and \(z\) precisely
when \(j=L\). Give them \(y\) precisely at a plus endpoint on
level \(L\). At the roots and on main edges ending at \(j<L\),
give \(\sigma\) the value of the test \(\epsilon_{j+1}=+1\), where
\(j=0\) at the roots. All other bits are identical within each
level and kind of edge. The only possible distinction at the
final level is \(y\).

Admissible paths from either root go forward, by the alternating
phase and the incidence rule. The markers give every required
availability test. There is no error. At a positive sign a
diamond has a positive successor, and a box has only positive
successors among the eligible edges. At a negative sign a diamond
has only negative successors, and a box has a negative successor.
Induction from the terminal bit proves that~\eqref{eq:sizeinterp}
holds at the plus root and fails at the minus root.
Give main edges their target index, the roots index zero and
markers at level \(j\) index \(j\). Two edges of the same kind
and index \(i\) agree up to rank \(r\) when \(i+r<L\).
Indeed the available kinds and indices in each moving row agree,
and each move increases the index by at most one. A universal step
can be answered identically, and all palettes agree. The two
moving equivalences intersect in identity because there are no
parallel edges. This proves the depth lower bound, hence the circuit
lower bound.

\step{How a formula occurrence reads the signs}
Put any separating formula in negation normal form, true on the
plus side. This preserves the number of leaves for the stated
basis. Trace a difference to a literal, maintaining a true left
edge and a false right edge for the current subformula. At a
Boolean operation select a child with that difference. An identity
step does nothing, and a universal step or a common knowledge test
cannot distinguish the edges. Every other modality uses one of
the two moving equivalences.

Maintain the following condition. The compared edges have the same
kind and index. In each of the two coordinates their vertices are
either identical or a pair \(v_i^+,v_i^-\) in that order. This holds
at the roots. A distinguishing move must use a differing coordinate.
For a diamond take a true witness on the left, and for a box take
a false witness on the right. Answer in the opposite row by an edge
of the same kind and index. Match the other vertex identically if
possible. When this fails it must be a plus/minus pair in order.
More explicitly, when leaving level \(i\) towards level \(i+1\),
a different other vertex is forced only for a diamond if
\(\epsilon_{i+1}=+1\), or a box if \(\epsilon_{i+1}=-1\).
In the reverse direction the two roles interchange, by transposing
the displayed diagram. A root or marker edge always allows the same
other endpoint. The box and diamond semantics ensure that all
these chosen replies still have the required truth difference.

Project the syntax path to its moving modalities, omitting identity
steps. Group consecutive uses of the same moving relation into runs.
A run uses a single pair of vertices \(v_i^+,v_i^-\). For the next
run to distinguish anything, the last move of this run must have
forced a different other vertex. The run indices consequently form
a walk starting at zero with increments \(+1,-1\). A differing
literal can occur only at the terminal edges, so the last run index
is \(L-1\) or \(L\).

Put \(w_0=0\), \(w_j=\sum_{t=1}^j\epsilon_t\), using integers for
this calculation. Read the last modality of every run except the
last, counting a diamond as \(+1\) and a box as \(-1\).
When the run index moves from \(i\) to \(i+1\) this gives
\(\epsilon_{i+1}\), and from \(i\) to \(i-1\) it gives
\(-\epsilon_i\). Thus the syntax path of the leaf determines the
successive integer values \(w_i\) along the walk, even if it
does not determine the indices.

\step{First visits to new extremes}
Encode \(k=\lfloor\sqrt L\rfloor\) independent bits by choosing
the signs. For a one go directly to one above the maximum visited
integer. For a zero go directly to one below the minimum. The
\(j\)-th choice costs at most \(j\) unit steps. Since
\(k(k+1)/2\leq L-1\), all choices have been made by index \(L-1\).
Fill the rest by bouncing between the last two integers, creating
no new extreme. Any walk on the indices from zero reaching \(L-1\)
visits the indices for the first time in their natural order.
Revisiting an index cannot set a new record. The integer walk
recovered from the syntax occurrence therefore determines exactly
the \(k\) encoded bits. A fixed leaf can serve only one bit string.
This proves the tree-size bound.
\end{proof}

The proof uses the polarity of a syntax occurrence. It works as well
when implication is primitive, since eliminating it does not duplicate
either operand. Appendix~\ref{app:moreagents} gives a different
construction that works with arbitrary fixed Boolean connectives.
With four moving agents that construction gives a bound of
\(2^{\Theta(L)}\) on the same examples, in terms of the exact
minimum depth \(L\).

\subsection{One retained letter and the height of the tower}\label{sec:twoletters}

We next fix \emph{both} alphabets. The following result concerns the
original question of depth blow-up. With only two letters there are
finitely many inequivalent inputs of any given depth \(d\), so the
maximum below is finite. Its growth is nonelementary in \(d\).

Write \(\tau_0=1,\ \tau_{j+1}=2^{\tau_j}\), and set
\(\log^* n=\min\{j\mid n\leq\tau_j\}\) for positive integers \(n\).
Fix a family with a crossing pair and one of the six settings. Let
\(R(d)\) be the largest minimum depth of an existing uniform
interpolant for a formula over \(\{p,q\}\) of depth at most \(d\),
retaining only \(q\).

\begin{theorem}[Depth with two letters]\label{th:tower}
There is a constant \(c\) such that, for all sufficiently large \(d\),
\[
                     \tau_{d-2}\leq R(d)\leq \tau_{d+c}.
\]
In particular \(\log^* R(d)=d+O(1)\). For every \(u\geq1\)
there are two-letter inputs of length
\(O(u(1+\log u)^{O(1)})\) and depth at most
\(\log^*(C u)+3\), for an absolute constant \(C\), whose minimum
interpolant depth is at least \(2^u 2^{2^u}\).
\end{theorem}

\begin{theorem}[Decision with two letters]\label{th:smallhard}
Fix the same family. Existence of an interpolant and definability of
the semantic projection are \(\mathsf{2EXPTIME}\)-complete even over
\(p,q\) with only \(q\) retained. The same holds for verifying
a proposed answer in either problem. Hardness holds at depth at most
\(\log^* s+3\), where \(s\) is total input length. There is a constant
\(c'\) such that all four problems on these alphabets are in polynomial
time when the depth is at most \(\log^*s-c'\).
\end{theorem}

We give the reduction in detail. It must preserve modal
indistinguishability of two distant roots, despite adding a code for
each of many letters. In particular a code cannot connect the two
computations by a short path.

\begin{lemma}[Storing a set in an equivalence class]\label{lem:store}
Fix distinct agents \(a,b,c\). Let \(h\geq2\) and let \(W\) be a finite set on which
the \(a\)-relation is universal and \(b,c\) have arbitrary equivalence
relations. Give \(W\) a two-colouring by a letter \(v\), using both
colours. For each \(i=b,c\) one can store an arbitrary subset of
\(\{1,\ldots,h\}\) at each \(i\)-class, by adjoining private finite
structures. Membership of field \(k\) at an old point can be read by
a formula \(\rho_{i,k}(v)\) of depth at most \(1+\log^* h\) and
length \((1+\log h)^{O(1)}\). These formulas can be produced in
polynomial time in \(h\).

All relations are equivalences. The \(a\)-class of the old points
remains exactly \(W\). Each private structure is attached to one
old \(i\)-class through one point and has no other link to the old
part. Identical sets at corresponding classes can be given identical
copies.
\end{lemma}
\begin{proof}
For a desired number \(h\) of codes, a prescribed root bit \(e\),
and two distinct agents \(j,a\), construct tests with first move by
\(j\) and with alternating moves by those two agents. Write
\(\lambda_1=v,\lambda_0=\neg v\). For \(h=1\) use \(\lambda_e\).
For \(h>1\) take \(r=\lceil\log_2 h\rceil\) and give the \(h\) codes
distinct subsets of the \(r\) preceding codes. Those codes have
root bit \(1-e\) and the two roles interchanged. If their tests are
\(\gamma_1,\ldots,\gamma_r\), the test for subset \(S\) is
\[
       \lambda_e\ \land\!
        \bigwedge_{\ell\in S}\di j\gamma_\ell\ \land\!
        \bigwedge_{\ell\notin S}\neg\di j\gamma_\ell .
\]
Realize it by a \(j\)-class consisting of the root and a fresh root
for each child code in \(S\), then realize those codes recursively.
A child uses the other agent for its next move. Its incoming class
therefore does not change the required test. The loop at the source
cannot supply a child because the bit changes. Induction proves
that exactly the designated code is read at the root.

The recursion takes \(\log^*h\) steps. The test size satisfies
\(f(h)\leq C_0 r(1+f(r))\) for \(h>1\). This is polynomial in
\(1+\log h\), for example by induction with a sufficiently large
multiple of \((1+\log_2 h)^2\) above a fixed threshold. The same
recursion bounds the construction time per test up to polynomial
factors.

For an \(i\)-class take \(j\) to be the other agent of \(b,c\).
For each field present attach the root of its code, with bit one,
to the \(i\)-class. Use a singleton \(a\)-class at that root.
The internal tree uses only \(j,a\), with all unassigned classes
singletons. If \(\gamma_k^{j,1}\) is the corresponding code test, put
\[
                   \rho_{i,k}=\di i(K_a v\land\gamma_k^{j,1}).
\]
Here the depth is at most \(1+\log^*h\) since \(h\geq2\).
Every old point fails \(K_a v\) and every attached root satisfies it.
Thus the test reads exactly the designated field.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{th:tower} and~\ref{th:smallhard}]
Choose \(a\in G\cap H,\ b\in G\setminus H,\ c\in H\setminus G\).
We describe substitution of one-letter formulas for the visible
letters of Theorems~\ref{th:double} and~\ref{th:hard}.
Use \(v\) for the new visible letter to avoid confusing it with the
old \(q\). At the end rename \(v\) to \(q\). Use one field for each
visible letter except the phase bit, padding to at least two fields.
For a letter with field \(k\) substitute
\begin{equation}\label{eq:codefield}
               (v\land\rho_{b,k})\lor(\neg v\land\rho_{c,k}).
\end{equation}
Use \(\neg v\) for phase \(E_0\) and \(v\) for \(E_1\).
The hidden letter \(p\) is unchanged.

\step{Positive instances}
If a visible formula defines the semantic projection, the substituted
formula defines the projection of the substituted input. Indeed,
evaluate the former letters according to their substitutions, using
a fresh \(v\). A witnessing bisimulation off \(p\) preserves the
truth of every substituting formula. Thus on the witnessing side
the old visible letters can be read according to the same
substitutions, giving a lift for the new input. The converse follows
from the original entailment by substitution. In particular no
assumption about the existence of well-formed codes in an arbitrary
model is needed. The positive instances of Theorems~\ref{th:double}
and~\ref{th:hard} have exactly this strong form of definability by
Lemma~\ref{lem:encode} and their proofs.

\step{Where each point reads its fields}
Use the two rows of the word construction or the two finite
computation trees with their separate paths from
Theorem~\ref{th:hard}. For the word construction take two rows
of equal length \(L\), one reading \(W\) and the other reading \(W\)
with its last bit changed. The old points, including markers,
constitute \(W_0\), a single \(a\)-class. A step by \(G_0\) uses
a \(b\)-class and a step by \(G_1\) uses a \(c\)-class.
Give each old point a reading agent by these rules.
\begin{itemize}
\item Each initial root reads \(b\).
\item A main point or a point of the separate path reached by a
      \(b\)-class reads \(c\), and conversely. This applies also to
      the last point of a path.
\item Each marker in a step class reads the other agent, whose
      class at that marker is a singleton before attachment.
\end{itemize}
Set \(v\) true exactly at the old points reading \(b\).
Both values occur. The phase at every main point is the required
incoming phase. The phase bit of other points is immaterial.
In a step class only its source reads that class. All main targets,
the possible separate-path target and all markers read the
other agent. Any unused class is a singleton. Consequently
at most one point reads any given class, and all its fields can
be stored there independently. Apply Lemma~\ref{lem:store}.
Copy the \(a,b,c\) relations respectively to the remaining agents of
\(G\cap H,G\setminus H,H\setminus G\), and give all outside agents
identity relations.

\step{No new fast route}
The \(a\)-row of the roots remains \(W_0\), and the restrictions
of \(G,H\) to that row have not changed. All old formulas used in
the construction inspect only this row from the roots, except for
the newly substituted tests, which read the prescribed fields.
Thus the visible separating consequences still hold at one root
and fail at the other, and the good root still admits a lift.
For the latter assertion one may use Lemma~\ref{lem:encode} after
valuing the old letters by their tests. In the computation reduction
one can also use the original marking of the separate path.

To see rank agreement, give a point on either of the two relevant
paths its position as index. Give all computation points not on
these paths index zero, and markers the larger index of their step.
Give every private point the largest old index in its attachment
class. The attachments occur in matching pairs, except at the last
position where the final bit differs. That position reads a
singleton class, so all unmatched structures have the last index.
Every individual move increases the index by at most one, except
for the universal moves within \(W_0\). At such a move one can answer
by the identical target. Other moves can be answered at the
corresponding point as long as the new index is short of the end.
The same is true of group intersections, since all other agents
copy one of the three relations or are identity. All points are
in the same connected component, so the common knowledge palette
is constant. Induction as in Proposition~\ref{prop:cross} gives
agreement at the roots up to one less than the path length.
In the word example this proves the required lower bound \(L\).
In the negative computation instance the path length is arbitrary,
so no uniform interpolant exists.

\step{Parameters}
With \(h\) fields the substitution has depth at most
\(1+\log^*h\). The original depth is two. For the word construction
\(h\leq C u\), giving the asserted length and depth bounds.
For \(d\) large take \(u=\lfloor\tau_{d-3}/C\rfloor\). Then
\(2^u\geq\tau_{d-3}\) and \(L\geq\tau_{d-2}\).
For the computation reduction each field is used and \(h\) is
bounded by the new input length. The reduction remains polynomial.
The promise in Theorem~\ref{th:hard} therefore proves hardness for
all four problems. Their upper bounds are Theorems~\ref{th:verify},
\ref{th:elementary} and~\ref{cor:decision} below.

\step{The upper bound from finite types}
For the fixed alphabets enumerate all formal types from
Definition~\ref{def:types}, including unrealizable ones. The rank-zero
list is bounded by a constant \(m_0\), even with propositional
common knowledge. The list sizes satisfy
\(m_{i+1}\leq m_0\,2^{|\F|m_i}\). The total size of their characteristic
formulas, including full lists for lower levels, is bounded by
\(\tau_{i+c_0}\) for a fixed \(c_0\). Indeed, if \(z_i\) bounds the
size and the list length, one can take
\(z_{i+1}\leq 2^{K z_i}\) for a fixed \(K\geq2\).
Absorb \(2K\) into the initial bound and induct with
\(2Kz_i\leq\tau_{i+c_0}\), increasing \(c_0\) for the finitely many
small cases.

Evaluate the input at each formal type by its Boolean operations,
its listed successor types and its palette. The disjunction of the
accepting characteristic formulas is equivalent to the input on
all models, regardless of spurious types. Computing it takes time
polynomial in the input length and the total size of the lists.
The same applies to a proposed answer, taking the depth of a
verification instance to be the larger of the two depths. The depth estimate of
Theorem~\ref{th:elementary} applied to the equivalent input now gives
\(\tau_{d+c}\) for a fixed \(c\), proving Theorem~\ref{th:tower}.
Equivalence also preserves semantic projection. The decision procedures
on these representatives take time at most \(\tau_{d+c_1}\) for a
fixed \(c_1\), apart from reading and normalizing the inputs.
If \(d\leq\log^*s-c_1-1\), this tower is at most \(s\).
The normalization then costs only polynomial time as well. This
proves Theorem~\ref{th:smallhard}.
\end{proof}

\begin{cor}[Varying the alphabet as well]\label{cor:joint}
For \(k\geq1\), let \(R(d,k)\) be the analogue of \(R(d)\) with
\(k\) visible letters and one hidden letter, still with a fixed
crossing pair. Uniformly for \(d\geq2\) and \(k\geq1\),
\[
                  \log^* R(d,k)=d+\log^* k+O(1).
\]
The additive constant may depend on the fixed family.
\end{cor}
\begin{proof}
For the upper bound the rank-zero list has size at most
\(2^{k+1}2^{2^{k+1}}\) including palettes. Its full characteristic
formulas cost at most \(\tau_{\log^*k+O(1)}\) in total. The same
induction on formal types and the fixed-height cost of applying
Theorem~\ref{th:elementary} give the result from above.

For the lower bound assume first \(k\geq2\) and \(d\geq4\).
In Lemma~\ref{lem:store} retain the bit \(v\) and allow \(k-1\)
additional bits. At code depth zero, in addition to the required
value of \(v\), test an arbitrary minterm on those bits. This gives
\(2^{k-1}\) available codes. Each further level takes the powerset
of the preceding list. Thus at code depth \(m=d-3\) we can use
\(h=\exp_{m+1}(k-1)\) fields, where \(\exp_i\) denotes \(i\) successive
base-two exponentiations. These tests need only be finite.
Keep the extra bits constant at the old points and copy the codes
on corresponding attachments. The matching proof is unchanged.
For \(h\) sufficiently large take \(u=\lfloor h/C\rfloor\) as above.
The length \(2^u 2^{2^u}\) is at least \(2^h\).
This gives the lower estimate. For \(k=1\) use Theorem~\ref{th:tower}.
At depths two and three use the binary marker names following
Theorem~\ref{th:double}. The remaining finite range is absorbed
in the additive constant.
\end{proof}

\begin{cor}[Tree size over the same two letters]\label{cor:codetree}
For any crossing pair there are inputs over \(p,q\) of length
\(O(u(1+\log u)^{O(1)})\) and depth at most \(\log^*(C u)+3\)
for which a uniform interpolant forgetting \(p\) exists but requires
at least \(2^{\lfloor\sqrt L\rfloor}\) leaves over
\(\neg,\land,\lor\), where \(L=2^u2^{2^u}\).
\end{cor}
\begin{proof}
Apply the substitution of~\eqref{eq:codefield} to
Theorem~\ref{th:pairsize}. Existence follows from the visible
definition~\eqref{eq:sizeinterp}. On its edge models let the roots
read the even coordinate, main edges read their destination, and
marker edges read their fresh shared vertex. Multiple edges can
read the same class here, but they require exactly the same fields.
In particular the terminal success bit is determined by the sign
of the destination. The phase is read from the direction as before.

Use one modification of Lemma~\ref{lem:store}. At levels \(i<L\)
corresponding vertices \(v_i^+,v_i^-\) require identical fields.
For each field they contain, give them two code roots sharing their
entire outgoing code. Concretely, duplicate the root of its code
tree and put both roots into its first branching equivalence class.
Make the pair one \(a\)-class with \(v\) true, and attach one root
to each of the two recording classes. The test is unchanged since
the two copies have the same bit and the child tests require the
opposite bit. All private descendants are shared. Attach ordinary
codes to the shared vertices for roots and markers, and do not
require sharing at the last level.

Follow a distinguishing occurrence as in Theorem~\ref{th:pairsize}
until first reaching the two different terminal vertices. Before
then, a move from a core pair to a code can always be answered
at its twin. There the \(a\)-row and the other moving row are
identical, so a distinguishing continuation must use the recording
agent again or an identity. A group containing the recording
agent and \(a\), but neither the other mover nor an outside agent,
acts as identity at the twin roots and counts as a repetition of
the same moving relation. On the core it acts as
the original moving row restricted to that core. For this convention,
a group using any copy of a relation counts as using that relation.
Modalities involving an outside agent are always identity and are
omitted throughout. Groups containing
both movers act as identity in these comparisons. Consequently a
visit to a code before the terminal level can only prolong one
run. No literal can differ in that part.

Thus there must be a first run using the terminal coordinate, or
a final move towards that coordinate. The sequence of completed
runs before that point traverses the indices at least through
\(L-1\). Its final modalities give the same signed increments as
in Theorem~\ref{th:pairsize}. Read only up to the first \(k\)
new extremes of the integer walk. The rest of the syntax path,
including any move inspecting the exceptional terminal code, is
irrelevant. This recovers all \(k=\lfloor\sqrt L\rfloor\) bits
from the occurrence alone.
\end{proof}

\section{Consequences of a given formula}\label{sec:approx}

Fix \(\F\) without any closure hypothesis. We prove the first part of
Theorem~\ref{th:individual}. For one agent the rank bound already gives
a constant sequence, so assume \(n\geq2\). The construction repeatedly
tests possible truth assignments for the forgotten side against the
visible model. Its completeness will be proved separately for each
proposed consequence. This avoids any compactness assumption about
common knowledge.

\subsection{Local conditions for propositional common knowledge}

Only the common knowledge tests in the two formulas will be needed.
For a finite list \(\mathcal E\) of propositional formulas introduce
a predicate \(u_\alpha\) for each \(\alpha\in\mathcal E\), intended to
mean \(C\alpha\). Replace each selected \(C\alpha\) by this predicate
and write a bar for the result. For each \(\alpha\in\mathcal E\) require
the following modal conditions globally, abbreviated by \(\Delta_{\mathcal E}\).
\begin{align}
 u_\alpha&\to \bx i(\alpha\land u_\alpha)
                           &&(i\in A),\label{eq:down}\\
 \neg u_\alpha&\to\bigvee_{i\in A}\di i\neg u_\alpha ,
                           &&\label{eq:move}\\
 \di i\neg u_\alpha&\to\
 \di i\left(\neg\alpha\vee\bigvee_{j\ne i}\di j\neg u_\alpha\right)
                           &&(i\in A).\label{eq:turn}
\end{align}
True common knowledge satisfies~\eqref{eq:down}. If common knowledge
fails, take a path to a violation. Even when its length is one, the
target has a loop, giving~\eqref{eq:move}. For~\eqref{eq:turn}, follow
a witnessing path starting with \(i\) and contract the initial \(i\)-run.
Either it ends at a violation of \(\alpha\) or the first different step
leads to a point still failing \(C\alpha\).

For a world \(x\) let \(P_x^+\) denote the conjunction of all \(\alpha\)
with \(u_\alpha\) true at \(x\), using \(\top\) for an empty conjunction.
The further condition we need is propositional,
\begin{equation}\label{eq:palette-match}
   u_\beta\text{ false at }x
      \quad\Longrightarrow\quad
    P_x^+\land\neg\beta\text{ is propositionally satisfiable}.
\end{equation}
This holds in every genuine model. The local conditions need not
realize common knowledge on the given frame. We next show that they
suffice for any finite modal depth after a change of model.

\begin{lemma}[Simultaneous realization to finite depth]\label{lem:palette}
Let a pointed pseudo-model carry valuations of the ordinary letters
and the predicates \(u_\alpha\) for \(\alpha\in\mathcal E\). Assume
\eqref{eq:down}--\eqref{eq:palette-match} everywhere. For each \(e\geq0\)
there is a genuine pointed model in the same class in which every
formula of depth at most \(e\) using only the tests \(C\alpha\) from
the list has the truth value of its translation at the initial point.
\end{lemma}
\begin{proof}
Use the full path tree from Section~\ref{sec:tree}, with all groups
permitted, recording the valuations of the final world at each tree node.
For a path word \(w\) let \(c(w)\) be the least number of consecutive
nonempty segments into which it can be partitioned so that the labels
in each segment have nonempty intersection. The empty word has value
zero. A saturated group move increases \(c\) by at most one. Indeed,
one passes to a prefix and then appends a segment all of whose labels
contain that group. A prefix cannot have greater cost.

Stop a path as soon as its final label is a singleton \(\{i\}\)
and \(c(w)\geq\max(1,e)\). Call the stopped nodes terminals.
Some branches need never stop. Saturate the remaining tree.
At every nonterminal all original group moves from its image are
still realized by direct children. Every saturated move between these
old nodes, terminals included, preserves the underlying group edge in
the pseudo-model by Lemma~\ref{lem:tree}.

At a terminal \(y\) with incoming singleton \(i\), the last image has
an \(i\)-loop. Hence the current valuation satisfies \(P_y^+\), by
\eqref{eq:down}. For each \(u_\beta\) false there, create a fresh point
with a valuation satisfying \(P_y^+\land\neg\beta\), possible by
\eqref{eq:palette-match}. If there are no such tests, make a single
point repeating the current valuation. Denote the fresh set by \(V_y\).
For \(j\ne i\), the former \(j\)-component of \(y\) was a singleton.
In \(\Sf\) make \(\{y\}\cup V_y\) one \(j\)-class. In the directed
cases every point of \(\{y\}\cup V_y\) has \(j\)-row \(V_y\).
Keep the old \(i\)-relation and give the fresh points just their own
\(i\)-loops. This preserves the frame laws and supplies all required
seriality. Only terminals among old points acquire new successors.

Whenever \(u_\alpha\) holds at an old point, every old step from there
leads to a point satisfying both \(\alpha\) and \(u_\alpha\), by
\eqref{eq:down}. Any fresh set entered on such a path also satisfies
\(\alpha\) throughout. The only possible return to old points from that
set is through its terminal. Thus \(C\alpha\) is true as required.

Conversely, take a false \(u_\beta\) at an old point. At a terminal one
of the fresh points violates \(\beta\) and can be reached by \(j\ne i\).
Otherwise~\eqref{eq:move} supplies a first \(i\) with
\(\di i\neg u_\beta\). By~\eqref{eq:turn} one can choose a direct
\(i\)-child violating \(\beta\) or with \(\di j\neg u_\beta\) for some
\(j\ne i\) at its image. In the latter case \(u_\beta\) is still false
there by~\eqref{eq:down}. Repeat with this \(j\) unless the child
is terminal. Such a process reaches a violation or a terminal, since a
suffix of \(k\) singletons with consecutive agents distinct needs at
least \(k\) segments. Thus all selected common knowledge tests have
their declared truth values at old points.

From the root, fewer than \(e\) group moves cannot reach a terminal.
The matching of steps at nonterminals and the preceding equivalence
at all old nodes give the assertion by induction on the remaining depth.
\end{proof}

For \(\Ld\) take the list empty and omit all extra conditions.
The corresponding realization statement follows directly from the full
untruncated path tree. A feature of Lemma~\ref{lem:palette} is that
it uses just one predicate for each distinct common knowledge test.

\subsection{Finite tables of obligations}\label{sec:tables}

Fix \(\varphi,P,Q\) as in Definition~\ref{def:ui}. Take as \(\mathcal E_P\)
the arguments of the common knowledge tests in \(\varphi\). Write
\(\Sigma_P\) for the subformula closure of \(\overline\varphi\), the
conditions \(\Delta_{\mathcal E_P}\) and all letters of \(P\).
Expand diamonds by duality. In \(\Ld\), use
\(\overline\varphi=\varphi\) and omit the extra predicates and axioms.
\begin{defn}[Tables and compatibility]\label{def:tables}
A \emph{table} \(t\) is a Boolean truth assignment on \(\Sigma_P\)
respecting all Boolean operations and making
\(\Delta_{\mathcal E_P}\) true. In \(\Sf\) also require \(t(\bx G\theta)=1\)
to imply \(t(\theta)=1\). These are finite syntactic tests.
Let \(\States_P\) be the set of such tables.

Write \(t\to_G u\) if for every \(\bx H\theta\in\Sigma_P\) with
\(H\subseteq G\) one has
\begin{equation}\label{eq:compat}
  t(\bx H\theta)=u(\bx H\theta),\qquad
  u(\bx H\theta)=1\ \Longrightarrow\ u(\theta)=1 .
\end{equation}
\end{defn}
These relations are nested with respect to group inclusion and have
equal rows along their edges. In \(\Sf\) they are reflexive.
Tables read from genuine models with their true common knowledge tests
satisfy the condition along each actual \(G\)-step by~\eqref{eq:rows}.

Write \(\exists_{\!0}U\,\alpha\) for ordinary propositional elimination
of letters in \(U\), by disjunction over Boolean assignments.
Put \(P_t^+=\bigwedge\{\alpha\in\mathcal E_P\mid t(u_\alpha)=1\}\)
and \(U=P\setminus Q\). In \(\Ld\), let \(\mathsf{Loc}_t\) specify just the current
\(Q\)-colour of \(t\) by its minterm \(\beta_t^Q\). In \(\Lc\) put
\begin{equation}\label{eq:local-test}
 \mathsf{Loc}_t=\beta_t^Q\ \land\ C(\exists_{\!0}U\,P_t^+)
 \ \land\!\!\!\!
 \bigwedge_{\substack{\beta\in\mathcal E_P\\t(u_\beta)=0}}
       \cD\bigl(\exists_{\!0}U\,(P_t^+\land\neg\beta)\bigr).
\end{equation}
Thus every reachable visible colour has an extension satisfying the
positive requirements, and each negative requirement has some reachable
witness admitting the indicated extension. These witnesses can differ.
The formula \(\mathsf{Loc}_t\) has depth zero, regardless of the size of the
propositional disjunctions.

Define formulas over \(Q\) recursively by
\begin{align}
 V_t^0 &= \mathsf{Loc}_t,\notag\\
 V_t^{k+1}
 &=\mathsf{Loc}_t\ \land\
 \bigwedge_{G\in\F}\bx G\bigvee_{t\to_G u} V_u^k
 \ \land\
 \bigwedge_{\substack{\bx G\theta\in\Sigma_P\\t(\bx G\theta)=0}}
    \di G\bigvee_{\substack{t\to_G u\\u(\theta)=0}} V_u^k,\label{eq:approx}\\
 A_k&=\bigvee_{t(\overline\varphi)=1}V_t^k .\notag
\end{align}
An empty disjunction is false. These formulas use none of the auxiliary
predicates. The box conjuncts require a possible table for every visible
successor. The diamond conjuncts require witnesses to the false boxes
of the proposed input table. Induction gives
\[
 \md(V_t^k)\leq k,\qquad V_t^{k+1}\Sat V_t^k,\qquad
                      \varphi\Sat A_k .
\]
For the last assertion assign each world its actual table and use the
compatibility observation. The sequence in~\eqref{eq:approx} is useful
even though \(A_k\) need not be the strongest depth-\(k\) consequence.

\begin{example}[A false box creates a request]\label{ex:tables}
Take \(\varphi=\di a(p\land q)\) in \(\Ld\), forgetting \(p\).
Use \(J=\bx a\neg(p\land q)\). The following are three possible
rows of the Boolean table list, with columns determined by negation
omitted.
\[
\begin{array}{c|cccc|c}
  &p&q&p\land q&J&\mathsf{Loc}_t\\\hline
 t_0&0&0&0&0&\neg q\\
 t_1&1&1&1&0&q\\
 t_2&0&1&0&1&q
\end{array}
\]
At \(t_0\) the false box asks for an \(a\)-successor of type \(t_1\).
The visible test for \(t_2\) is the same as for \(t_1\), but its
box bit prevents it from answering this request. All accepting
tables have \(J=0\). Their box condition permits either visible
colour, and the witness condition requires a \(q\)-successor.
Thus \(A_0\equiv\top\) and \(A_1\equiv\di a q\). Setting \(p\) true
everywhere shows directly that this last formula is an interpolant.
\end{example}

\begin{theorem}[Pairwise bound]\label{th:pair}
Let \(\chi\) omit \(P\setminus Q\). Put \(R=Q\cup\At(\chi)\) and form
a separate table set \(\States_R\) from \(\chi\) by the same rules.
For \(b=|\States_P|\cdot|\States_R|\),
\begin{equation}\label{eq:pair-bound}
        \varphi\Sat\chi\quad\Longleftrightarrow\quad A_b\Sat\chi .
\end{equation}
\end{theorem}
\begin{proof}
The implication from right to left follows from \(\varphi\Sat A_b\).
Suppose \(A_b\land\neg\chi\) is satisfiable. For \(j\geq0\) let
\(E_j\subseteq\States_P\times\States_R\) consist of all pairs \((t,v)\)
such that at some genuine point \(x\), \(V_t^j\) holds and the actual
right table of \(x\) is \(v\). In particular, current visible colours
agree in each pair. The sets decrease and
\(E_b\) contains a pair with \(t(\overline\varphi)=1\) and
\(v(\overline\chi)=0\). Since there are at most \(b\) pairs, there is
\(j<b\) with \(E_j=E_{j+1}\). We use only this one equality.

Give \(E_j\) the pseudo-relations
\[
 (t,v)\,S_G\,(u,w)
 \quad\Longleftrightarrow\quad
 t\to_G u\ \text{and}\ v\to_G w,\qquad (u,w)\in E_j.
\]
Use the two tables for the valuations, identifying their common letters.
For every \((t,v)\in E_j\), choose a witnessing point \(x\) for membership
in \(E_{j+1}\). Consider any false \(G\)-box of \(t\).
The corresponding diamond in~\eqref{eq:approx} gives a genuine successor
\(y\) with \(V_u^j\) for some compatible \(u\) falsifying the body.
The actual right table \(w\) of \(y\) is compatible with \(v\), and
\((u,w)\in E_j\). Conversely, a false \(G\)-box of \(v\) has a genuine
counterexample \(y\) at \(x\). The box conjunct of~\eqref{eq:approx}
provides a compatible \(u\) at this \(y\), giving the required pair.
The same box conjunct guarantees singleton seriality in \(\Kd\).
The remaining frame conditions follow from~\eqref{eq:compat}.

Every true box has a true body at every allowed successor by
\eqref{eq:compat}. Induction on subformulas therefore realizes both
tables throughout this pseudo-model, including
\eqref{eq:down}--\eqref{eq:turn} on each side.

In \(\Lc\) we still have to prove~\eqref{eq:palette-match} for the
\emph{combined} list. Use the genuine point \(x\) chosen for the pair
\((t,v)\). For a negative test on the left,
\eqref{eq:local-test} gives a reachable point whose \(Q\)-colour extends
to satisfy all positive left requirements and the required violation.
At that same point all positive right requirements hold, since \(v\)
is the actual right table at \(x\). Combine the extension with the actual
right colour. They agree on \(P\cap R=Q\). For a negative test on the
right, use an actual reachable violation, then use the common knowledge
conjunct of~\eqref{eq:local-test} to extend its \(Q\)-colour to meet all
positive left requirements. This also shows that repeated tests on
the two sides have consistent truth values.

At the distinguished pair from \(E_b\) we obtain
\(\overline\varphi\land\neg\overline\chi\). Since \(P\cap R=Q\), apply
Lemma~\ref{lem:palette} at \(e=\max(\md(\varphi),\md(\chi))\), or the
ordinary path tree in \(\Ld\). This gives a genuine model of
\(\varphi\land\neg\chi\) and proves the contrapositive.
\end{proof}

\begin{defn}[First loss]\label{def:loss}
The loss of a visible point is the first index at which the point
fails the output test. Put
\[
 \loss(N,x)=\min\{j\mid N,x\not\Sat A_j\},\qquad\min\zero=\infty .
\]
An infinite loss means survival of every finite test.
\end{defn}

\begin{cor}\label{cor:stabilize}
A uniform interpolant exists if and only if there is \(k\) such that
\(A_k\equiv A_j\) for every \(j\geq k\). Then \(A_k\) is one.
Equivalently, the finite losses are bounded by one natural number. It suffices to take finite models.
\end{cor}
\begin{proof}
If \(\psi\) is an interpolant, Theorem~\ref{th:pair} gives \(A_k\Sat\psi\)
for some \(k\), whereas \(\psi\Sat A_j\) for every \(j\).
Conversely, an eventually constant sequence supplies a strongest
consequence by~\eqref{eq:pair-bound}. A strict loss at any given stage
is witnessed by a finite model by Corollary~\ref{cor:finite}.
\end{proof}

The equality of one pair of consecutive \emph{output} formulas by
itself is not used as a stopping rule. In the proof of
Theorem~\ref{th:pair} equality was used for a set of paired tables
depending on a fixed test formula \(\chi\). This distinction is essential
when the test formula is allowed to vary.

\subsection{The approximations for the basic obstruction}\label{sec:exact}

The sequence has a short closed form for the input that caused the
failure. Use \(X=\bx G,Y=\bx H\), let
\[
 S_0=\neg q,\qquad S_{k+1}=\neg q\land XS_k\land YS_k,\qquad
 J=\bigvee_{\substack{B\in\F\\G\cup H\subseteq B}}\di B\top .
\]
An empty disjunction in \(J\) is false. Use exactly the box primitives
of \(\Phi\) in the table closure, with \(P=\{p,q\},Q=\{q\}\).
\begin{prop}\label{prop:exact}
In \(\Sf\), \(A_k\equiv S_k\) for all \(k\). In the directed cases,
\(A_0\equiv\top\) and for \(k\geq1\)
\[
                 A_k\equiv XS_{k-1}\land(J\to YS_{k-1}).
\]
The same identities hold in \(\Lc\).
\end{prop}
\begin{proof}
Write \(K\) for the outer \(K_a\)-box of \(\Phi\), and \(B\) for
its body. Construct a permanent unmarked table at each world \(x\).
Read \(q\) at \(x\), put \(p=0,K=1\), and set \(Xp,Yp\) true
exactly for the corresponding empty rows. These tables cover each
other in~\eqref{eq:approx}. Indeed an inherited group bit has a
constant value along the step, and an empty row cannot be traversed.
A false group bit has a witness because that row is nonempty.
In \(\Sf\) both group bits are false, as required by reflexivity.

The marked table with \(p=1,q=0,K=Xp=Yp=1\) survives to stage \(k\)
exactly at \(S_k\). This is true at zero. For any label containing
\(G\) or \(H\), compatibility forces \(p\), \(K\) and \(B\), hence
this same marked table, at the target. For every other label the
permanent unmarked table suffices. Induction gives the assertion.

In \(\Sf\) an accepting table must be the marked one by reflexivity.
In the directed cases it must have \(Xp=K=1\), so every \(G\)-successor
needs the marked table one stage earlier. If \(J\) holds, a joint
successor must also inherit the root's \(Yp\)-bit, forcing it true.
Then every \(H\)-successor needs the marked table as well. Conversely
start with \(p=0,Xp=K=1\) and the actual \(q\)-value. Set \(Yp\)
true exactly when \(J\) holds or the \(H\)-row is empty.
Use the marked table for successors by labels containing \(G\), or
containing \(H\) when the bit is true. Elsewhere use the permanent
unmarked table. A false \(Yp\) has an unmarked witness along \(H\)
itself, since \(G\not\subseteq H\). These choices prove sufficiency,
and the stage-zero assertion follows without any successor test.
No common knowledge tests occur in the closure.
\end{proof}

In the model of Figure~\ref{fig:path} with path length \(m\),
point \(0\) therefore first fails at stage \(m\) in all six systems.
The finite loss values of this single input are unbounded already
on a class of models of linear size.
\section{How much depth does Craig interpolation require?}\label{sec:craig}

For a valid implication \(\varphi\Sat\chi\), a Craig interpolant is a
formula \(\eta\) over \(\At(\varphi)\cap\At(\chi)\) satisfying
\(\varphi\Sat\eta\Sat\chi\). All modalities of the fixed family are
allowed. Put \(c_{\F}(d,e)\) equal to the supremum of the minimum such
depths for \(\md(\varphi)\leq d,\ \md(\chi)\leq e\). The language and the
frame class are implicit. By contraposition assume \(d\leq e\).
Let \(\eps=1\) for directed frames in \(\Lc\) and \(0\) otherwise.

\begin{mainthm}[Craig depth]\label{th:craig}
Craig interpolation holds for every family in both languages on the
three classes. For \(n\geq2\) its optimal depth is
\[
 c_{\F}(d,e)=
 \begin{cases}
 0&d=0,\\
 1&d=e=1,\\
 1+\eps&d=1<e\text{ and \(\F\) is intersection-closed},\\
 \infty&d=1<e\text{ and \(\F\) is not intersection-closed},\\
 \len(d)+\eps\,\ind{d<e}&d\geq2\text{ and \(\F\) is laminar},\\
 \infty&d\geq2\text{ and \(\F\) contains a crossing pair}.
 \end{cases}
\]
For \(n=1\) the values are the uniform bounds for depth \(d\).
For a fixed family, the depth for an individual implication of total
length \(s\) is at most \(2^{O(s)}\). If the family contains a crossing
pair, exponential growth is necessary already for \(d=e=2\), with just
one shared letter.
\end{mainthm}

\begin{proof}
Use Theorem~\ref{th:pair} with \(P=\At(\varphi)\) and
\(Q=P\cap\At(\chi)\). The formula \(A_b\) is a Craig interpolant. For
fixed agents, each side has linearly many distinct subformulas after
the expansion of the local tests. Each common knowledge argument adds
only a bounded number of new modal and Boolean operations, with its own
subformulas shared. Consequently \(b\leq2^{O(s)}\). The propositional
eliminations in~\eqref{eq:local-test} are performed after counting the
tables and add no depth. This proves existence and the length-dependent
upper bound.

Whenever the uniform bound is finite, it gives the indicated upper
bound for \(d<e\) and handles \(d=0\) and the one-agent case.
For equal depths we can match two finite ranks instead of preserving
the entire visible theory on one side.

\step{Equal positive depths}
Suppose \(\F\) is laminar or \(d=e=1\), in the latter case with no
restriction on \(\F\). Use \(m=L(d)\), taking \(m=1\) for every family
when \(d=1\). Given points of \(\varphi\) and \(\neg\chi\) agreeing to
rank \(m\) over \(Q\), build just the interior and its direct first
boundary children from Proposition~\ref{prop:upper}, with \(r=m\).
Stop at all these children. At depth one this is simply the root
and its direct children for every group. The two projections are now
symmetric. At an interior point all steps match in both projections,
using the top of each component as in Lemma~\ref{lem:tree}. All old
nodes have both images. Read the letters of each side from its own
image. They agree on \(Q\).

For a leaf \(y\) with incoming label \(S\), each \(i\in S\) gives a
loop at both images. If \(S\ne A\), add a private set \(V_y\) of points
for all pairs of colours from the two image palettes agreeing on \(Q\).
In \(\Ld\) one arbitrary point suffices. In \(\Lc\) both projections
cover the entire respective palette by rank-zero agreement. For every
\(j\notin S\) make \(\{y\}\cup V_y\) a class in \(\Sf\), or give all
these points row \(V_y\) in the directed cases. For \(i\in S\) use
just identity on the new points. No step from an interior node to a
new point has been introduced. The frame laws and seriality where
required are preserved.

In \(\Lc\), old edges preserve the palette inclusions on both sides.
New points and possible returns through \(y\) respect them since both
current image colours are already in the palettes. Every leaf with
\(S\ne A\) thus realizes both palettes. If \(S=A\), the leaf sees a
direct singleton sibling through any \(i\in S\). Such a sibling exists
because the label began a disjoint block or followed the root. Its
two images have the same respective palettes as those of the leaf,
by mutual \(i\)-accessibility. Since \(n\geq2\), the singleton sibling
has an added set. At interior points lift paths up to their first leaf,
as in Proposition~\ref{prop:upper}. The two required rank-\(d\) types
therefore hold simultaneously at the root. This contradicts validity.
The disjunction of the rank-\(m\) shared types of \(\varphi\) is
consequently an interpolant.

\step{Attaining finite bounds}
For \(d=e=1\) use the example in Lemma~\ref{lem:branch}.
For the general finite bound \(m=L(d)\), that lemma gives an
implication with both sides of depth at most \(d\) and only
\(q\) shared. When \(d<e\) and \(\eps=1\), use
\(\Omega\Sat\Lambda\) for \(m=1\). For \(m>1\) the two inputs
of Proposition~\ref{prop:pc-lower} again give a valid implication
with one shared letter, of depths at most \(d,d+1\), forcing
depth \(m+1\). In all these finite cases the two inputs can have
linear length in the required depth.

\step{Unbounded cases and the size lower bound}
Use the fixed input \(\Phi\) from Proposition~\ref{prop:cross} or,
in the missing-intersection case, \(\Phi'\) from
Proposition~\ref{prop:meet}. Both entail \(w_m\neg q\) for all \(m\),
with \(X=\bx G,\ Y=\bx H\). We encode a violation on the other side
using only fresh letters besides \(q\). Use the bits, carries, \(T,Z,E\),
\(u_j,B_0\) of Section~\ref{sec:counter} and a fresh mark \(z\).
Put \(\widehat T\theta=\neg T\neg\theta\) and
\begin{align*}
 I_z&=\bigwedge_{j<s}
       \big((u_j\to T(z\to x_j))\land(\neg u_j\to T(z\to\neg x_j))\big),\\
 W_m&=\di G(Z\land z)\ \land\
 K_a\bigl(z\to(B_0\land(E\to q)\land
             (\neg E\to(\widehat T z\land I_z)))\bigr).
\end{align*}
Here \(a\in G\cap H\), \(s=\lceil\log_2m\rceil\) in the counter,
and \(m\geq2\). A marked zero can always be extended by a marked
increment until value \(m-1\), where \(q\) holds. The first step
is by \(G\), and parity selects the successive alternating groups.
Hence \(w_m\neg q\Sat\neg W_m\).

Conversely, on the bad row of the corresponding separating model,
mark precisely positions \(1,\ldots,m\) there, assigning value \(i-1\)
at position \(i\), with correct carries. This satisfies \(W_m\).
The good root still satisfies the fixed left input. The only common
letter is \(q\), and its types agree at rank \(m-1\). Thus the minimum
Craig depth is exactly \(m\). The two sides together have length
\(O(\log m)\) with unit-cost names. This proves every remaining case.
\end{proof}

\section{What changes with unrestricted common knowledge?}\label{sec:unrestricted}

The restriction on common knowledge in Theorem~\ref{th:craig} matters even
for two agents with no distributed modalities beyond the singletons.
In this section write \(C^*\theta\) for the all-agent operator on
\emph{arbitrary} arguments, interpreted on the same positive paths as \(C\).
The star denotes the enlarged syntax, not the addition of a path of
length zero. Write \(\widehat C^*=\neg C^*\neg\).
Count every modal operator, including \(C^*\), as one level here.

Studer \cite[Theorem 3 and Section 4]{Studer} proved a failure of Beth
definability on arbitrary and on transitive frames and specifically
asked about the case of \(\Sf\). His negative result on the larger
classes does not entail one on the smaller class. Fang, Liu and
van Ditmarsch \cite[conclusion]{FLD} also raised the extension beyond
propositional common knowledge. The following example uses finite
equivalence frames. It works even when all group intersections are
available to a proposed definition.

\begin{defn}[Implicit and explicit definition]\label{def:beth}
A formula \(B(p,q)\) implicitly defines \(p\) from \(q\) if
\(B(p,q)\land B(p',q)\Sat p\leftrightarrow p'\) for a fresh letter
\(p'\). An explicit definition is a formula \(\delta(q)\) such that
\(B(p,q)\Sat p\leftrightarrow\delta(q)\).
The Beth property requires the second whenever the first holds.
\end{defn}

\begin{theorem}[A single modal layer inside common knowledge]\label{th:studer}
For at least two agents, on each of \(\Kf,\Kd,\Sf\), the language with
\(C^*\) fails Beth definability, Craig interpolation and uniform
interpolation for every family containing the singletons.
The failure of Craig interpolation has both sides of depth two, a
single shared letter and no nesting of common knowledge. The lower
bound against definitions holds even on finite \(\Sf\) frames and
even if all nonempty groups may be used. No implication between
two depth-one formulas witnesses failure of Craig interpolation.
\end{theorem}

\begin{proof}
Fix distinct agents \(a,b\). We transmit a Boolean value along a path
to a point where its value is prescribed. Agent \(b\) flips the value
exactly when the visible colour changes. The other agents preserve it.
With \(\oplus\) denoting exclusive or, set
\[
 R=q\land K_a q,\qquad
 e_i(p)=
 \begin{cases}
 p\oplus q&i=b,\\
 p&i\ne b,
 \end{cases}
\]
\[
 T(p)=\bigwedge_{i\in A}
 \big((e_i(p)\to K_i e_i(p))\land
       (\neg e_i(p)\to K_i\neg e_i(p))\big).
\]
In this proof \(R\) is a formula identifying the endpoint.
Put
\begin{equation}\label{eq:beth}
 B(p,q)=T(p)\land C^*T(p)\land\widehat C^*R
                         \land C^*(R\to p).
\end{equation}
At a point satisfying both copies of \(B\), take a positive path to
an \(R\)-point. At its endpoint both hidden values are true.
Along every edge the corresponding \(e_i\) is preserved for both
valuations. Thus equality of the two bits propagates backwards to
the initial point. This proves implicit definition on arbitrary
frames, including nonreflexive ones. It also proves
\begin{equation}\label{eq:studer-craig}
     B(p,q)\land p\ \Sat\ B(p',q)\to p'.
\end{equation}

For even \(m\), use the path \(0,\ldots,m\) with alternating
two-element classes, beginning with \(a\), then \(b\).
All remaining classes are singletons and all further agents have
the identity relation. Make \(q\) true at the even positions.
The only \(R\)-point is \(m\). Set \(p\) true there and work back,
flipping the bit on every \(b\)-edge and keeping it on every
\(a\)-edge. This valuation satisfies \(B\) at \emph{every} position.
In particular the values at \(j\) and \(j+2\) are opposite.

\begin{center}
\begin{tikzpicture}[x=1.46cm,y=1cm,
 v/.style={draw=ink,circle,minimum size=6.9mm,inner sep=0pt},
 lab/.style={font=\small}]
\foreach \j/\p in {0/1,1/1,2/0,3/0,4/1,5/1,6/0,7/0,8/1}{
 \pgfmathtruncatemacro{\qval}{1-mod(\j,2)}
 \node[v] (x\j) at (\j,0) {\(\j\)};
 \node[lab] at (\j,-.65) {\(\qval\)};
 \node[lab] at (\j,-1.12) {\(\p\)};
}
\foreach \i/\j in {0/1,2/3,4/5,6/7}
 \draw[thick,sea] (x\i)--node[above,lab]{\(a\)}(x\j);
\foreach \i/\j in {1/2,3/4,5/6,7/8}
 \draw[thick,brick] (x\i)--node[above,lab]{\(b\)}(x\j);
\node at (-.65,-.65){\(q\)};
\node at (-.65,-1.12){\(p\)};
\node[above,sea] at (x8.north){\(R\)};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{.94\linewidth}
\small\color{ink}For \(m=8\) the visible row has period two and the
forced row has period four away from the boundary. The last point
alone has a singleton \(a\)-class and satisfies \(q\).
\end{minipage}
\end{center}

Every subformula \(C^*\eta\) has a constant truth value on this
connected frame, however complicated its argument. It can therefore
be replaced by that constant when comparing two points of this
model. Every group step is an individual step or the identity.
For any proposed depth \(r\), take \(j,j+2\) both at distance
greater than \(r\) from either endpoint. Translation by two matches
all ordinary moves for \(r\) rounds, preserving \(q\). These points
agree on all visible formulas of depth at most \(r\) and disagree
on \(p\). There is no explicit definition. Any interpolant of
\eqref{eq:studer-craig} would give one, by taking \(p'=p\) in its
right implication. Uniform interpolation would in turn imply Craig
interpolation. Finally, two inputs of depth at most one have only
propositional arguments of common knowledge, and
Theorem~\ref{th:craig} supplies a Craig interpolant in that sublanguage.
\end{proof}

The same negative examples work if separate common knowledge
operators are admitted for all nonempty subsets of agents. On the
displayed models each such reachability relation is universal, one
of the two equivalences, or identity. The implicit definition only
uses the all-agent operator. Since \(B\) holds throughout the
countermodels, the obstruction to explicit definition applies also
if the defining assumptions are imposed at every world.

\begin{cor}[First failure with \(C^*\)]\label{cor:firstfull}
With \(C^*\) counted as one, the first possible failure of uniform
interpolation for \(n\geq2\) is at depth one for a missing nonempty
intersection and at depth two otherwise. For \(n=1\) every input
has a uniform interpolant.
\end{cor}
\begin{proof}
In the missing-intersection models of Proposition~\ref{prop:meet}
the singletons connect the frame, so all \(C^*\)-subformulas are
again constant. The same proof excludes a uniform interpolant.
For an intersection-closed family at depth one, the input lies in
\(\Lc\) with its old depth at most one. Proposition~\ref{prop:upper}
and Section~\ref{sec:zero} give a bounded morphism lift, which
preserves the extended language too. At depth zero propositional
elimination always suffices. Theorem~\ref{th:studer} supplies the
remaining failure. For one agent positive reachability is the
individual relation itself.
\end{proof}

\begin{example}[Recovering the hidden bit with a fixed point]\label{ex:recover}
The implicit definition~\eqref{eq:beth} has an explicit definition
in the fixed point language. Put \(q_1=q,\ q_0=\neg q\) and let
\(Z_0,Z_1\) be the simultaneous least solution of
\[
 Z_e=R_e\lor\bigvee_{i\ne b}\di i Z_e
       \lor\bigvee_{s,t\in\{0,1\}}
             (q_s\land\di b(q_t\land Z_{e\oplus s\oplus t})),
 \qquad R_0=\bot,\quad R_1=R .
\]
The two sets collect the starting bits from which a finite path
can end at an anchor with bit one, following the transport rules.
There is one subtlety on a directed frame. The root itself may
satisfy \(R\) without being positively reachable from itself.
Accordingly the defining expression for \(p\) under \(B\) is the
right side for \(e=1\) \emph{without} the initial \(R_1\) term.
It requires a positive path. Every such path ending at \(R\)
gives the same starting bit by the uniqueness argument, and at
least one exists. On \(\Sf\) the expression simplifies to \(Z_1\).
\end{example}

\section{When does the visible model admit a lift?}\label{sec:semantic}

There is a stronger reading of forgetting.
\begin{defn}[Semantic projection]\label{def:projection}
Put \(U=P\setminus Q\).
Write \(\mathcal E_\varphi\) for the pointed models related to a model
of \(\varphi\) by a bisimulation for all groups of \(\F\) preserving
every letter outside \(U\).
\end{defn}
This is the semantic projection used in
\cite[Definition 3.4]{WF} for one forgotten variable and the full
family. Definability of this projection over \(Q\) implies uniform
interpolation by invariance under bisimulation. We show exactly what
the stronger requirement adds.

Membership of \((N,x)\) in \(\mathcal E_\varphi\) is equivalent to the
existence of a pointed model of \(\varphi\) mapping to \((N,x)\) by a
bounded morphism preserving all letters outside \(U\). For the nontrivial
direction, take the bisimulation itself as a set of pairs, with
individual relations given by simultaneous steps in both coordinates.
Literal group intersections then give simultaneous group steps. Both
projections have the back property by bisimulation. The frame laws
are inherited, with singleton seriality supplied by the back property
when required. Read the letters in \(U\) from the model of \(\varphi\)
and all other letters from \(N\).

On \(N\) let \(F\) be the operator on tuples \((X_t)_{t\in\States_P}\)
of sets of worlds given by the right side of~\eqref{eq:approx} for
\(V_t^{k+1}\), reading \(V_u^k\) as membership in \(X_u\).
Call a tuple \emph{postfixed} if \(X\subseteq F(X)\) coordinatewise.
A tuple accepts \(x\) if \(x\in X_t\) for some \(t\) with
\(t(\overline\varphi)=1\).

\begin{theorem}[Semantic projection]\label{th:post}
For \(n\geq2\), \((N,x)\in\mathcal E_\varphi\) if and only if a
postfixed tuple accepts \(x\). This holds in both languages.
\end{theorem}
\begin{proof}
Given a bounded morphism as above, put \(y\in X_t\) if a preimage of
\(y\) has actual table \(t\). Lifting paths and projecting witnesses
gives \(\mathsf{Loc}_t\) at \(y\). Lifting single group steps and projecting the
witnesses for false boxes gives the rest of the inclusion.

Conversely, take all pairs \((y,t)\) with \(y\in X_t\). Put a
\(G\)-edge to \((z,u)\) if \(yR_G^N z\) and \(t\to_G u\). This is a
pseudo-model. Indeed, the relations are nested and have equal rows
along edges, with reflexivity in \(\Sf\). The first modal conjunct
of~\eqref{eq:approx} gives the back property to \(N\), hence also
seriality when required. Read the letters in \(U\) and auxiliary
predicates from the table and all other letters from \(N\).
The second modal conjunct witnesses every false box. True boxes follow
from~\eqref{eq:compat}. Subformula induction realizes the tables, hence
the translated global conditions. Start the full path tree at an accepting
pair \((x,t)\) and saturate as in Lemma~\ref{lem:tree}. It maps by a
bounded morphism to the pseudo-model and thence to \(N\).
This suffices in \(\Ld\).

\step{Preserving the visible model in \(\Lc\)}
We must realize the common knowledge tests while retaining this
bounded morphism to \(N\). Write \(d=\md(\varphi)\) and use the segment
count \(c\) from Lemma~\ref{lem:palette}. On each branch mark the
first edge whose parent has incoming singleton \(i\), whose own label
is a singleton \(j\ne i\), and whose parent's word has cost at least
\(\max(1,d)\). Such an edge is called a cut. Its child has cost one
larger than its parent, since the last two labels cannot belong to a
common segment. Every point in the subtree beginning at that child has
cost greater than \(d\). Call the nodes outside all cut subtrees old.

Duplicate each cut subtree before saturation, keeping a copy for each
negative test at its first node and at least one copy in all cases.
Each copy attaches to the same parent with the same label. The two
bounded morphisms still exist, since the added edges realize the same
steps. At the first node \(w\) in the copy for \(\neg u_\beta\), with
table \(v\), formula \(\mathsf{Loc}_v\) supplies a positive path in \(N\) to a
colour extendible to \(P_v^+\land\neg\beta\). Lift this path by direct
singleton children starting at \(w\), using the back property for pairs.
Change only the letters in \(U\) at the endpoint to realize the
extension. There is only one change per copy. The map to \(N\)
remains a bounded morphism preserving all letters outside \(U\).

Consider an old node with \(u_\alpha\) true before the changes.
Every positive path from it originally ended at a point satisfying
\(\alpha\), by~\eqref{eq:down}. If the endpoint was changed, the path
entered its cut subtree. The first step entering it must use the
singleton \(j\) on the cut. Its source also sees the first node \(w\)
of that subtree by \(j\), by the tree path criterion, even if the
step passes over \(w\). Thus \(u_\alpha\) held at \(w\) before the
changes, so the new endpoint satisfies \(\alpha\) as well.

At an old node with \(u_\beta\) false, use~\eqref{eq:move} and
\eqref{eq:turn} as in Lemma~\ref{lem:palette}. Follow direct singleton
children, changing agent at each step. A violation at an old node is
unchanged. Otherwise this process must enter a cut, since the cost of
an alternating singleton suffix is unbounded. At the cut target
\(u_\beta\) is false, either by propagation of the negative requirement
or because the target violates \(\beta\) and has a loop. Choose the
copy for this negative test and follow its lifted witnessing path.
Thus \(C\beta\) really fails. All selected common knowledge tests are
now correct at old nodes. Every node within \(d\) group steps of the
root is old, since each step increases \(c\) by at most one. Induction
on the remaining depth gives \(\varphi\) at the root.
\end{proof}

\begin{cor}\label{cor:imagefinite}
On models in which every individual row is finite, the projection
\(\mathcal E_\varphi\) is exactly the class satisfying all \(A_k\).
On finite models in this class there is a finite lift of the size
given in Lemma~\ref{lem:filter}.
\end{cor}
\begin{proof}
Intersect the stages \(V_t^k\) coordinatewise. At each required diamond
there are finitely many possible pairs of successor and table, and
at each given successor only finitely many possible tables. The
decreasing nonempty sets of choices have nonempty intersection. This
also holds for the initial table. The intersection is therefore
postfixed and accepts every point satisfying all \(A_k\). The converse
holds by monotonicity on all models. For the finite case apply
Lemma~\ref{lem:filter} to the resulting bounded morphism.
\end{proof}

\subsection{Elimination on finite models}\label{sec:finite-elimination}

Return to the original input languages \(\Ld,\Lc\). In the second one
\(C\) has propositional scope only. We now compare three operations:
preserving all visible consequences, defining the semantic projection,
and eliminating a fixed point on finite models.

\begin{defn}[The fixed point of the tables]\label{def:nu}
For each table \(t\), form \(F_t(\vec X)\) by replacing
\(V_u^k\) by the variable \(X_u\) on the right of the recursion for
\(V_t^{k+1}\) in~\eqref{eq:approx}. Write
\[
  \vec Z=\nu\vec X.\,(F_t(\vec X))_{t\in\States_P},
  \qquad
  \mathsf{Lift}_{\varphi,Q}=
              \bigvee_{t(\overline\varphi)=1} Z_t .
\]
This is a simultaneous greatest fixed point on a finite product of
powerset lattices. Each variable occurs positively, guarded by one
group modality. The tests \(\mathsf{Loc}_t\) are independent of the variables.
The empty disjunction is false.
\end{defn}

\begin{mainthm}[Forgetting and fixed point elimination]\label{th:fixed}
For either original language and \(n\geq2\), the formula
\(\mathsf{Lift}_{\varphi,Q}\) defines \(\mathcal E_\varphi\) over all
models. It preserves all consequences omitting \(P\setminus Q\)
even when the test formulas may use arbitrary modal fixed points.
For a formula \(\psi\) over \(Q\) in the original language, the
following are equivalent.
\begin{enumerate}
\item \(\psi\) is a uniform interpolant of \(\varphi\) in that language.
\item \(\psi\) is equivalent to \(\mathsf{Lift}_{\varphi,Q}\) on all
finite models.
\item The same equivalence holds on every model with finite individual
successor sets.
\end{enumerate}
All three are also equivalent to \(\psi\equiv A_j\) on all models
for every sufficiently large finite \(j\). In general, requiring the
equivalence in item 2 on arbitrary models is strictly stronger.
\end{mainthm}

\begin{proof}
The union of all postfixed tuples is postfixed by monotonicity.
Its image is postfixed too, so the union equals its image and is the
greatest fixed point. Theorem~\ref{th:post} now gives the first
assertion. Every model of the input is in the projection. Every
point in the projection is bisimilar, off the forgotten letters,
to a model of the input. Bisimulation invariance of the modal
\(\mu\)-calculus gives the consequence assertion, including fresh
letters. The test \(C\alpha\) itself has a greatest fixed point
definition by positive reachability.

If \(\psi\) is a uniform interpolant, it implies every \(A_j\).
Corollary~\ref{cor:imagefinite} gives item 3 in one direction, and
\(\varphi\Sat\psi\) gives the other by bisimulation. Item 3 implies
item 2. Now suppose item 2 holds. On finite models we have
\(\varphi\Sat\psi\), and \(\psi\Sat\chi\) for each permitted
consequence \(\chi\) of \(\varphi\), since a lift transfers \(\chi\).
These two entailments concern only the original language.
Corollary~\ref{cor:finite} therefore gives both on arbitrary models.
This proves item 1. The statement about the \(A_j\) follows from
Corollary~\ref{cor:stabilize} and uniqueness up to equivalence.
Proposition~\ref{prop:ray} below proves the strictness assertion.
\end{proof}

There is an important distinction in this proof. A finite countermodel
is used only for an implication between two ordinary formulas.
No finite model property for an implication involving
\(\mathsf{Lift}_{\varphi,Q}\) has been assumed.
For one agent the rank description of Section~\ref{sec:zero} already
gives the projection on every model without fixed points.

The simultaneous notation can be eliminated. For two blocks of
variables \(x,y\) with monotone right sides \(f,g\), solve
\(y_x=\nu y.\,g(x,y)\) and then
\(x^*=\nu x.\,f(x,y_x)\). Monotonicity of \(y_x\) in \(x\) follows
from the postfixed characterization. Every postfixed pair satisfies
\(y\leq y_x\), hence \(x\leq x^*\) and \(y\leq y_{x^*}\).
The pair \((x^*,y_{x^*})\) is fixed. Iteration eliminates all but
ordinary unary binders. This argument makes no claim that expanding
the resulting syntax tree preserves size.

\begin{example}[A fixed point that cannot be eliminated on finite models]\label{ex:nu}
On \(\Sf\), the projection for~\eqref{eq:basic} is defined by
\[
                        \nu Z.\,(\neg q\land XZ\land YZ).
\]
Indeed, mark all points reached by zero or more \(X,Y\)-steps from
the root. The root is an \(X\)-successor of itself. Propagation and
the back property give necessity even for a lift on another model.
No formula of the original language defines this set on finite
models, by Proposition~\ref{prop:cross}. The ray example below has the
opposite behaviour on finite models.
\end{example}

\subsection{A finite cycle and an infinite ray}\label{sec:ray}

\begin{prop}[A uniform interpolant without semantic forgetting]\label{prop:ray}
In the full three-agent language there is a depth-two formula over
\(p,q,r\) with a uniform interpolant over \(q,r\) whose semantic
projection is undefinable. This holds for all three classes, with or
without propositional common knowledge.
\end{prop}
\begin{proof}
Use \(L_0,L_1,L_2,L_3\) for the four minterms over \(q,r\), with
indices read modulo four. Put \(Z=abc\), \(G_0=G_2=ab\) and
\(G_1=G_3=ac\). Define
\begin{align*}
 \psi&=\di a\top\ \land\
 K_a\bigwedge_{i=0}^3
 \left(L_i\to(\di Z L_i\land\di{G_i} L_{i+1})\right),\\
 \zeta&=\bigwedge_{i=0}^3
 \left((p\land L_i)\to\di{G_{i-1}}(p\land L_{i-1})\right),\\
 \varphi&=\psi\land\di a p\land K_a\zeta .
\end{align*}
Think of \(\psi\) as requiring forward motion through the colours.
The extra letter marks a nonempty set on which one can always go back.

Take any finite pointed model of \(\psi\). In the \(a\)-row of the
root call a point active if it has a \(Z\)-loop. There is an active
point, since the row is nonempty and the \(Z\)-diamond supplies one.
From any active point of colour \(i\), first take a \(G_i\)-step to
colour \(i+1\), then a \(Z\)-step preserving that colour. The points
stay in the row by transitivity. The composite is a \(G_i\)-step to
an active point and can be reversed by~\eqref{eq:rows} and the loop
at the source. Finiteness yields a directed cycle of these forward
steps. Put \(p\) exactly on the cycle. The reversed steps witness
\(\zeta\). This establishes expansion of every finite model of \(\psi\)
without changing any other letters. By Corollary~\ref{cor:finite},
\(\psi\) is a uniform interpolant on all models.

Now take the natural numbers starting at zero, with \(R_a\) universal,
\(b\)-classes \(\{2j,2j+1\}\), and \(c\)-classes
\(\{2j+1,2j+2\}\) together with the singleton \(\{0\}\).
Give \(k\) colour \(k\bmod 4\). Then \(R_Z\) is identity and \(\psi\)
holds everywhere. If a lift existed, a \(p\)-point in the lifted
\(a\)-row would project to some \(k\). Successive applications of
\(\zeta\) must stay in the lifted row and project to
\(k-1,k-2,\ldots,0\). There is no required predecessor at zero.
This contradicts the existence of the lift. Any defining formula
over \(q,r\) would be a uniform interpolant and thus equivalent to
\(\psi\), which is impossible.
\end{proof}

The failure on this ray can be timed precisely. Continue the iteration
of~\eqref{eq:approx} at limit ordinals by coordinatewise intersection
of the table sets and apply \(F\) again at successors. Every finite
stage accepts the root, since \(\psi\) implies every \(A_k\). Some
accepting table survives at \(\omega\) by finiteness of the set of
tables. But at position \(k\), every table asserting
\(p,\zeta,K_a\zeta\) is gone by stage \(k+1\). This follows by induction
from the missing predecessor at zero and the fact that compatibility
for \(G_{i-1}\) carries \(K_a\zeta\) and its body to the target.
At \(\omega+1\) no accepting root table can witness \(\di a p\).
The distinction between stabilization of the output formulas and
realization of a postfixed tuple is therefore visible at the first
successor of a limit.

\subsection{The projection can be complete analytic}\label{sec:analytic}

We now determine how far the example of Proposition~\ref{prop:ray}
can be pushed. All models in the reduction have equivalence relations.
We give the statements for every frame class, since the argument also
rules out lifts in the larger classes.

Use the usual product coding of models on \(\mathbb N\) by the bits of
their individual relations and the valuations on the fixed finite visible
alphabet. Distinguish point zero. Validity of the frame laws is Borel.
For definiteness regard invalid codes as lying outside the sets in
question. A complete analytic set is an analytic set to which every
analytic subset of Baire space continuously reduces.

\begin{mainthm}[Countable models]\label{th:analytic}
For each of the three frame classes and both languages, the following
dichotomy holds on countable models.
\begin{enumerate}
\item If \(\F\) is laminar, every projection \(\mathcal E_\theta\)
is definable by a formula, in particular Borel.
\item If \(\F\) contains a crossing pair, some depth-two formula over
\(p,q,r\) has complete analytic projection after forgetting \(p\).
\end{enumerate}
In the full three-agent language the formula \(\varphi\) of
Proposition~\ref{prop:ray} witnesses the second assertion, even though
its uniform interpolant has depth at most two.
\end{mainthm}
\begin{proof}
For laminar families apply the lifting construction of
Proposition~\ref{prop:upper} and the cases of Section~\ref{sec:zero}.
It gives a formula \(U_r\) defining the projection. Truth of a fixed
formula on countable models is Borel by induction, including a countable
test over finite paths for common knowledge. For any family and
\(n\geq2\), existence of an accepting postfixed tuple is existential
quantification over finitely many sets of natural numbers with a Borel
matrix, by Theorem~\ref{th:post}. Hence all projections are analytic.

For hardness we describe a class of models. Let \(f\) be a function
from a nonempty set \(W\) to itself, and let \(i(x)\in\mathbb Z/4\)
be a colouring with \(i(f(x))=i(x)+1\). Call \(f(x)\) the parent
of \(x\). Make \(a\) universal. For each point \(y\) put
\[
                       B_y=\{y\}\cup f^{-1}(y).
\]
For \(b\) take as equivalence classes the \(B_y\) with \(i(y)\)
odd, and for \(c\) those with \(i(y)\) even. Each is a partition.
A point of colour \(i\) sees its parent by \(G_i\) and its children
by \(G_{i-1}\), using the notation of Proposition~\ref{prop:ray}.
In particular the \(G_{i-1}\)-successors of colour \(i-1\) are
\emph{exactly} its children. The visible formula \(\psi\) always
holds. Thus, for any choice of distinguished point,
\begin{equation}\label{eq:backseq}
 (W,o)\in\mathcal E_\varphi
 \quad\Longleftrightarrow\quad
 \exists x_0,x_1,\ldots\quad f(x_{j+1})=x_j\quad(j\geq0).
\end{equation}
One direction marks the sequence on the given frame. For the other,
a marked point in the lifted \(a\)-row yields the sequence by projecting
successive witnesses to \(\zeta\). All such witnesses remain in that row.

Now let \(T\subseteq\mathbb N^{<\omega}\) be a tree containing the
empty sequence. Use its immediate predecessor as the parent map
on nonempty sequences. Give the empty sequence an infinite succession
of new parents. Use colour \(-|s|\bmod4\) on sequences and continue
the colouring along the added ray. An infinite sequence as in
\eqref{eq:backseq} exists exactly when \(T\) has an infinite branch.
This reduction is continuous. Enumerate the disjoint union of all
potential vertices once, starting with the empty sequence. Retain the
members of \(T\) and all the added vertices in that order. Any finite
list of output coordinates is determined by finitely many input bits,
since the list of added vertices is infinite. Ill-founded trees are
complete analytic \cite[Theorem 27.1]{Kechris}. Requiring a root causes
no change, as one can always add the empty sequence.

For a general crossing \(G,H\), take any common agent \(a\). In
\(\zeta\) use \(G,H\) instead of \(ab,ac\), and use just the input
\(\di a p\land K_a\zeta\). Give common agents the universal relation,
the two set differences the \(b,c\) relations respectively and
all other agents the identity. The same proof of~\eqref{eq:backseq}
applies, with no assertion about interpolation for this shortened
input.
\end{proof}

For \(\Sf\) the last construction can keep \(\psi\) with its
\(Z\)-diamonds deleted. In finite models the forward steps themselves
are reversible, so the cycle proof applies to any crossing pair.
In all three classes one can keep \(\psi\) unchanged whenever a named
group \(Z\) contains \(G\cup H\), since a \(Z\)-loop then suffices for
both reversals. In this last case assign universal relations also to
the extra agents of \(Z\) in the displayed models. Then \(R_Z\)
contains every loop, as required.

For the specific \(\varphi\) of Proposition~\ref{prop:ray} the projection on
\emph{arbitrary} models is defined by the greatest fixed point formula
\[
 \psi\ \land\ \di a\,\nu U.\!
 \bigwedge_{i=0}^3
 \left(L_i\to\di{G_{i-1}}(L_{i-1}\land U)\right).
\]
Indeed, the greatest fixed point is the set of starts of infinite
backward colour paths. Any such path beginning in the \(a\)-row stays
there, and marking it witnesses the input on the given frame.
Conversely a lift projects a path as in~\eqref{eq:backseq}.
This describes the precise extra condition omitted by the interpolant.

Theorem~\ref{th:analytic} concerns membership in a fixed projection.
For comparison, Sánchez Terraf \cite{ST} proves analytic completeness
of bisimilarity as a binary relation on countable transition systems.
Here the input to the reduction is a single model with three equivalence
relations. In the example with \(\psi\), a single depth-two formula captures
all visible consequences although membership in the projection is
not Borel.

\subsection{Exact transfinite rejection stages}\label{sec:ordinals}

We compute the stage for the same fixed formula \(\varphi\), using
the precise tables of Section~\ref{sec:tables}. This is a question
about the descending iteration on individual models. Closure ordinals
for other modal fixed point formulas are studied, for example, in
\cite{GS}.

\begin{theorem}\label{th:ordinal}
For every nonzero limit ordinal \(\lambda\) there is a model of \(\psi\)
on which the initial test for \(\varphi\) first fails at
\(\lambda+1\). It may be chosen countable when \(\lambda\) is countable.
Thus the supremum of first rejection stages on countable models for
this single input is \(\omega_1\).
\end{theorem}
\begin{proof}
Use a parent map as above, with no infinite sequence
\eqref{eq:backseq}. Put
\[
 h(x)=\sup_{f(y)=x}(h(y)+1),\qquad
                  \lambda=\sup_{x\in W}(h(x)+1).
\]
The second ordinal is a limit since \(h(f(x))>h(x)\).
Every nonzero limit is obtained in this way. For each
\(\beta<\lambda\) take a separate tree of finite strictly decreasing
sequences of ordinals below \(\beta\), with the empty sequence as root.
Attach an infinite ray of parents above each root as in the preceding
proof. The root has height \(\beta\) and its \(j\)-th added parent
has height \(\beta+j<\lambda\). This gives the required cardinality
as well.

\step{Upper bound}
At \(x\), all tables asserting \(p,\zeta,K_a\zeta\) are lost by
stage \(h(x)+1\). Indeed, a compatible reply to the predecessor
diamond must assert the same three formulas at a child, since the
step is an \(a\)-step. By well-founded induction every such reply
is lost by \(h(x)\), and a point of the wrong colour cannot be used.
Thus at stage \(\lambda+1\) no initial table can witness \(\di a p\).

\step{Lower bound}
At a point \(x\) of colour \(i\), consider the following tables,
indexed by bits \(e,s,t\). Read \(p\) as \(e\), require
\(e\leq s,t\), and give all purely visible subformulas their actual
values. Set \(\di a p\) and \(K_a\zeta\) true. Among the four tests
\(\di{G_j}(p\land L_j)\), assign
\[
          j=i-1\ \mapsto\ s,\qquad
          j=i\ \mapsto\ t,\qquad
          \text{the two other indices}\ \mapsto\ 0 .
\]
Thus \(s\) records a marked child and \(t\) a marked member of the
fibre \(f^{-1}(f(x))\). These instructions specify every box in the
closure, by duality. All Boolean values are then determined. In
particular \(\zeta\) is true. The reflexivity tests hold even for
formal tables, since \(e=1\) implies \(t=1\). These tables assert
\(\varphi\).

We claim that for every \(\xi\leq\lambda\) all the indicated tables
satisfying
\begin{equation}\label{eq:flags}
        s=1\ \Longrightarrow\ h(x)\geq\xi,\qquad
        t=1\ \Longrightarrow\ h(f(x))\geq\xi
\end{equation}
survive stage \(\xi\). The initial test just reads the visible
colour. The limit step is immediate. Suppose~\eqref{eq:flags}
holds at \(\xi+1\).

To cover all visible successors at stage \(\xi\), keep the table at
\(x\) itself whenever the target is \(x\). At another target choose
\(e'=0\). For a move imposing only the \(a\)-box constraints take
\(s'=t'=0\). For a move by \(ab\) or \(ac\), the common row is some
\(B_y\). Copy the row's single potentially nonzero marked bit, namely
\(s\) if the source is \(y\) and \(t\) otherwise. At the target this
bit is \(s'\) if the target is \(y\) and \(t'\) otherwise. Set the
unused bit to zero. This respects~\eqref{eq:flags} since the bound for
the copied bit concerns \(h(y)\) at both ends. Moves by \(b,c,bc\)
alone impose no relevant box constraints, and \(abc\) is identity.
All visible box constraints are respected by actual truth.

To witness the required marked diamonds, for a true row bit at \(B_y\)
choose a child \(z\) of \(y\) with \(h(z)\geq\xi\). Such a child exists
by \(h(y)\geq\xi+1\). Give it \(e'=s'=t'=1\). This is compatible
with the row bit and satisfies the induction hypothesis. For
\(\di a p\) choose any \(z\) with \(h(z)\geq\xi\), possible since
\(\xi<\lambda\), again using three ones. Purely visible diamonds
are handled by the preceding coverage argument. This proves the
claim by~\eqref{eq:approx}.

At \(\lambda\) the all-zero choice of bits therefore still accepts
at every point. The upper bound gives the exact rejection stage.
On a countable model there are only countably many positions. Each
strict successor stage deletes a new position, so stabilization
occurs at a countable ordinal. The exhibited countable examples
are cofinal in \(\omega_1\).
\end{proof}
\subsection{An exact depth bound in the number of worlds}\label{sec:cap}

There is an alternative to bounding the depth or the length of the
input. One can bound the size of the models on which an answer must
be correct. Even if no single formula works on all finite models,
the optimal general bound at each finite size has a simple form.
In this subsection the output may use unrestricted all-agent
common knowledge \(C^*\), counted as one. The input of each lower
bound uses only group boxes and Boolean operations.

\newpage
\begin{theorem}[A bound on model size]\label{th:cap}
On pointed models of at most \(N\geq2\) worlds, every property
over a fixed finite visible alphabet invariant under group
bisimulation is definable there by a formula of depth at most
\[
             \begin{array}{c|ccc}
             &\Sf&\Kf&\Kd\\\hline
             \text{depth}&N&N+1&N+1 .
             \end{array}
\]
In particular this holds for the restriction of any bisimulation
projection. The bounds are sharp in the full three-agent language
for \(N\geq3\) in \(\Sf\) and for \(N\geq6\) in the two directed
classes. Each sharpness example is the projection of a single
fixed depth-two input, independent of \(N\), forgetting one bit.
For \(\Sf\) any crossing pair suffices.
\end{theorem}
\begin{proof}
\step{One global comparison}
Restrict to the submodel generated by the distinguished point.
Take ordinary types in \(\Ld\) on the visible alphabet. On a
model of at most \(N\) worlds the partition by these types is
stable by rank \(N-1\). Each strict refinement adds at least one
part and one equality implies all subsequent equalities. In
\(\Sf\) rank \(N-2\) suffices. If there are at least two colours
the count saves one step, and with one colour every relation is
serial and the partition is already stable. Write \(b\) for the
respective stabilization bound.

Suppose two roots agree up to depth \(b+2\) with \(C^*\).
The sets of ordinary rank-\((b+1)\) types in the two generated
models coincide. For each type, test its characteristic formula
at the root or at a positively reachable world. In each model
every rank-\(b\) type has a unique rank-\((b+1)\) extension among
realized types, by stability. These extensions therefore agree
across the models. Pairing worlds of equal rank-\(b\) type gives
a bisimulation containing the roots. Consequently the disjunction
of the finitely many positive rank-\((b+2)\) types in the extended
language defines the property. The type construction is that of
Definition~\ref{def:types}, treating positive reachability as one
additional relation.

\step{A fixed input}
For a visible test \(\beta\) and \(X=[ab],\,Y=[ac]\) put
\[
 \Theta_\beta=\di a p\land K_a\bigl(p\to(\neg\beta\land Xp\land Yp)\bigr).
\]
Its projection says that some \(a\)-successor has no \(\beta\)-point
reachable by zero or more \(X,Y\)-steps. Necessity follows by
lifting paths, and sufficiency by marking the points so reached.
Write \(S_0^\beta=\neg\beta\) and
\(S_{j+1}^\beta=\neg\beta\land XS_j^\beta\land YS_j^\beta\).
On at most \(N\) worlds \(\di a S_{N-1}^\beta\) suffices, by
simplicity of shortest paths. Thus these particular definitions
do not even need \(C^*\).

Take two models on \(0,\ldots,N-1\), pointed at \(0\), with \(a\)
universal. In the first use the alternating \(b,c\) pairs on the
path in that order, starting with \(b\), and singleton classes
elsewhere. In the second remove the very last edge, splitting its
class into two singletons. In \(\Sf\) take \(\beta=q\), true only
at \(0\). As in Proposition~\ref{prop:cross} this works with copies
of the three relations for any crossing pair.

For the directed lower bound take \(\beta=[bc]\bot\) and change
only the \(c\)-row of \(0\) in both models to \(\{3,4\}\). This
is an unchanged \(c\)-class for \(N\geq6\). No other \(c\)-row
contained \(0\), so the relations satisfy the \(\Kd\) laws. The
\(bc\)-row of \(0\) is now empty, and every other point has a
\(bc\)-loop. Use the same visible colour everywhere. In either
construction \(\beta\) holds just at \(0\). In the intact path
every point can reach \(0\), whereas after the cut the last point
cannot. Thus the roots differ on the projection.

\step{The last edge costs one more round}
Put \(t=0\) in the equivalence case and \(t=1\) in the directed
example. At rank \(t\) the corresponding points agree, and all
positive indices have the same type across the two paths. For
\(0\leq j\leq N-2\) the following two assertions hold at rank
\(t+j\).
\begin{enumerate}
\item All corresponding points agree.
\item All points of index greater than \(j\) have the same type
across the two models.
\end{enumerate}
For induction, the only rows changed by cutting the edge are at
its two ends. In the directed example the extra row out of \(0\)
is fixed in both models and does not change any intersection at
those ends. Up to the preceding round the two ends have the same
type, so losing the other endpoint is immaterial. At a positive
index the nonuniversal moves stay put or change index by one.
Each such row contains the point itself. A universal step can
always be matched at the same index, as can a \(C^*\)-step.
This proves both assertions. Finally the root rows are unchanged,
so at \(0\) agreement lasts one further round, through rank
\(t+N-1\). This proves sharpness.
\end{proof}

The theorem restricts the models at which the projection is tested.
In general it imposes no size bound on a witnessing lift. For
\(\Theta_\beta\) the marking argument actually gives a witness
on the very same frame. Consequently these same minimum depths
apply even to uniform interpolation with all entailments restricted
to models of at most \(N\) worlds. In particular the linear lower
bounds do not depend on larger auxiliary models.

\section{Can a richer output language restore an interpolant?}\label{sec:restore}

We return to inputs in \(\Ld\) or \(\Lc\). Allow both the proposed
interpolant and the test consequences to use \(C^*\) with arbitrary
arguments. Its failure in Theorem~\ref{th:studer} concerned inputs
already using this stronger operator. For old inputs the following
result gives a different comparison.

\begin{defn}[Surface depth]\label{def:surface}
Write \(\mathcal L^*\) for the all-agent extension with \(C^*\)
and let \(r\) be the ordinary depth in it, counting \(C^*\) as one.
The surface depth \(r_0\) counts the largest number of nested
group modalities \emph{outside} the scope of any common knowledge
operator. Equivalently replace each outermost \(C^*\)-subformula
by an atom before taking depth.
\end{defn}

\begin{theorem}[Conservativity for old inputs]\label{th:restore}
Let \(n\geq2\) and \(\varphi\) be of depth \(d\) in one of
\(\Ld,\Lc\), called the base language. In each of the three frame
classes the following hold for every family containing the singletons.
\begin{enumerate}
\item Every base uniform interpolant is also uniform for all
\(\mathcal L^*\)-consequences. Conversely, existence of a uniform
interpolant in \(\mathcal L^*\) implies existence in the base
language.
\item Given such an extended interpolant of depth \(r\) and surface
depth \(r_0\), an equivalent base interpolant exists within the
following depth bounds.
\[
\begin{array}{c|ccc}
\toprule
   &\Kf&\Kd&\Sf\\\midrule
 \Ld &(d+4)r&r_0&r_0\\
 \Lc &(d+4)r&(d+4)r&r_0\\
\bottomrule
\end{array}
\]
In particular the least surface depth is exactly the old minimum
in all entries marked \(r_0\).
\end{enumerate}
\end{theorem}

The proof has two parts. Fresh letters allow the extended language
to describe a finite model up to bisimulation. In the reverse direction
we modify two models far from their roots so that global tests cannot
tell them apart.

\subsection{Finite diagrams and shallow tests}

Lemma~\ref{lem:filter} and Corollary~\ref{cor:finite} give the finite
model property also for \(\mathcal L^*\). In the closure add
\(\bx i(\theta\land C^*\theta)\) for every \(C^*\theta\) and every
individual \(i\). There are only the original common knowledge
subformulas to process. The induction for a true or false common
knowledge assertion uses truth of the proper subformula \(\theta\)
at the endpoints, with no restriction on its depth.

\begin{prop}[Finite diagrams]\label{prop:diagram}
For arbitrary \(\varphi,\psi\) in \(\mathcal L^*\) with the
alphabets of Definition~\ref{def:ui}, \(\psi\) is uniform for
\(\varphi\) if and only if it defines \(\mathcal E_\varphi\) on
finite models.
\end{prop}
\begin{proof}
The direction from finite agreement follows by the same two ordinary
entailments as in Theorem~\ref{th:fixed}, using the extended finite
model property. For the other direction, \(\varphi\Sat\psi\)
already gives one inclusion by bisimulation. Fix a finite visible
model \(N,o\) satisfying \(\psi\). Assign each point \(x\) a distinct
binary minterm \(l_x\) over fresh letters. Let \(D\) require one of
these codes and for each \(x\) include the clauses
\[
  l_x\to\left(\beta_x^Q\land
     \bigwedge_{G\in\F}\left(
     \bx G\bigvee_{y\in R_G(x)}l_y\ \land\
     \bigwedge_{y\in R_G(x)}\di G l_y\right)\right).
\]
Here \(\beta_x^Q\) gives the visible colour of \(x\).
The formula \(\Delta_N=l_o\land D\land C^*D\) holds in the coded
model. Any model satisfying it is \(Q\)-bisimilar to \(N,o\),
by relating each reachable world, including the root, to its code.
If \(\varphi\land\Delta_N\) were unsatisfiable, uniformity would
give \(\psi\Sat\neg\Delta_N\), a contradiction. A witness therefore
exists. The product of related pairs from Section~\ref{sec:semantic}
copies all remaining letters from \(N\), so a \(Q\)-bisimulation
suffices for the stated projection.
\end{proof}

\begin{cor}[Two levels of tests suffice]\label{cor:shallow}
Suppose \(\varphi\Sat\psi\) in \(\mathcal L^*\). To verify uniformity
it suffices to check that \(\psi\) implies every permitted consequence
of \(\varphi\) of depth at most two, allowing arbitrarily many fresh
letters. Two is best possible for \(n\geq2\). At this fixed test
depth no fixed bound on the number of fresh letters suffices.
\end{cor}
\begin{proof}
The only additional consequences in the proof of
Proposition~\ref{prop:diagram} were negated diagrams of depth two.

For sharpness let \(\varphi=p\land\di a\di b q\) and
\(\psi=\di a\top\land\widehat C^* q\), with \(a\ne b\).
For any pointed model of \(\psi\), including arbitrary fresh
valuations, add a new point \(y\) to the nonempty \(a\)-row of
the root, extending every identical row in the same way. Give
\(y\) this extended row and the visible and fresh values of an
old member. Give it a \(b\)-class with one further new point \(z\)
carrying the values of a positively reachable \(q\)-point. Give
all remaining new rows singleton loops and leave the other old
relations unchanged. Set \(p\) true at the root. This is a model
of \(\varphi\) in the same frame class. At the root all group
colour sets and the reachable palette are unchanged. Thus every
allowed depth-one consequence holds at the original point.
Yet on the four-point alternating \(a,b,a\) path with \(q\) only
at the end, \(\psi\) holds at the start and \(\di a\di b q\) fails.

Finally let \(\gamma_m\) forbid \(q\) at the endpoints of all
alternating words starting with \(a\) of lengths zero through \(m\).
This gives a strictly decreasing sequence of model classes, by
the alternating paths. For a fixed number of fresh letters there
are only finitely many inequivalent depth-two tests up to renaming.
The increasing lists of consequences of \(\gamma_m\) therefore
stabilize. For sufficiently large \(m\), take
\(\varphi=p\land\gamma_{m+1}\) and \(\psi=\gamma_m\).
The restricted test passes but \(\gamma_{m+1}\) is missing.
\end{proof}

\subsection{The local information needed for a lift}

The test for \(\mathcal E_\varphi\) may have no bounded modal
depth. Nevertheless there is a bound on the part of the underlying
graph needed, if that part is given in full. Distances below use
directed individual steps. A ball is the induced submodel on the
worlds reachable within the given number of steps, including the root.

\begin{lemma}[Locality of lifting]\label{lem:ball}
For the base input of Theorem~\ref{th:restore}, suppose two visible
models have isomorphic rooted balls of radius \(d+1\) over \(Q\).
In \(\Lc\) require also agreement of the visible palettes at
corresponding points, with the palettes computed in the ambient
models. Then the roots agree on membership in \(\mathcal E_\varphi\).
\end{lemma}
\begin{proof}
Identify the balls and suppose \(M\) satisfies \(\varphi\) with
a bounded morphism onto the generated part of the first model
\(N\), as in Section~\ref{sec:semantic}. Build a full path tree
mapping to the second model \(N'\). Keep also an image in \(M\)
until the first node \(u\) on a branch with segment count
\(c=d+1\) as in Lemma~\ref{lem:palette}. Keep \(u\) itself paired.
Before this boundary take all simultaneous steps consistent with
the given morphism and the identified balls. This covers both
sets of successors by the back and forth properties. Indeed a
word of count \(c\) reaches a point within distance \(c\), by
transitivity on each segment. Thus both endpoints of every
required step lie in the balls.

On paired nodes read the hidden letters from \(M\). On all nodes
read letters outside the hidden set from \(N'\). Below \(u\) use
all steps of \(N'\) without a second image. In \(\Ld\) the remaining
hidden values are arbitrary. In \(\Lc\) write \(P_u\) for the full
\(P\)-palette at the image of \(u\) in \(M\). For each strict
descendant allow all colours from \(P_u\) extending its visible
colour, taking separate copies. Such extensions exist because the
visible palette agrees at \(u\), and the morphism projects the full
palette onto it. Saturate the tree. The map to \(N'\) is a bounded
morphism. Every group step from a node of count at most \(d-1\)
reaches a paired node of count at most \(d\), by the segment
bound. These moves project to \(M\) by Lemma~\ref{lem:tree}, and
direct children lift all its required moves.

For \(\Lc\), assign to every paired node its full image palette
and to every strict descendant of \(u\) the palette \(P_u\).
A step by an individual agent can only decrease this assigned set
and leads to a colour in the source set. To see this, project strict
descendants to their boundary ancestors. A tree path between
different projected nodes is a subpath of the original path.
If a target was shortened, the boundary edge belongs to that
path, so the incoming-label condition in the directed cases holds.
Thus the shortened step maps to an actual step in \(M\).
Within one boundary subtree the assertion follows from the
constant assigned set and the loop of the image of \(u\) for
an agent on its incoming edge.

Conversely, from a node of count at most \(d\), follow any finite
positive path in \(M\) to a prescribed colour, using direct singleton
children until the path ends or reaches a first boundary node.
In the latter case, if a suffix remains, the required visible colour
is positively reachable from the corresponding point of \(N'\)
by palette agreement. Follow such a path below the boundary,
choosing the required full colour at its end. This realizes every
assigned colour at the relevant nodes. Rank induction now gives
\(\varphi\) at the new root. Interchange the two models for the
converse.
\end{proof}

\subsection{Connecting two finite models outside the relevant balls}

\begin{proof}[Proof of Theorem~\ref{th:restore}]
The forward assertion follows at once from Theorem~\ref{th:fixed}
and Proposition~\ref{prop:diagram}. Conversely let \(\psi\) be an
extended interpolant. By the diagram proposition it defines the
projection on finite models. We show that on finite models membership
in the projection depends only on the base type at the indicated
rank. The disjunction of the corresponding characteristic formulas
then gives the required interpolant by Theorem~\ref{th:fixed}.
Both interpolants are equivalent on arbitrary models by uniformity
in the extended language.

\step{Layers}
Take two finite pointed models and replace each by a product with
a finite frame of histories. Put \(D=d+2\). The histories are the
words of length at most \(D\) on individual agents without consecutive
repetitions. For agent \(i\) put \(w,wi\) in one class whenever
\(wi\) is a history, with other classes singletons. Take each
individual relation coordinatewise in the product and read all
letters from the original point. The roots have empty history.
Projection is a bounded morphism since one can hold the history
fixed. Thus membership in the projection is unchanged. Each move
changes the history length by at most one.

\step{Equivalence frames}
In \(\Sf\) use generated models. Each product is connected, since
one can vary either coordinate while holding the other fixed.
Choose a history of length \(D\) and an agent different from its
last letter. Merge one class of that agent there with one such
class in the other product. This leaves both balls of radius
\(d+1\) unchanged. In \(\Lc\) the original visible palettes agree
by rank-zero agreement, so they too are unchanged. Apply
Lemma~\ref{lem:ball}. To preserve agreement at rank \(r_0\)
in this argument take the history length bound to be
\(\max(D,r_0+1)\) instead of \(D\). In the connected union every
\(C^*\)-test is constant. The roots therefore agree on \(\psi\)
whenever they agreed originally to base rank \(r_0\).

\step{Directed frames}
Keep \(D=d+2\) and take the disjoint union of the products.
For \(\Lc\) assign to each old node the set \(B\) of visible
colours in its original positive palette. For \(\Ld\) use one
fixed nonempty dummy value for \(B\) everywhere, ignoring colours
in comparisons of these values.

At every history of length \(D\) choose a fixed agent different
from its last letter, the same choice in the two products.
Erase that agent's row there at every point. These rows have
no incoming edge of that agent from a different layer, and
all of its rows at the history are erased together. Call the
surviving edges old edges. A nonempty assigned value \(B\)
will be connected to a common set of new points, described next.
For the empty value leave the erased row empty. This can only
arise in \(\Kf\).

For each nonempty occurring \(B\), make a central set \(H_B\)
with a point of each colour in \(B\), or one arbitrary point for
a dummy value. For each old target \(y\) of a surviving edge with
assigned set contained in \(B\), choose one agent \(i_y\) for
which \(y\) retains a loop. Introduce a connector \(w_{B,y}\)
and choose \(j_y\ne i_y\). Write
\[
       H_{B,j}=H_B\cup\{w_{B,y}:j_y=j\}.
\]
Give every central point the \(j\)-row \(H_{B,j}\) for each \(j\).
Give the connector the same rows except at \(i_y\), where it takes
the surviving \(i_y\)-row of \(y\). Give it any colour in \(B\)
in the palette case. Replace an erased \(j\)-row of nonempty
value \(B\) by \(H_{B,j}\).

All nonempty rows are equal along their edges. In particular a
connector belongs to \(H_{B,j_y}\) and has exactly that \(j_y\)-row.
Seriality is preserved when required. For \(\Lc\) all old nodes
retain their original palettes. Indeed along old edges sets
decrease and the target colour belongs to the source set. The same
holds for the new edges, assigning value \(B\) to central points
and connectors. For the exit to the old row of \(y\) use the loop
there. Conversely every lost path can be replaced at its first
erased step by a step to a central point of the desired colour.
The two root balls are unchanged, so Lemma~\ref{lem:ball} applies.

A central point of \(H_B\) reaches every old target with assigned
set contained in \(B\), by the connectors. It reaches every other
central point and connector for \(B\) as well. In particular, if
an old point of value \(B\) reaches \(H_B\), its positive reachable
set equals that of a central point there. For any path starting
with an old edge its first target can already be reached from
\(H_B\). For a path starting with a new edge the first target
belongs to \(H_{B,j}\). The reverse inclusion holds by transitivity
of positive reachability and mutual reachability of the central
points.

For \(\Kd\) in \(\Ld\) every point reaches the single central set.
One can extend any history to length \(D\) using seriality, then
take the replaced row. Every \(C^*\)-test is therefore constant.
Original agreement at rank \(r_0\) implies agreement at that rank
in the joined model. Compare points with equal histories and
original types agreeing to the remaining rank. An old move matches
using the same history change and the matching base move. A replaced
row is the same at both points and disjoint from all old rows,
so it can be matched identically. This proves the \(r_0\) bound.

\step{When the central set need not be reachable}
For the other directed cases put \(K=D+2\).
From two old points of equal history with original types agreeing
to rank \(k+K\), a positive path can be answered in either
direction with identical endpoints or with old points of equal
history and original rank-\(k\) agreement. Individual steps and
group steps cost only one as in the preceding paragraph, since
equal rank-zero data give equal assigned sets.

To prove the path assertion contract consecutive repetitions of
an agent by transitivity. If a new edge occurs in the first \(K\)
moves, match to the identical new target and copy the rest. A
path of length at most \(K\) using old edges can also be matched
directly. Otherwise write \(x_0,\ldots,x_K\) for the first old
points and match these steps in the underlying original models.

On the answering side use those underlying moves but change the
histories. Extend the current history by the corresponding letter
at each step. If the first letter repeats the last history letter,
hold the history fixed once. Thereafter no consecutive letters
repeat. The last layer is reached at some \(t\leq D+1<K\),
possibly at \(t=0\). Until then the chosen product steps are
unchanged. At this last layer the assigned set \(B\) equals
that of \(x_t\) by the matching. It is nonempty since \(x_t\)
has a further old step. Take the replaced row into \(H_B\).
The old target \(x_K\) has assigned set contained in \(B\),
by monotonicity along the original path. From \(H_B\) follow its
connector to \(x_K\) itself and copy the rest of the path.
In particular there is no cost for the number of possible
decreases in palette along a path.

Induction on extended formulas gives agreement up to depth \(r\)
from original rank \(Kr\), since a common knowledge step now
costs at most \(K\). With \(D=d+2\) this proves the remaining claim.
\end{proof}

\subsection{The cost of removing unrestricted common knowledge}

\begin{prop}[Linear cost at extended depth two]\label{prop:linearC}
In each entry of Theorem~\ref{th:restore} with bound \((d+4)r\),
for every \(d\geq3\) a depth-\(d\) input has minimum base
interpolant depth \(d\) but admits an extended interpolant of
depth two and surface depth one.
\end{prop}
\begin{proof}
Put \(m=d-1\). Use visible minterms coding \(1,\ldots,m\), calling
odd ranks \(a\)-ranks and even ranks \(b\)-ranks. For \(\Lc\) allow
also a sink colour \(S\). Define a local condition \(\rho\) by the
following finite list of propositional tests and boxes.
\begin{itemize}
\item Every point has an allowed colour. At an active point of
      rank \(k\), every active \(i\)-successor has an \(i\)-rank
      at least \(k\) for \(i=a,b\). Other agents have no active
      successors.
\item In the sink version require \(S\to C S\) as well.
      In the version without sinks all points must be active.
\end{itemize}
For definiteness the boxes at active points require an allowed
target colour as well. The extended property is
\(\rho\land C^*\rho\). In the base language check \(\rho\)
after every word of length at most \(m\), including the empty
word. In the sink version also check \(S\to C S\) after every
word of length \(m+1\). Write \(\theta\) for this conjunction.

We have \(\theta\equiv\rho\land C^*\rho\).
For a shortest path to a violation there are no consecutive
repetitions of an agent. If a sink occurs earlier, its own
condition precludes the violation. Along an active initial path
the first target has rank at least one, and each subsequent
change of agent strictly increases the rank. Thus after \(m\)
active steps any further target must be a sink, whose condition
is checked at step \(m+1\). This proves the equivalence.
The base depth is at most \(m+1\).

To see sharpness take \(0,\ldots,m\) with rank one at zero
and rank \(j\) at point \(j>0\). The step from \(j-1\) to \(j\)
uses \(a\) for odd \(j\) and \(b\) for even \(j\). Give the
source and target the singleton row \(\{j\}\) for that agent.
In the bad copy add one more step by the next agent to a new
point also of rank \(m\), giving it the corresponding loop.
This step violates the tag requirement. Use empty rows elsewhere
in the sink-free \(\Kf\) case. In the sink version send every
unspecified row to a single sink, which has only its loops.
All these rows satisfy~\eqref{eq:rows} and the sink version is
serial. In both copies the palettes at corresponding old points
coincide when required. For each rank \(r\) the points of index
\(j\) agree when \(j+r\leq m\), by induction, including every
group intersection. The roots thus agree at rank \(m\) but
disagree on \(\theta\). Forgetting \(p\) from \(p\land\theta\)
gives exactly the indicated property.
\end{proof}

\section{When the input already has fixed points}\label{sec:transfer}

Theorem~\ref{th:fixed} enlarges the output language for an ordinary
input. We now allow fixed points on the input side too. This requires
a separate argument. All fixed point variables below are bound.
Propositional letters, including those to be forgotten, remain free.

\begin{defn}[Fixed point languages]\label{def:mucalc}
Write \(\mu\Ld\) for the modal \(\mu\)-calculus on the group modalities.
The binders \(\mu Z.\theta\) and \(\nu Z.\theta\) take the least and greatest
fixed points on sets of worlds of the operator given by \(\theta\),
which is positive in \(Z\). In the greatest fixed point fragment
\(\nu^+\Ld\) we use only literals, constants, conjunction, disjunction,
boxes, diamonds, positive variables and greatest fixed points.
In particular arbitrary negation of a greatest fixed point need not
stay in this fragment.
\end{defn}

For any formula \(\theta\) of the full calculus, unrestricted common
knowledge is expressed by
\[
             C^*\theta=\nu Z.\bigwedge_{i\in A} K_i(\theta\land Z),
             \qquad Z\text{ fresh}.
\]
This is the positive-length convention. In Theorem~\ref{th:fixed},
the simultaneous block is greatest over the original primitives.
In \(\Lc\) a dual common knowledge test can introduce a least fixed
point when these primitives are expanded.

\begin{mainthm}[Closure under bisimulation projection]\label{th:mu}
For each of \(\Kf,\Kd,\Sf\), projection off any finite set of
propositional letters is definable within each of
\(\nu^+\Ld\) and \(\mu\Ld\), for every family containing the singletons.
In particular both have uniform interpolants. The result for the full
calculus holds even when individual modalities may be omitted.
\end{mainthm}

\subsection{An explicit construction using only greatest fixed points}

\begin{proof}[Proof for \(\nu^+\Ld\)]
Replace the input by an output expression \(\theta\) and a finite
list of equations \(Z_i=\theta_i\) with positive, fixed-point-free
right sides. Introduce a variable for each binder, using distinct
bound names. All equations can be read simultaneously at their
greatest solution, by the two-block argument following
Theorem~\ref{th:fixed}. Equivalently, one can assign arbitrary sets
to the \(Z_i\) provided
\[
                    Z_i\to\theta_i
\]
holds at every world and \(\theta\) holds at the root. Indeed, the
greatest tuple contains every such tuple and \(\theta\) is positive
in the variables.

Make tables for the subformulas of \(\theta,\theta_i\), the letters
and the variables, treating the latter as additional hidden atoms.
Impose all the displayed implications in each table. Expand
diamonds by duality for the table tests. Use~\eqref{eq:compat}
and~\eqref{eq:approx} with \(\mathsf{Loc}_t=\beta_t^Q\), with no common knowledge
predicates. Take the simultaneous greatest fixed point and select
tables asserting \(\theta\). Both the box and diamond conditions
in the recursion are positive in the new variables. The colour tests
use only visible literals. Thus this definition belongs to
\(\nu^+\Ld\).

For necessity use the actual greatest solution on a witnessing model
and project its tables, as in Theorem~\ref{th:post}.
For sufficiency the pseudo-model of pairs in that proof satisfies
the displayed implications everywhere and \(\theta\) at its root.
Its saturated path tree preserves these ordinary modal assertions
by the last-point map. Hence the valuation of the \(Z_i\) there is
postfixed and the original input holds at the root. The visible
projection is a bounded morphism. The same proof works with one agent
since the part of Theorem~\ref{th:post} requiring a second agent was
only used for common knowledge tests.
\end{proof}

\subsection{Interpreting the full calculus on labelled trees}

The argument for arbitrary alternation uses two results on ordinary
transition systems. The first is the tree form of the Janin--Walukiewicz
theorem \cite{JW}, explicitly stated in \cite[Theorem 2.5]{BW}.
A monadic second-order property of rooted edge-labelled trees that
is invariant under rooted bisimulation on those trees is definable
there in the modal \(\mu\)-calculus. The second is definability of
bisimulation quantification in the ordinary modal \(\mu\)-calculus
\cite{DH}. For the finite multimodal form one can use
\cite[Proposition 5.4]{MSV} with the functor
\(X\mapsto\prod_{G\in\F}\mathcal P(X)\).
It preserves finite sets and weak pullbacks. The relation lifting
is the usual back-and-forth lifting in each coordinate. It preserves
diagonals and composes by matching through the intermediate sets.
The cover operation for this lifting is a conjunction of the
ordinary covers
\(\bx G\bigvee\Gamma_G\land\bigwedge_{\gamma\in\Gamma_G}\di G\gamma\).
Conversely, using inessential coordinates with covers allowing
either emptiness or arbitrary successors, these covers express
the ordinary boxes and diamonds by finite Boolean combinations.
Thus the quantifier eliminates a letter by allowing a bisimilar
model off that letter, with no frame restrictions.

The issue is that an unrestricted witness need not have the frame
properties under consideration. It may also interpret group relations
independently. The following construction repairs both problems.

\begin{lemma}[Saturating a labelled tree]\label{lem:muTree}
For a pointed transition system \(D\) with arbitrary, independent
relations indexed by \(\F\), let \(S(D)\) be its edge-labelled path tree
with saturation as in Section~\ref{sec:tree}, retaining the valuations
of the last states. Use the directed saturation for both directed
classes. Then the following hold.
\begin{enumerate}
\item Bisimilarity of \(D,D'\) over any alphabet implies bisimilarity
of \(S(D),S(D')\) over that alphabet.
\item If \(D\) comes from a genuine model, \(S(D)\) and \(D\)
are bisimilar on the named groups.
\item For every \(\mu\Ld\) formula \(\eta\) there is an ordinary
multimodal \(\mu\)-calculus formula \(\eta^\circ\) over the same
letters such that \(D\Sat\eta^\circ\) iff \(S(D)\Sat\eta\) at the root.
\end{enumerate}
\end{lemma}
\begin{proof}
Pair paths with identical edge labels and bisimulation-related states
at each corresponding position. To match a saturated \(G\)-step,
first shorten both paths to corresponding prefixes, using the common
ancestor on the moving side. Then follow the new downward suffix,
matching each raw edge by the given bisimulation. Every edge traversed
contains \(G\). If the two arms on the answering side retrace edges,
cancellation only shortens this walk. In the directed cases the two
target histories have identical final labels, so the incoming-label
condition is preserved too. The reverse direction is the same. This
proves item 1. Item 2 is Lemma~\ref{lem:tree}.

For item 3 start on a raw rooted tree with one label on each edge.
The saturated \(G\)-relation is MSO-definable by undirected
connectedness using just edges with labels containing \(G\), and
the extra target test in the directed cases. Connectedness is tested
by membership in every closed set containing the source.
Translate \(\eta\) into MSO using these relations. For instance,
membership in a greatest fixed point is existence of a postfixed
set containing the point, and membership in a least fixed point is
membership in every prefixed set. The resulting root property is
bisimulation-invariant on trees by item 1, since a rooted tree is
its own path tree. The cited tree theorem supplies \(\eta^\circ\).
Finite vertex colours in that theorem may encode valuations of
the finitely many relevant letters by minterms. Apply the result
to the path tree of \(D\). Ordinary bisimulation invariance of
\(\eta^\circ\) transfers it back to \(D\), including when different
labels in \(D\) relate the same pair of points.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:mu} for the full calculus]
Translate the input \(\eta\) to \(\eta^\circ\). In the unrestricted
calculus eliminate the hidden letters by bisimulation quantification
and call the result \(\xi\). Successive eliminations give joint
projection. In one direction compose the witnessing bisimulations.
In the other, valuations of the letters still to be eliminated can
be copied on a common refinement, taking pairs of related points
and matching raw edges in both coordinates. This also handles any
fresh letters outside the finite signature.

Take a genuine visible model \(N\). If it admits a genuine witness
for \(\eta\), item 2 of Lemma~\ref{lem:muTree} makes that witness
a raw model of \(\eta^\circ\), whence \(N\Sat\xi\).
Conversely if \(N\Sat\xi\), choose a raw witness \(D\) with
\(D\Sat\eta^\circ\) bisimilar to \(N\) off the forgotten letters.
By the lemma, \(S(D)\Sat\eta\) and \(S(D)\) is visibly bisimilar
to \(S(N)\), hence to \(N\). The individual relations of \(S(D)\)
have the prescribed frame laws except possibly for seriality in
\(\Kd\). Each named singleton is serial throughout the reachable
raw part of \(D\), by bisimulation with \(N\), so direct children
supply this seriality. For an unnamed singleton repair a missing
row by a fresh private point as in Theorem~\ref{th:omit}. This creates
no named edge from an old point, so all formulas of the named
calculus retain their truth there. We have obtained a genuine
witness. Thus \(\xi\) defines precisely the required projection.
\end{proof}

\begin{cor}[Other transitive classes]\label{cor:otherframes}
The projection assertion for the full calculus also holds when the
individual relations are merely transitive, transitive and serial,
or reflexive and transitive, with the singletons named.
\end{cor}
\begin{proof}
Use positive downward paths of edges carrying \(i\) for agent \(i\),
adding identity in the reflexive case. A group step is then a
downward path with every edge containing the group, or the allowed
identity. This is MSO-definable and preserved by matching histories.
The last-point map preserves all such steps by transitivity,
and direct children give the back property. Singleton seriality,
when required, follows as above. These are precisely the properties
of saturation used in the proof for the full calculus.
\end{proof}

The unrestricted result allows alternating least and greatest fixed
points in the output. It does not assert preservation of the alternation
depth. The explicit table construction for the original inputs is
what allows us to obtain quantitative bounds below.

\begin{cor}[Invariant monadic logic on the frame classes]\label{cor:mso}
With all singletons named, on each of the six frame classes
\(\Kf,\Kd,\Sf,\mathsf{K4},\mathsf{KD4},\mathsf{S4}\), a pointed MSO
property in the signature of the group relations and a finite
alphabet is definable in \(\mu\Ld\) if and only if it is invariant
under group bisimulation between models in that class.
\end{cor}
\begin{proof}
One direction is ordinary bisimulation invariance. For the other,
let \(\alpha\) be the invariant property. On raw rooted trees
translate \(\alpha\) by the MSO definitions of the saturated relations
from Lemma~\ref{lem:muTree} or Corollary~\ref{cor:otherframes}.
In the two serial cases conjoin the requirement that every node have
a raw outgoing edge of each singleton label. The requirement is
itself invariant on rooted trees, since every node is reachable.
When it holds the saturation is in the chosen class. In the other
cases this holds unconditionally. The translation is therefore
invariant on all raw trees by the matching of histories and the
hypothesis on \(\alpha\). Apply the tree theorem to obtain a formula
of the ordinary modal \(\mu\)-calculus. On a genuine model its path
tree meets any required seriality condition and the saturation is
bisimilar to the model. The hypothesis on \(\alpha\) transfers the
answer from the saturation, and invariance of the resulting modal
formula transfers it from the raw tree. This proves equivalence
on the chosen class.
\end{proof}

This assertion concerns invariance on the entire class, with infinite
models included. It gives no corresponding inference from invariance
only on the finite members.

\section{Verifying a proposed interpolant}\label{sec:verification}

The lower bound of Theorem~\ref{th:hard} is exact for verification.
The key is a distinction between the two directions of a directed
path. To refute the existence of a lift, a well-founded derivation
of failure suffices. To refute uniform interpolation by a proposed
formula, we need failure at a \emph{finite} stage. On a regular tree
it will suffice to require well-foundedness also in the other direction.

We use the standard equivalence of monadic second-order logic
(\(\ms\)) on the full binary tree and nondeterministic parity tree
automata, effective closure under Boolean operations and projection,
and the regular basis theorem \cite{Rabin,Thomas}. Every nonempty
regular tree language contains a regular tree, meaning one generated
by a finite graph with two ordered successors at each vertex.

\subsection{Coding the visible structures}

The nodes of the binary tree are finite bit strings. In a labelling
use a set of active nodes containing the root. Give each active
nonroot node a unique active parent by the convention that the possible
children of \(x\) are the active nodes of the form \(x01^j\), \(j\geq0\).
Require every active nonroot node to have such a parent. The decomposition
is unique at the last zero, and this condition is MSO-definable by
reachability along right-child edges. The input labels also specify a
group on each active nonroot node for its incoming edge, and a
\(Q\)-colour at every active node.

Interpret the active tree by saturation as in Section~\ref{sec:tree}.
All interpreted relations are MSO-definable. For each agent, undirected
connectedness by edges carrying that agent is reachability, and in the
directed case the target must also have the agent in its incoming
label. Intersect the individual relations for groups. In \(\Kd\)
include a test for singleton seriality in the validity condition.
Common knowledge uses positive reachability along the union of the
singleton relations. Reflexive reachability for an MSO-definable
edge relation is definable by membership in every successor-closed
set containing the source. Positive reachability starts with one edge.
Thus \(\mathsf{Loc}_t\) and its negation are ordinary MSO tests on coded points.

Every valid labelling yields a genuine model. Every finite pointed
model is represented up to the truth of all visible formulas, by
encoding its full path tree and applying Lemma~\ref{lem:tree}. This
suffices for the range of finite rejection stages by
Corollary~\ref{cor:finite}.

\subsection{Keeping and rejecting tables}

On a valid input \(a\), a position is a pair \((x,t)\) of an active
node and a table. Its lifetime \(\lambda(x,t)\) is the least \(k\)
for which \(V_t^k\) fails at \(x\), or \(\infty\). Write
\[
  U(t,G)=\{u\mid t\to_G u\},\qquad
  U(t,G,\theta)=\{u\in U(t,G)\mid u(\theta)=0\}.
\]
The following game reads~\eqref{eq:approx} one round at a time.
The defender chooses an initial \(t\) with \(t(\overline\varphi)=1\)
at the root. At \((x,t)\), failure of \(\mathsf{Loc}_t\) ends play immediately.
Otherwise the challenger may make either of two requests.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item \label{it:diamond} Give \(G\) and a successor \(y\in R_G(x)\).
 The defender must choose a table \(u\in U(t,G)\) at \(y\).
 \item \label{it:box} Give a box \(\bx G\theta\) false in \(t\).
 The defender must choose a \(y\in R_G(x)\) and a table
 \(u\in U(t,G,\theta)\) there.
\end{enumerate}
An unanswered request loses one round after the current position.
A reply continues at \((y,u)\). No request means that the defender
survives forever. Thus \(V_t^k\) means that the defender can pass the
current local test and survive \(k\) rounds, passing the local tests
at the resulting positions. This follows by induction on \(k\).

\subsection{Two directions of well-foundedness}\label{sec:twosided}

\begin{lemma}\label{lem:clique}
Let the vertices of a graph be an MSO-definable subset of finitely
many copies of the nodes of a fixed regular labelled binary tree.
Let adjacency be MSO-definable. If the graph has arbitrarily large
finite cliques, then it has an infinite clique.
\end{lemma}
\begin{proof}
Use a nondeterministic parity tree automaton recognizing adjacency
with the two vertices marked, including the copy indices. We describe
finite information at a cone, the subtree at an address \(x\).
Record the following data independent of the chosen clique.
\begin{enumerate}
\item Record the state of a finite generator at \(x\). If needed,
include unary vertex membership bits in the regular labelling.
This preserves regularity, since the correct annotation is unique
and MSO-definable over a fixed regular tree.
\item Record the set of possible automaton states at \(x\) in partial
runs from the root with no marks outside the cone, imposing acceptance
on every branch avoiding \(x\). No transition at \(x\) has yet been
taken.
\end{enumerate}
Two cones with the same data have isomorphic induced graphs via
replacement of the address prefix. Indeed the generator identifies
the labelled subtrees, and for a pair inside the cone the second
datum says precisely which initial states of a run there may be used.

For a vertex inside a cone, its colour relative to that cone is the
pair of sets of automaton states from which the subtree with just
that vertex marked admits an accepting run, once for each role of
the mark. Vertices of the same colour have the same adjacency to
every fixed vertex outside the cone. This follows by exchanging the
subtree parts of runs. A finite path leading to the cone does not
affect the parity condition.

Fix a finite clique and add to the cone data the set of colours of
its members in the cone. There are a fixed finite number \(m\) of
possible records, independent of the clique. In the finite subtree
spanned by the marked addresses suppress every unmarked unary node.
If no root-to-leaf path has more than \(m\) remaining nodes, the
number of clique members is bounded by the number of copies times
\(2^m\). A larger clique therefore gives nested cones \(C'\subsetneq C\)
of equal record, with a clique member in \(C\setminus C'\).
The latter follows because the upper address was marked or branched.

Replace the selected vertices of \(C'\) by the image of those of
\(C\) under the prefix replacement. They are still a clique, and
the set of their colours at \(C'\) is unchanged. Hence they remain
adjacent to all selected vertices outside \(C'\). The same
replacement can be repeated inside the new copy. At each step a
nonempty layer of selected vertices is retained permanently. Any
two vertices in the union of the retained layers occur together
in some finite clique of the construction. This gives an infinite
clique.
\end{proof}

\begin{cor}\label{cor:height}
For a directed graph as in Lemma~\ref{lem:clique}, lengths of directed
walks are bounded if and only if there is neither an infinite forward
walk nor an infinite backward walk.
\end{cor}
\begin{proof}
Either infinite walk precludes a bound. Conversely, in the absence
of infinite walks the graph is acyclic. Use comparability under
positive reachability as adjacency in Lemma~\ref{lem:clique}.
Unbounded walk length gives an infinite chain. Every infinite linear
order contains an infinite increasing or decreasing sequence, by the
infinite Ramsey theorem applied to pairs in a countable suborder.
Concatenating the corresponding witnessing paths gives the forbidden
walk.
\end{proof}

The regularity hypothesis matters. An arbitrary disjoint union of
finite directed paths of all lengths has neither infinite walk.

\subsection{Certificates of rejection}

Select a set of positions including every eligible initial position
at the root. Give each selected position \((x,t)\) one of the
following reasons for rejection, and include all its dependencies
among the selected positions.
\begin{itemize}
\item The local test \(\mathsf{Loc}_t\) fails. There are no dependencies.
\item For a request of kind~\ref{it:diamond} select a group \(G\)
and a nonempty collection of successors \(y\in R_G(x)\).
Depend on \((y,u)\) for all these \(y\) and all \(u\in U(t,G)\).
\item For a request of kind~\ref{it:box} select a false box
\(\bx G\theta\). Depend on \((y,u)\) for every \(y\in R_G(x)\)
and every \(u\in U(t,G,\theta)\).
\end{itemize}

Use unary predicates for the selection and reasons, indexed by table.
For the second reason use one target set \(Z_{t,G}\), taking \emph{all}
targets in \(R_G(x)\cap Z_{t,G}\). This suffices even for transfinite
rejections. For each distinct nonempty row choose a target minimizing
the largest rejection stage of the tables in \(U(t,G)\) there,
taking zero for an empty list and an extra greatest value for a table
never rejected. Include all minimizers in \(Z_{t,G}\). The row property
\eqref{eq:rows} prevents interference. When this reason witnesses a
first rejection, all selected dependencies then have strictly smaller
stage. Thus all choices can be recorded by finitely many unary sets.

Let \(D_+\) be the valid inputs admitting such a certificate with
no infinite forward dependency walk. Let \(D_\pm\) require a single
certificate forbidding infinite walks in both directions. Both are
regular languages. For example, existence of an infinite forward
walk is expressed by the existence of a nonempty set each of whose
members has a successor in that set, using one set per table.
All local clauses are MSO-definable and the extra labels can be
projected out.

\begin{prop}\label{prop:regular}
For a valid code of \((N,o)\), membership in \(D_+\) is equivalent
to \((N,o)\notin\mathcal E_\varphi\). For any regular language \(R\)
of valid codes,
\begin{equation}\label{eq:hull}
 R\cap D_\pm\ne\zero\quad\Longleftrightarrow\quad
 \text{some code in \(R\) has finite \(\loss\)} .
\end{equation}
In particular the finite-loss codes belong to \(D_\pm\), and on
regular codes membership in \(D_\pm\) is exactly finite loss.
\end{prop}
\begin{proof}
The descending iteration from Theorem~\ref{th:post} stabilizes at
some ordinal, since every strict successor stage deletes a position.
By monotonicity its stable value is the greatest postfixed tuple.
If no such tuple accepts the root, select all deleted positions.
Each has a first loss at zero or at a successor ordinal, hence a
reason with all dependencies lost earlier. The target selection
above preserves this property, so there is no infinite forward walk.
Conversely, induction along a forward well-founded certificate shows
that every selected position is eventually lost. For a modal reason
use the supremum of the stages of its dependencies, then one more
iteration. This proves the assertion for \(D_+\).

If the root has finite loss \(k\), select only positions lost by
stage \(k\) and use first-loss reasons. Every dependency decreases
a natural number bounded by \(k\), giving both directions of
well-foundedness. Conversely, suppose \(R\cap D_\pm\) is nonempty.
Before projecting out the certificate labels the joint language is
regular and nonempty. Take a regular tree in that language, retaining
all labels. By Corollary~\ref{cor:height} the selected graph has a
uniform finite bound on walk lengths. Induction on the maximum
remaining length shows that every selected position of height \(h\)
is lost by round \(h+1\), counting height in edges. This gives the
finite loss in~\eqref{eq:hull}, including the vacuous case of no
eligible initial tables. For a given regular code apply the argument
to its singleton language.
\end{proof}

\subsection{Exact complexity of verification}

\begin{theorem}\label{th:verify}
For a fixed family \(\F\), each of the following verification problems
is in \(\mathsf{2EXPTIME}\). Given \(\varphi,P,Q\) and a formula \(\psi\)
over \(Q\), test whether
\begin{enumerate}[label=\textup{(\alph*)}]
 \item \(\psi\) is a uniform interpolant, or
 \item \(\psi\) defines \(\mathcal E_\varphi\).
\end{enumerate}
Both problems are \(\mathsf{2EXPTIME}\)-complete when \(\F\) contains
a crossing pair. Hardness already holds for depth at most two on
both sides with just one forgotten letter.
\end{theorem}
\begin{proof}
Hardness is Theorem~\ref{th:hard}. For one agent the rank bound and
the explicit description by colour and successor colours suffice.
For instance one can enumerate the full and visible types, project
the realizing ones and compare with the types of \(\psi\), in the
stated time. Suppose \(n\geq2\). Both tasks first require
\(\varphi\Sat\psi\). For (a) the additional condition is that
\(\psi\) imply each \(A_k\), by Theorem~\ref{th:pair}. Write \(R_\psi\)
for the valid codes satisfying \(\psi\) at the root. A failure at a
fixed \(k\) has a finite witness, so the exact test is
\[
           R_\psi\cap D_\pm=\zero .
\]
For (b) the additional test is \(R_\psi\cap D_+=\zero\).
Here we justify use of countable codes, since failure of lifting
itself need not have a finite witness.

Let \((N,x)\) satisfy \(\psi\) but have no accepting postfixed tuple.
Record the first transfinite loss and a witnessing reason for each
deleted position. Starting at \(x\), close a countable set of points
in countably many rounds under the following choices at every included
point. For each lost table using request~\ref{it:diamond} include one
witnessing successor. Preserve also the truth of \(\psi\) and all
\(\mathsf{Loc}_t\) by including a counterexample for each false box among their
subformulas and a whole finite witnessing path for each false common
knowledge test. In \(\Kd\) choose a successor per agent.
The induced submodel is in the same class and preserves the specified
formulas by induction. All recorded losses persist by transfinite
induction on their first stages. For request~\ref{it:box} restricting
the successor set only removes dependencies. Hence the countable
submodel still witnesses failure. Its full path tree admits the
binary coding, preserving \(\psi\) and membership in the projection
by bisimulation.

\step{Size of the tests}
An arbitrary translation from MSO would not give the asserted time
bound. We describe two-way alternating parity tree automata for the
nonemptiness tests. For total input length \(s\), the tables,
compatibility lists, and the expansions of all \(\mathsf{Loc}_t\) together have
size at most \(2^{\mathrm{poly}(s)}\). Use that many bits at each
address for the input labels, selections, reasons and target sets.
We test the joint labelling directly. Projection is unnecessary for
nonemptiness.

Each \(G\)-step between active nodes is recognized by a finite walk
program on the binary tree. Move along active parent and child links,
in either direction, using only links whose group contains \(G\).
A child link is a left edge followed by finitely many right edges
to an active node. For its inverse use the reverse program, with
orientations recorded and checked locally. In the directed cases
test the target's incoming label. Reverse the program including
the tests to obtain the converse relation. This uses precisely the
criterion of Lemma~\ref{lem:tree}. Positive common knowledge paths
use a nonempty concatenation of individual programs. Existence of
a finite walk is checked by guessing it, rejecting a search that
continues forever. Universal conditions are dual, accepting infinite
searches that never finish a walk. This handles validity, modal
formulas in either polarity and the local certificate conditions.
A universal downward traversal starts the required checks everywhere.

For the forward condition, start at every selected position and
universally follow the dependency steps. Each complete step is one
of the finitely many group programs with the indicated tests of
the source and target tags. Forbid infinitely many completed steps,
using an odd priority at completions and a smaller even priority
during navigation. With the convention that the largest recurrent
priority decides acceptance, this permits a search that never
completes its current step. For the backward condition reverse
the dependency programs. The other local tests run as separate
conjuncts. The same modal tests without certificates check for a
model of \(\varphi\land\neg\psi\), using its whole alphabet.

These programs and tests need only polynomial size in the expanded
lists. To keep even the alphabet and transition table within this
bound one may serialize the label bits. Represent a node by a header
with a left chain of a fixed number of bit positions and an additional
right child whose two children are the next headers. A bit test goes
down the chain and back, counting its known offset in the finite
control. Unused subtrees may be ignored. Local checks enforce the
format. This is a polynomial overhead and keeps the number of
priorities polynomial in the same parameters.

Emptiness for two-way alternating parity tree automata is decidable
in singly exponential time in this description
\cite[Theorem 4.2]{BLMV}. One can use the graded version there by
labelling the two children by their directions, checking exactly one
of each and testing parent and child moves with these tags. The
counting bound is constant. Applying this result to the singly
exponential descriptions gives the claimed double exponential time.
\end{proof}

\subsection{When a uniform interpolant must define the projection}\label{sec:forestprojection}

The two tests of Theorem~\ref{th:verify} can have different answers.
On equivalence frames any crossing pair suffices for a difference,
by Section~\ref{sec:analytic}. There is a class of directed signatures
where the answers always agree even though uniform interpolation can
fail.

\begin{defn}[Graph on the agents]\label{def:pairgraph}
Let \(J\) be the simple graph with vertex set \(A\) in which two
distinct agents are adjacent if some named group contains both.
If \(J\) is a forest the only nonsingleton groups are its edges.
This graph is different from the inclusion tree of
Section~\ref{sec:metric}.
\end{defn}

\begin{theorem}[Acyclic graph on the agents]\label{th:forestprojection}
In \(\Kf\) and \(\Kd\), for either base language, if \(J\) is a
forest, every uniform interpolant defines the semantic projection
on all models. In fact, if an ordinary visible formula \(\psi\)
implies \(\mathcal E_\varphi\) on finite models, it does so on
all models.
\end{theorem}

For example, consider the three singletons together with \(ab,ac\).
In all three frame classes some inputs have no interpolant. For
inputs that do have one, the extra requirement of defining the
projection can fail in \(\Sf\) but never in the two directed classes.
Adding \(abc\) permits failure in all three. We first prove the
combinatorial fact behind this change.

\begin{lemma}[Finite records for directed rows]\label{lem:rowrecord}
Let a rooted tree with edge labels in \(\F\) have finitely many
isomorphism types of coloured downward subtrees, with the incoming
label recorded at each vertex, using a finite set of colours. Allow infinite branching. Suppose
that the segment counts \(c\) of all root paths are bounded and
\(J\) is a forest. Then its directed saturation has a bisimulation
of finite index preserving the colours.
\end{lemma}
\begin{proof}
Write \(I(x)\) for the incoming label, empty at the root, and
\(s(x)\) for the downward subtree type. For \(i\in I(x)\) let
\(t_i(x)\) be the ancestor immediately before the maximal suffix
of \(i\)-carrying edges ending at \(x\). This ancestor is the top
of the \(i\)-component. In particular \(i\notin I(t_i(x))\).
A directed \(i\)-step can reach exactly the endpoints of
\emph{nonempty} downward \(i\)-paths from this top.

At a node \(z\), remove \(I(z)\) from \(J\). For each remaining
connected component \(D\) form a record
\[
  \mathcal R(z,D)=\left(s(z),D,\,
      (\mathcal R_j(z))_{j\in\partial D},
      \text{relative order of the tops for }j\in\partial D\right),
\]
where \(\partial D\) consists of the members of \(I(z)\) adjacent
to \(D\). The order is by depth, retaining ties. Here
\(\mathcal R_j(z)\), for \(j\in I(z)\), is the record
\(\mathcal R(t_j(z),D')\) for the component \(D'\) containing \(j\)
at that top. This recursion is well founded since the top is a
strict ancestor. At \(x\) store \(s(x)\), the records
\(\mathcal R_i(x)\) for \(i\in I(x)\) and the relative order of
their tops. Call this the description of \(x\).

\step{Bound on nesting}
A nested sequence of records follows disjoint consecutive pieces of
a path towards the root. Read these pieces from bottom to top. The first goes from \(x\) back to
\(t_i(x)\), and a next one goes from that top \(z\) to \(t_j(z)\)
for \(j\in\partial D\). Each piece has a carrier, the agent used
to find the top. Partition the root path into \(c\) segments, each
with some common agent \(a\). Within such a segment there can be
at most two consecutive whole pieces. Indeed if pieces for \(i\)
and then \(j\) lie wholly in it, \(a\in I(z)\), while
\(i\notin I(z)\). Thus \(i\ne a\) and \(i\) is adjacent to \(a\).
If \(j\ne a\), it too is adjacent to \(a\), since \(j\in I(z)\).
The path from \(i\) through \(D\) to \(j\) avoids \(a\), contradicting
acyclicity. Hence \(j=a\), and its piece continues to or beyond
the top of the segment. On a nonempty path at most \(c-1\) further pieces can straddle
segment boundaries. Thus the nesting is bounded by \(3c\).
There are only finitely many descriptions.

\step{Matching the moves}
Equal descriptions allow any direct child to be matched with the
same incoming label and subtree type. They give equal descriptions
there as well. In fact on an edge from \(z\) labelled \(H\), each
agent in \(H\cap I(z)\) retains its record and top. All agents of
\(H\setminus I(z)\) lie in one component \(D\) of \(J-I(z)\),
since \(H\) is a clique. They take the record \(\mathcal R(z,D)\)
and the new top \(z\). This determines the relative order too.

For a saturated \(G\)-step from \(x\), if \(G\not\subseteq I(x)\)
the top of the \(G\)-component is \(x\) itself and direct downward
matching suffices. Otherwise choose \(i\in G\) with deepest top.
Then \(z=t_i(x)\) is the top for \(G\), since the common suffix
is the shortest of the individual suffixes. The matching point
makes the same choice. The two records \(\mathcal R_i(x)\) agree.
They contain the type \(s(z)\), so match the first edge \(H\)
of the nonempty downward path from \(z\) to the target. Here
\(H\supseteq G\), so \(i\in H\setminus I(z)\). All other fresh
agents of \(H\) lie in the same \(D\) as \(i\), and every inherited
agent of \(H\) lies in \(\partial D\). Thus the stored record alone
supplies the entire description at this child, including the relative
order. Continue by direct child matching. This proves both directions
of bisimulation. The nonempty first edge is essential.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:forestprojection}]
Suppose that \(\psi\) implies the projection on finite models but
fails to do so on some model. For one agent the assertion follows
from the ordinary finite model property and the explicit projection.
Otherwise the countermodel argument of Theorem~\ref{th:verify}
makes \(R_\psi\cap D_+\) nonempty. Use the regular basis theorem
to choose a regular code. Record also at each active node the
ambient visible palette. These annotations are MSO-definable, so
the joint code can be chosen regular. In the corresponding active
tree only finitely many downward subtree types occur, since the
binary generator state at an active node determines the subtree
of its descendants.

Stop each branch on first reaching segment count
\(e=\max\{2,\md(\varphi)+2,\md(\psi)+1\}\).
The retained tree still has finitely many downward types. Indeed
one can count the segments greedily, remembering the current
intersection and starting a new segment just when it would become
empty. Taking the longest possible initial segment is optimal
since deleting a prefix cannot increase the count of the remainder.
The resulting finite memory can be included in the generator.

Saturate the retained tree. At a terminal \(z\), \(I(z)\ne A\)
since its last edge increased the count to at least two.
Attach a private set of new points, one per colour in the recorded
palette of \(z\). The palette is nonempty since \(z\) has a loop.
Give \(z\) precisely this set as its row for each agent outside
\(I(z)\), and each new point the same set as its row for every
agent. The replaced rows at the terminal were empty and had no
incoming edges of the respective agents. This preserves the frame
laws. In the serial case each nonterminal still has a successor
for each agent. If an old step to a removed descendant was lost,
the first terminal on the way to it is itself a target for that
agent by the path criterion.

All retained points keep their palettes. A path entering a removed
subtree can instead visit its terminal and choose its final colour
there. Conversely every new choice was already reachable from that
terminal. Edges between retained points are unchanged. Each step
from the root increases the segment count by at most one, so the
root still satisfies \(\psi\), and the ball of radius
\(\md(\varphi)+1\) with its ambient palettes is unchanged.
Lemma~\ref{lem:ball} therefore still excludes the projection.

By Lemma~\ref{lem:rowrecord} there are only finitely many
bisimulation classes needed on the retained tree, including
the terminal flag and recorded palette in the colours. This
remains true after the attachments, by matching the new points
by palette and colour. All the \(V_t^k\) are constant on these
classes. The descending iteration thus stabilizes after finitely
many steps. Yet \(\psi\) implies each \(A_k\) on finite models
by hypothesis, hence on all models by Corollary~\ref{cor:finite}.
The root survives every step, giving a postfixed tuple and a
contradiction. For a uniform interpolant the finite-model hypothesis holds by
Theorem~\ref{th:fixed}, and the converse implication holds on all
models by bisimulation invariance.
\end{proof}

\section{How far must one look for an interpolant?}\label{sec:cost}

Write \(\exp_0(s)=s\) and \(\exp_{j+1}(s)=2^{\exp_j(s)}\). Verification
of each \(U_r\) does not by itself give a stopping rule. We now bound
the search by studying a distance in the game of
Section~\ref{sec:verification}.

\begin{theorem}\label{th:elementary}
Fix the family and the frame class. In both languages, for input
length \(s\) including the specified alphabets, existence of a
uniform interpolant is decidable in time \(\exp_2(\mathrm{poly}(s))\).
If one exists, there is one of depth at most
\(\exp_3(\mathrm{poly}(s))\). An interpolant of least depth is
computable.
\end{theorem}

The key question is how long a visible model can pass the successive
tests and still fail at a finite stage. We measure the distance to
failure by a two-way walk. Appendix~\ref{sec:walks} turns this into a
one-way problem on branches, changing a sum into a maximum.
The game below tests boundedness by selecting one predecessor
per active state. Thus a single infinite trace can certify progress.
A second, qualitative proof of decidability is given in
Appendix~\ref{sec:qualitative}.

\subsection{The distance to a failed defence}\label{sec:distance}

Return to the positions and requests of Section~\ref{sec:verification}.

Represent the defender's choices by a tuple \(Y\) of monadic sets.
Use a finite tag at the root for the initial table. For the first
request mark possible targets \(y\) by a separate set for each
\(t,G,u\), and for the second by a set for each \(t,G,\theta,u\).
Only legal marked replies count. If several are marked, allow the
challenger to select any of them. A missing reply loses. Crucially,
such markings do not have to record the source node \(x\).

\begin{lemma}\label{lem:survive}
For any finite horizon \(b\) a single such marking can retain every
position for which \(V_t^k\) holds, for any \(k\leq b\), starting
there. The initial table can be chosen to realize the same assertion
for the root formulas \(A_k\).
\end{lemma}
\begin{proof}
Maximize \(\min\{b+1,\lambda(y,u)\}\) over the possible replies,
marking all maximizers whenever there is a reply. This handles the
first request at each fixed \(y\) independently of the source.
For the second request do this separately on each distinct nonempty
\(G\)-row. Rows are equal or disjoint by~\eqref{eq:rows}, so taking
the union of these markings introduces no suboptimal replies
in any row. If \(k>0\) and \(V_t^k\) holds, each legal request has a
reply with \(V_u^{k-1}\), and every maximizer has this property.
Induct on \(k\). At the root choose one maximizing eligible table
by the same truncated lifetime rule if any exist.
\end{proof}

After fixing \(Y\) draw an edge from each position to every legal
marked reply. A terminal failure is either failure of \(\mathsf{Loc}_t\) or an
unanswered legal request. Let \(d(a,Y)\) be the number of vertices on
a shortest path from the initial position to a terminal failure, with
value \(\infty\) in the absence of such a path and zero for an
invalid initial choice.

\begin{prop}\label{prop:cost}
On a valid input with root \(o\),
\[
 \loss(N,o)\ \leq\ \sup_Y d(a,Y)\ \leq\ \loss(N,o)+1 .
\]
The finite loss values over all models are bounded if and only if
\(d\) is bounded on all pairs \((a,Y)\) with \(a\in D_\pm\), counting
an infinite value there as unbounded.
\end{prop}
\begin{proof}
A failure costs the number of edges traversed, with one additional
round for an unanswered request. If \(A_k\) fails, every valid initial
choice and marking has a witness with at most \(k+1\) vertices. If
\(A_k\) holds, Lemma~\ref{lem:survive} gives a marking with no failure
by round \(k\), so any witness has at least \(k+1\) vertices.
This proves the inequalities, also in the infinite case.

For any \(k\), \(R_{A_k}\) is regular. Proposition~\ref{prop:regular}
with \(R=R_{A_k}\) shows that \(D_\pm\subseteq R_{\neg A_k}\) precisely
when all finite loss values on codes are at most \(k\). Finally any
finite loss stage witnessed anywhere occurs on a finite model by
Corollary~\ref{cor:finite}, using \(\neg A_0\) or
\(A_{k-1}\land\neg A_k\), and hence on a valid code.
\end{proof}

All inputs below retain the rejection certificate for \(D_\pm\)
and the defender's markings as separate labels. Supply also bits
saying at which positions terminal failure holds. They are checked
by the modal programs of Theorem~\ref{th:verify}, since the absence
of a marked reply to a legal request is a modal test with unary
tags. Restrict to a valid initial choice. If there are no eligible
tables, \(\bot\) is already a solution.

There is a finite device walking up, down or staying at a node of
the binary tree, with transitions of cost zero or one, whose least
cost of a finite successful walk is \(d(a,Y)\). Its states record
the table, the chosen request and a stage of the regular walk program
for the relevant group. It guesses a legal marked reply, verifies the
source and target conditions, and charges one for a completed reply.
It can stop successfully by paying one at a terminal failure. A walk
that never terminates does not contribute. The initial local tag can
be read by a free step. All intermediate moves in a group program
are free. If needed, failed local tests can lead to dead states.
This description uses \(q\leq\exp_1(\mathrm{poly}(s))\) states.
The device uses a fixed initial state at the binary root.

\subsection{A game for the cost of a path}\label{sec:tracegame}

The following game adapts the optimal-run idea in Bojańczyk's
limitedness game for words \cite[Proposition 2]{Boj}. Here the
input is an infinite tree on a regular domain. We let the opposing
player choose a direction, retain only one predecessor for each
retained state and combine the trace objective with domain parity.
The proof below gives explicit bounds for this version.

We isolate the step that controls the complexity. The input is a full
binary tree with labels in a finite alphabet. Its allowed domain
\(R\) is recognized by a nondeterministic parity tree automaton
\(\mathcal R\) with \(N\) states and \(p\) priorities. A second
machine \(\mathcal P\) reads a branch, one node label and one chosen
direction at a time. It has \(l\) states, an initial set \(I\), a final
set \(F\), and transitions with weight zero or one. Write \(h(T)\)
for the minimum weight of a finite path of \(\mathcal P\) from \(I\)
to \(F\) on any branch prefix of \(T\), with empty minimum
\(\infty\). The empty prefix is allowed.

\begin{lemma}[Selecting predecessors]\label{lem:select}
There is a finite game won by Eve precisely when
\(\{h(T)\mid T\in R\}\) has no finite upper bound, counting
\(\infty\) as unbounded. For explicit machines of combined description
length \(L\), the game can be constructed and solved in time
\[
                       (L+2)^{\mathrm{poly}(l+p)} .
\]
If the values are bounded, all of them are at most \(lJ\), where \(J\)
is the number of possible round-start configurations under a
finite-memory winning strategy for Adam, including its memory.
One may take \(J\leq N\,2^{\mathrm{poly}(l+p)}\).
\end{lemma}

\begin{proof}
A round starts in a domain state \(z\) and a subset \(S\) of the
path states, called active. Eve chooses an initial domain state at the
start and \(S=I\). A round with \(S\cap F\ne\zero\) loses immediately
for Eve. In any other round the moves are as follows.
\begin{enumerate}
\item Eve chooses a letter and an allowed transition of \(\mathcal R\)
from \(z\) on this letter, specifying both child states. If she
cannot move, she loses.
\item Adam chooses a direction, an arbitrary subset \(S'\) of path
states, and for each \(v\in S'\) a single transition
\(u\xrightarrow{c}v\) of \(\mathcal P\) for the chosen letter and
direction, with \(u\in S\). Here \(c\in\{0,1\}\). The empty subset
is allowed.
\item Play continues from the specified domain child state and \(S'\).
\end{enumerate}
A \emph{trace} is a sequence starting in \(I\) that uses a selected
transition at every round. A state may have several selected
successors or none. Each active state has a unique selected history
back to the start. Eve wins an infinite play if at least one of the
following holds.
\begin{enumerate}
\item The domain state sequence satisfies its parity condition.
\item Some infinite trace uses infinitely many weight-one transitions.
\end{enumerate}

\step{From Eve to arbitrarily large costs}
Fix a winning strategy and a number \(k\). Unfold its choices in both
directions, resolving Adam's other choices by the following rule.
Keep exactly the states whose minimum cost on the current prefix is
at most \(k\). At each child choose one incoming transition attaining
its minimum for each retained state. This is legal since all weights
are nonnegative. At the root set all initial costs to zero.

On any branch, the sum along every selected trace up to any round
is the actual minimum for its endpoint. This follows by induction
because the chosen predecessor also has its minimum realized.
In particular no infinite trace has infinitely many positive steps.
Thus all branches satisfy domain parity. The choices form one tree
and one run, since Eve moves before the direction is chosen.
No active set meets \(F\), so this tree belongs to \(R\) and has
\(h(T)>k\).

\step{From Adam to a uniform bound}
Fix a winning strategy for Adam with the stated \(J\). In any
compatible history, no finite selected trace can contain more than
\(lJ\) positive steps. Otherwise, just before two of these steps,
both the round-start configuration and the trace state coincide.
Eve can repeat the intervening moves forever. Adam's strategy
repeats its replies, and the selected transitions in the repeated
segment concatenate to a trace with a positive step in every copy.
All rounds of this segment are legal. Even if the original history
ended by hitting \(F\), both ends of the repeated segment precede
a positive step. This contradicts Adam's winning strategy.

Now let \(T\in R\). Follow the letters and one accepting domain run
against Adam's strategy. Infinite play would satisfy domain parity.
Hence an active final state must be reached. Following its selected
predecessors back to the root supplies a successful path of cost at
most \(lJ\). This direction uses no optimality of Adam's selections.

\step{Finite memory and running time}
The second infinite-play condition is recognized by a nondeterministic
B\"uchi word automaton of \(O(l)\) states. Guess a trace, remembering
whether its last transition was positive. Determinization by
\cite[Theorem 3.10]{Piterman} costs \(2^{O(l\log(l+1))}\) states and
\(O(l)\) priorities. Combine the two parity conditions as a Muller
condition on \(p+O(l)\) events, one for each priority in the two
disjoint lists. A round reports its two events in a fixed order.
The latest appearance record construction \cite{Thomas} gives
\(2^{O((p+l)\log(p+l+1))}\) memory states and \(O(p+l)\) priorities.
One can also see this directly by maintaining a permutation with
the most recent event first. On reading the event in position \(i\),
output priority \(2i\) if the first \(i\) events form a winning set,
and \(2i-1\) otherwise, then move the event to the front. Eventually
the largest position seen infinitely often is the number of recurrent
events, and its prefix is precisely their set.

Positional determinacy of the resulting parity game yields the stated
bound on \(J\), including the active set. The choices of predecessor
maps use at most \((2l+1)^l\) possibilities per direction. The arena
has size at most \((L+2)^{O(1)}2^{\mathrm{poly}(l+p)}\). A parity game
on \(V\) vertices with \(j\) priorities can be solved in time
\(V^{O(j+1)}\), for instance by the recursive attractor algorithm
of \cite{Zielonka}. This proves the claimed time bound.
\end{proof}

\begin{example}[Why the predecessor must be selected]\label{ex:pred}
Start in both \(u\) and \(v\). On a repeated letter allow
\(u\to u\) at cost one, \(v\to v\) and \(v\to u\) at cost zero.
The minimum at \(u\) is always zero. Keeping all incoming edges
would nevertheless permit the trace staying at \(u\) forever with
infinite cost. Selecting \(v\to u\) at each round eliminates this
spurious trace and keeps every minimum. The direction of choice
also matters. The player writing the tree cannot choose which
cheap paths to ignore.
\end{example}

\subsection{The cost of deciding existence}\label{sec:boundgame}

\begin{proof}[Proof of Theorem~\ref{th:elementary}]
For one agent use Section~\ref{sec:zero}. Suppose \(n\geq2\).
Follow Section~\ref{sec:distance}, then apply the construction of
Appendix~\ref{sec:walks} to the resulting two-way walks.
Proposition~\ref{prop:cost} and \eqref{eq:height-cost} show that
the finite losses are bounded precisely when the path costs
\(h\) are bounded on the decorated domain \(R\).
The maximization over all order labels in the appendix is essential
to this equivalence. By Lemma~\ref{lem:select}, boundedness is the
winning region of Adam at the initial position. If the domain is
empty the bound is vacuous. Otherwise in the bounded case the
finite losses are at most
\begin{equation}\label{eq:finalbound}
                        (2q+2)^{lJ+1}.
\end{equation}
Indeed, for each fixed input with its strategy marks, maximize over
the orders to get height at most \(lJ\), then recover the total cost
by~\eqref{eq:height-cost}. Corollary~\ref{cor:stabilize} gives an
interpolant \(A_k\) at the index in~\eqref{eq:finalbound}.

The walking and path machines have \(q,l\leq\exp_1(\mathrm{poly}(s))\)
states. The domain automaton can be built with
\(N\leq\exp_2(\mathrm{poly}(s))\) states and
\(p\leq\exp_1(\mathrm{poly}(s))\) priorities by
\cite[Theorem 7]{Vardi}, as detailed in Appendix~\ref{sec:walks}.
The explicit alphabet and transition tables of both machines have
at most doubly exponential size. Consequently the game runs in time
\(\exp_2(\mathrm{poly}(s))\), since raising a doubly exponential number
to a singly exponential power still gives a doubly exponential bound.
Also \(J\leq\exp_2(\mathrm{poly}(s))\), so \eqref{eq:finalbound} is at
most triply exponential. This is a bound on modal depth.
The matching time lower bound for existence is Theorem~\ref{th:hard}.

To minimize the depth after a positive answer one may enumerate the
strongest rank-\(r\) consequences \(U_r\) using
Corollary~\ref{cor:finite} and test them by Theorem~\ref{th:verify}.
The first success has minimum depth by the projection criterion.
The decision time does not include printing the formula.
\end{proof}

\begin{theorem}[Three outcomes]\label{cor:decision}
For a fixed family, distinguish the following three mutually exclusive
outcomes in \(\mathsf{2EXPTIME}\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is no uniform interpolant in the original language.
\item A uniform interpolant exists, but no original formula defines
      \(\mathcal E_\varphi\) on all models.
\item An original formula defines \(\mathcal E_\varphi\) on all models.
\end{enumerate}
Testing either (i) or (iii) is \(\mathsf{2EXPTIME}\)-complete
for every family with a crossing pair. The middle case is also \(\mathsf{2EXPTIME}\)-complete
in \(\Sf\) for any crossing pair, and in the two directed classes
whenever two crossing groups have a named common superset.
In the directed classes it is impossible when the graph on the agents
is a forest.
The hardness statements hold with one hidden letter at input depth
at most two.
\end{theorem}
\begin{proof}
For one agent the third outcome always holds. Suppose \(n\geq2\).
Use Theorem~\ref{th:elementary} for (i).
For (iii) run exactly the same game, this time with \(D_+\) in place
of \(D_\pm\). To see why, first observe that a defining formula must
be a uniform interpolant, hence equivalent to some \(A_k\) by
Theorem~\ref{th:fixed}. Conversely, every point in the projection
satisfies every \(A_j\). Therefore the third case holds precisely
when, for some \(k\), every point outside the projection fails \(A_k\).
For each fixed \(k\) a counterexample can be taken countable by the
submodel argument of Theorem~\ref{th:verify} with \(\psi=A_k\).
By Proposition~\ref{prop:regular} the desired bound is thus a bound
on \emph{all} losses on \(D_+\), including infinite ones. The first
inequalities of Proposition~\ref{prop:cost} and the game construction
apply unchanged. Dropping the backward well-foundedness test has no
cost. Neither decision constructs the possibly much larger \(A_k\).

Theorem~\ref{th:hard} gives the two general lower bounds since its
two alternatives are (iii) and (i), and deterministic time is closed
under complement. The impossibility statement
is Theorem~\ref{th:forestprojection}. For the stated lower bounds
for (ii) let \(\eta\) be the hard input and let \(\rho\) be the
fixed formula of Proposition~\ref{prop:ray}, with the modifications
after Theorem~\ref{th:analytic} for the given family. In the case
of a proper superset \(Z\) give the additional agents of \(Z\)
universal relations in the ray example. Use the same hidden letter in both and
disjoint visible alphabets. Take a fresh visible selector \(h\) and
form
\[
                        (h\land\eta)\lor(\neg h\land\rho).
\]
In case (iii) for \(\eta\), the same guarded disjunction of its
interpolant and the ray interpolant is uniform. This follows by
applying uniformity to \(h\to\chi\) and \(\neg h\to\chi\) separately.
Its projection is undefinable, since assigning \(h\) and the extra
visible letters constantly false would give a definition for the ray.
In case (i) for \(\eta\), a uniform interpolant for the disjunction
would give one for \(\eta\) by setting \(h\) constantly true and
the extra visible letters constantly false. Indeed, the disjunction
entails \(h\to\chi\) for each visible consequence of \(\eta\)
with the fresh letters avoided by renaming. Substitution then gives
all those consequences, and the specialized formula follows from
\(\eta\). For the projection argument, constant extra valuations
can always be copied to a witnessing model. This proves the claimed
reduction.
\end{proof}

\begin{cor}[Size of a uniform interpolant]\label{cor:size}
Let \(s\) be the input length for a fixed family. If a uniform
interpolant exists, one can take a circuit of size at most
\(\exp_3(\mathrm{poly}(s))\) or a formula tree of size at most
\(\exp_4(\mathrm{poly}(s))\). In the third case the same bounds
hold for a definition of the semantic projection.
\end{cor}
\begin{proof}
In the one-agent case enumeration of types suffices. For \(n\geq2\)
one layer of~\eqref{eq:approx} uses at most
\(M=\exp_1(\mathrm{poly}(s))\) gates and wires, including the expanded
local tests, if an occurrence of a preceding layer output counts as
one reference. A circuit for \(A_k\) costs at most \((k+2)M\).
In a tree, increasing \(M\) by a constant factor if necessary, the
size is at most \(M^{k+2}\). In either game a positive answer gives
\(k\leq\exp_3(\mathrm{poly}(s))\). Substitution proves the bounds.
\end{proof}

The proof separates two increases in size. The conversion from height
to walk length in~\eqref{eq:height-cost} may cost one exponential in
the depth estimate. Printing shared subexpressions at all their uses
may cost a further exponential. Theorem~\ref{th:trees} shows that the
latter phenomenon can be intrinsic to the formula, even when its
depth can be determined exactly.

\begin{cor}[Testing a richer proposed answer]\label{cor:verifyfull}
For an input in either base language all four decision problems,
existence and verification for uniformity and for definability
on all models, have the same \(\mathsf{2EXPTIME}\) upper bound
if arbitrary common knowledge is admitted in the output and in
the test consequences. All four are complete for that class in
the crossing case.
\end{cor}
\begin{proof}
Existence for uniformity is unchanged by Theorem~\ref{th:restore}.
A definition of the projection would be uniform, hence equivalent
on all models to the base interpolant by that theorem. Thus existence
for definability is unchanged as well.

For verification of uniformity, first require existence and
\(\varphi\Sat\psi\). In the test of Theorem~\ref{th:verify} use
\(R_\psi\cap D_\pm=\zero\). This checks that the proposed answer
entails every \(A_j\), since a failure at a fixed \(j\) has a finite
witness also in the richer language. By stabilization the proposed
answer implies the base interpolant, and the converse follows from
extended uniformity of that interpolant. For definability, use
\(D_+\) and the countable restriction in Theorem~\ref{th:verify}.
For subformulas of \(\psi\) with unrestricted common
knowledge include the argument of each test among the formulas
being preserved, then choose finite paths to witnesses of false
tests as before. In the automata each common knowledge program
now continues with the check of its argument at the endpoint.
The number of subformulas and priorities is still within the same
bound. For one agent first replace \(C^*\) by the individual box.
Hardness again follows from Theorem~\ref{th:hard}.
\end{proof}

\section{Open questions}\label{sec:end}

\begin{question}[Minimum depth]\label{q:depth}
Fix a family with a crossing pair and a frame class. In each base
language, does every input of length \(s\) admitting a uniform
interpolant admit one of depth at most \(\exp_2(\mathrm{poly}(s))\)?
\end{question}
Theorems~\ref{th:double} and~\ref{th:elementary} leave a gap between
two and three exponentials. The last exponential enters when we
recover total cost from height in~\eqref{eq:height-cost}. Can the
structure of group walks improve this estimate?

\begin{question}[Tree size]\label{q:size}
Under the hypotheses of Question~\ref{q:depth}, does a formula tree
of size \(\exp_3(\mathrm{poly}(s))\) always suffice for a uniform
interpolant whenever one exists?
\end{question}
A doubly exponential bound on the sufficient approximation index
would answer both questions positively by the construction in
the proof of Corollary~\ref{cor:size}.

\begin{question}[Three agents and three letters]\label{q:three}
In the full three-agent language, what is the largest minimum depth
among depth-two inputs over \(p,q,r\) admitting a uniform interpolant
after forgetting \(p\)?
\end{question}
Appendix~\ref{app:digits} reaches \(430\). Which transitions between
rank-one types can a single hidden bit force?

\begin{question}[Boolean basis]\label{q:basis}
For a single crossing pair, does the tree-size lower bound of
Theorem~\ref{th:pairsize} survive if all binary Boolean operations,
including exclusive or, count as primitives?
\end{question}

\begin{question}[Forgetting and projection]\label{q:projection}
For each of \(\Kf\) and \(\Kd\), which families admit an input with a
uniform interpolant that fails to define the semantic projection?
\end{question}
A named common superset of two crossing groups suffices.
Theorem~\ref{th:forestprojection} excludes forests. The smallest
unresolved case consists of the three singletons and the pairs
\(ab,ac,bc\), without \(abc\).

\begin{question}[Unrestricted common knowledge]\label{q:common}
In the language with \(C^*\), is it decidable whether a given formula
has a uniform interpolant in that language for a specified set of
letters to forget?
\end{question}
Theorem~\ref{th:studer} rules out the general interpolation property.
For individual inputs, an eventuality can require a modal condition
at its endpoint, beyond the visible colour tests of
Lemma~\ref{lem:palette}.

\appendix
\section{The lifting construction in Wang and Fang}\label{sec:source}

This appendix uses the numbering of version 1 of \cite{WF}.
It gives a finite test of the claimed lifting lemma and then identifies
the change of group that causes trouble in its proof. The classification
above is independent of the details of that proof.

\subsection{One canonical formula}

Use \(M_m\) for the model of Proposition~\ref{prop:cross} with
\(A=abc,\ G=ab,\ H=ac\), all nonempty groups named, and no common
knowledge operator. Set \(P=\{p,q\}\). Regard the following types as
canonical formulas in the sense of \cite[Definition 3.7]{WF}, namely
\[
  \delta=\typ P2(M_4,\star),\qquad \gamma=\typ P3(M_4,\star).
\]
Here and below the notation for a type includes its model when needed.
The rank-two truncation of \(\gamma\) is \(\delta\). Literal elimination
in \cite[Definition 3.16]{WF} simply projects a complete canonical
type to the remaining alphabet. Indeed this is true for minterms, and
at each higher level the sets of successor types are projected element
by element, with repetitions immaterial. Hence \(M_4,0\Sat\gamma^p\)
by the rank-three agreement in Figure~\ref{fig:path}.

Now \(\delta\Sat\Phi\Sat XYXY\neg q\), while \(M_4,0\not\Sat XYXY\neg q\).
A model of \(\delta\) bisimilar off \(p\) to \(M_4,0\) would preserve
this last formula. Thus the conclusions of
\cite[Lemmas 5.12 and 5.15]{WF} fail for \(k=1\). This argument does
not presuppose the converse of \cite[Proposition 3.5]{WF}.

In fact the very same \(\delta\) lacks a uniform interpolant. For every
even \(m\geq2\) the rank-two \(P\)-type of \(\star\) is unchanged.
The rank-one types in the universal \(a\)-row are those of \(\star\),
the last path point, its predecessor, and the remaining path points.
The final edge always has label \(c\), and no earlier point other
than the predecessor sees \(q\) by \(b\) or \(c\). All other groups
at \(\star\) see only \(\star\). For any proposed depth \(r\), choose
even \(m>r\) and repeat the proof of Proposition~\ref{prop:cross}
with \(\delta\) in place of \(\Phi\).

\subsection{A back step with a different agent}

In the construction of \cite[Lemmas 5.11 and 5.14]{WF} set its three
parameters \(k=d=h=1\), take \(\mathcal X=\mathcal A=\{a,b,c\}\),
\(\xi=\gamma\), and use \((M',s')=(M_4,0)\).
The following choices meet the conditions in the printed construction.
\begin{enumerate}
\item In Step 1 choose \(\mathcal B=\{a\}\), \(t'=0\),
\(\eta_t=\zeta_t=\delta\). These are \(a\)-successor types of the
two input formulas. The point \(0\) satisfies their projection. This
gives \(t\in T^*_{\{a\}}\) with \((t,0)\in\rho\).
\item In Step 2-1 take \(\mathcal C=\{a,b\}\), \(u'=1\). Thus
\(\mathcal C_1=\{a\}\), \(\mathcal C_2=\{b\}\). Take
\(\eta=\delta\) and \(\zeta=\typ P2(M_4,1)\). The truncation condition
holds since \(\star\) is its own \(ab\)-successor. The required
\(b\)-successor lists coincide since \(\eta=\eta_t\). The projected
rank-one types agree since \(1+1<4\). Step 2-1 adds a fresh \(u\)
to \(T^*_{\{a\}}\), a \(b\)-edge from \(t\) to \(u\) and the pair
\((u,1)\) to \(\rho\). Step 3 supplies the \(a\)-edge.
\end{enumerate}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.7cm,y=1cm,
 v/.style={draw=ink,circle,inner sep=1pt,minimum size=7.6mm},
 arr/.style={-{Stealth[length=2mm]},thick}]
 \node[v] (t) at (0,1.35) {\(t\)};
 \node[v] (u) at (1,1.35) {\(u\)};
 \node[v,dashed,draw=brick,text=brick] (v) at (2,1.35) {\(?\)};
 \node[v] (x) at (0,0) {\(0\)};
 \node[v] (y) at (1,0) {\(1\)};
 \node[v] (z) at (2,0) {\(2\)};
 \draw[arr,sea] (t) -- node[above]{\(ab\)} (u);
 \draw[arr,brick,dashed] (u) -- node[above]{\(ac\)} (v);
 \draw[arr,sea] (x) -- node[below]{\(ab\)} (y);
 \draw[arr,sea] (y) -- node[below]{\(ac\)} (z);
 \foreach \a/\b in {t/x,u/y} \draw[ink] (\a)--node[right]{\(\rho\)} (\b);
 \draw[dashed,brick] (v)--node[right]{\(\rho\)} (z);
 \node[anchor=east,text=ink] at (-.22,1.35) {\small construction};
 \node[anchor=east,text=ink] at (-.22,0) {\small \(M'\)};
\end{tikzpicture}
\caption{The dashed step is required by the back condition for
\((u,1)\) and the group \(ac\). Only the relevant edges are shown.}
\label{fig:gap}
\end{figure}

Consider \(1R'_{ac}2\). The back argument in
\cite[Appendix, Lemma A.7]{WF}, in the mixed case for a point created
in Step 2-1, requires a Step 1 predecessor for \(u\) using the
\emph{current} outside group \(\mathcal C_2=\{c\}\).
The construction of \(u\) supplies one only for \(b\).

More explicitly, Step 2-1 starts only at points created in Step 1,
and its targets are fresh. Step 2-2 joins successors for the same
agent. It gives \(u\) no distinct old \(c\)-neighbour, even with the
loops added in the \(\Sf\) version. Step 3 cannot do so since
\(c\notin\{a\}\). The new \(c\)-neighbours attached to \(u\) in
Steps 5 and 6 are outside its \(a\)-row. Thus the construction provides
no \(ac\)-successor of \(u\) paired with \(2\). Figure~\ref{fig:gap}
shows why the repetition of this change of group is relevant to the
depth problem.

\section{A larger range over a fixed alphabet}\label{app:digits}
Here we prove Theorem~\ref{th:430}, using the same two overlapping
pairs \(ab,ac\) as in Section~\ref{sec:hidden}. Let \(X=[ab]\)
and \(Y=[ac]\).

\begin{proof}[Proof of Theorem~\ref{th:430}]
\step{Six possibilities per colour}
For a step \(D=X\) use the inner relation \(ab\) and the outer
relation \(b\). For \(D=Y\) use \(ac,c\). Write \(\widehat D\) for the
dual diamond of the inner box \(D\). At each colour \(L\) read one digit
according to the following mutually exclusive cases. In the last two
rows it is the \emph{outer} occurrence of \(p\) that is tested.
\[
\begin{array}{ccl}
 \toprule
 \text{Digit}&\text{Inner \(L\)-point}&\text{Outer \(L\)-points}\\
 \midrule
 0&\text{absent}&\text{none}\\
 1&\text{absent}&\text{nonempty, all unmarked}\\
 2&\text{absent}&\text{nonempty, all marked}\\
 3&\text{absent}&\text{both marked and unmarked}\\
 4&\text{present}&\text{all unmarked}\\
 5&\text{present}&\text{some marked}\\
 \bottomrule
\end{array}
\]
Here marked means satisfying \(p\). The full digit vector is tested by
a depth-one formula \(T\). Its visible test \(\overline T\) keeps
only absence, outer presence alone, or inner presence. Both tests
are invariant under the inner step by~\eqref{eq:rows}.

\step{A directed graph}
Use two copies of the colours. A vertex \((L,D)\) indicates that
the next step uses \(D\). For every digit vector let \(S\) be the
colours with digit 5. When \(|S|=2\), orient the pair in one direction
for \(X\) and in the opposite direction for \(Y\). When \(|S|\geq3\),
use a directed cycle through \(S\) for each modality. Every resulting
arrow \(L\to L'\) for \(D\) gives an edge
\[
               (L,D)\ \longrightarrow\ (L',D')
\]
labelled by that digit vector, where \(D'\) is the other modality.
There are no other edges. For each fixed \(D,T\) the arrows have
distinct destinations, no loops and no opposite pair.

For \(|S|=2\) take the orientations for \(X\) in increasing colour
order. Pair contributions then balance at each vertex by reversal
for \(Y\). Cycles contribute equally in both directions at each vertex.
For \(v\geq4\) the undirected graph is connected, since for each triple
we can take the same cyclic order in the two layers, obtaining a
six-cycle through both copies of all three colours. For \(v=2\)
there is just one component with edges. Hence an Euler circuit
through all edges exists. Their number is \(\mathfrak b_v-2\), by choosing \(S\)
and then choosing the other digits from \(0,\dots,4\).

\step{Forcing a direction}
Start the circuit at a vertex \((L_1,Y)\) with outgoing edges.
Prepend one \(X\)-step from \(L_0=L_1\) to \(L_1\) with digit 5 at
\(L_1\) and zero elsewhere. Retain the first \(l=m-1\) steps of this
list, with modalities \(D_i\), destination colours \(L_i\) and tests
\(T_i\). For the next modality \(D_{l+1}\) let \(T_*\) have digit 5
at \(L_l\), digit 4 at one other colour, and zero elsewhere. These
two special vectors differ from each other and from every circuit
vector.

Use the depth-one formulas
\begin{align*}
 W_i&=T_i\land D_i\big(p\to (L_{i-1}\vee L_i)\big)
                   \land\widehat D_i(L_i\land p),\\
 J_i&=W_{i+1}\quad(i<l),\qquad J_l=T_* .
\end{align*}
Our depth-two input and its proposed interpolant are
\begin{align}
 \Gamma&= W_1\land K_a\left(p\to
            \bigvee_{i=1}^{l}(L_i\land T_i\land J_i)\right),
               \label{eq:outerin}\\
 H_{l+1}&=\overline T_*,\qquad
 H_i=\overline T_i\land\widehat D_i(L_i\land Z_i\land H_{i+1})
               \quad(1\leq i\leq l).\label{eq:outerout}
\end{align}
Here \(Z_i\) is a visible consistency test at the junction of \(T_i\)
and \(T_{i+1}\), using \(T_{l+1}=T_*\). For each colour \(L\) at
which one digit is 2 and the other is 1 or 4, include the conjunct
\(\bx{bc}\neg L\). These are precisely the clashes between a demand
that all outer points of a colour be marked and a demand that all
of them be unmarked. The conjunction is \(\top\) when there is
no clash.

Suppose \(W_i\) holds along the chosen path and take its marked
\(L_i\)-witness. This point is in the root's \(a\)-row, and inherits
\(T_i\). If its disjunct has index \(j\) with \(D_j=D_i\), then the
destination and test identify the edge, so \(j=i\). Suppose instead
that \(D_j\ne D_i\). Its outgoing test must have modality \(D_i\)
and the vector of \(T_i\). This excludes \(j=l\) and \(i=1\).
Thus the disjunct requires an edge of the same vector from
\(L_j=L_i\) to a different \(L_{j+1}\). It requires a marked inner
successor of this last colour. The inner row has not changed, so
the box in \(W_i\) forces \(L_{j+1}=L_{i-1}\). This would be the
opposite edge, which was excluded. Hence the witness must satisfy
\(J_i\). At the junction the two prescribed tests imply \(Z_i\)
because the \(bc\)-row belongs to both outer rows. Iteration proves \(\Gamma\Sat H_1\).

\step{Realizing the digits}
Suppose \(H_1\) holds. Pass to the full path tree of
Lemma~\ref{lem:tree} and lift a witnessing path by direct children
with labels \(ab,ac,ab,\ldots\). We may take two copies of each
child, with all its continuations. Projection is still a bounded
morphism. Mark all main targets, leaving the root unmarked.
Process the prescribed vectors at the sources of the successive
steps, including the terminal test at the last target.

At each source there are direct children labelled by the
\emph{outer singleton} \(b\) or \(c\) for this step in every required
outer colour. For digit 2 mark \emph{all} outer
successors of the colour, which may include nodes other than direct
children. For digit 3 mark just one corresponding direct child,
leaving a second unmarked. For digit 5 mark one such child as well.
Digits 0, 1 and 4 need no new marks.

To justify the instruction for digit 2, the outer component on the
path consists of the source and at most its next main target, together
with off-path branches. The preceding and following path edges omit
the outer singleton. In the terminal case there is no next target.
Different steps with the same outer singleton therefore use disjoint
components. More generally, any off-path point projects to a unique closest
point on the main path. For membership in one of these components
this closest point must belong to it too. Hence two outer rows can
intersect only at consecutive steps. At that junction the overlap
of the rows is exactly the \(bc\)-row, by~\eqref{eq:rows}.
The tests \(Z_i\) exclude all conflicts between universal demands.
The separately chosen direct children for digits 3 and 5 belong to
no other prescribed outer component, since their edges carry just
one agent.

Every main endpoint has digit 5 for its colour in the corresponding
vector. Thus the original main marks conflict with no negative demand.
Any outer successor of a digit-2 colour lies outside the root's
\(a\)-row. Otherwise it would be an inner successor, by Euclideanness
for \(a\) when the source is itself an \(a\)-successor, and directly
when the source is the root. The singleton children used for the other
marks also lie outside this row by the tree path criterion. So the
only marked points subject to \(K_a\) are the chosen main targets.
Within each inner row the marked main points have only the permitted
endpoint colours. All the \(W_i\) and the terminal test now hold.
This realizes \(\Gamma\) over the given visible point and proves that
\(H_1\) is a uniform interpolant, of depth at most \(l+1\).

\step{No earlier separation}
Use the two-row frame of Section~\ref{sec:profiles} with the visible
vectors \(\overline T_i\). On the first edge the two endpoints have
the same colour and no other point is needed. On the other edges
the endpoints have distinct colours. Give the first row a last edge
to a point of the additional colour of \(T_*\), in the common
\(a\)-class. Omit that edge on the second row. The visible test
\(\overline T_*\) holds at the end of just the first row.
Every \(bc\)-row at a junction is a singleton of its own colour,
so each \(Z_i\) holds. The first step can also stay at the root,
but the root's \(ac\)-row contains only its own colour. Thus it
fails the next visible test, which requires at least two inner
colours even when \(l=1\). Thereafter each prescribed target is
unique. The first root satisfies \(H_1\) and the second does not.
The equal-index matching from Section~\ref{sec:profiles} gives
agreement to rank \(l\), also for common knowledge. This proves
minimality.
\end{proof}

The intersection \(bc\) has a specific use in the construction.
Ignoring it would allow conflicting instructions for an outer
point occurring in two consecutive rows. The simpler bound
\eqref{eq:interval} needs neither this modality nor a change of frame.

For an explicit conflict name the colours \(0,1,2,3\) and use the
three successive steps
\[
  1\xrightarrow{X}1\xrightarrow{Y}0\xrightarrow{X}1,
  \qquad
  (0,5,0,0),\quad (5,5,2,0),\quad (5,5,1,0).
\]
The two ordinary edges obey the pair orientations. Use the first
row of the preceding construction with the terminal test asking
for additional colour 2. At the middle junction of colour 0 use
\emph{one} outer colour-2 point for both adjacent classes, outside
the main \(a\)-class. All the visible vectors match. The path is forced
as before, and the shared point would have to be both marked and
unmarked. In fact \(Z_2\) is false. This example applies to the
three-step list itself, without requiring that a particular ordering
of the Euler circuit have this prefix.

\section{Size bounds independent of the Boolean basis}\label{app:moreagents}
Here the Boolean basis may include nonmonotone connectives of
fixed arity, with the usual basis still available. We recover
information from the group names alone. This removes the use of
polarity in Theorem~\ref{th:pairsize} and gives a stronger bound
as a function of the exact depth with one further moving agent.

\begin{theorem}[Size with and without sharing]\label{th:trees}
Suppose there are five distinct agents \(a,b,c,d,e\), and the four
groups \(ab,ac,ad,ae\) are named in addition to the singletons.
Other groups may be present. Put \(N=2^u\) and \(L=N2^N\), \(u\geq1\).
There is a depth-two input of tree size \(O(u)\) for which forgetting
only \(p\) has the following costs in each of the six settings.
\begin{enumerate}
\item The minimum depth is \(L\).
\item The minimum circuit size is between \(L\) and \(L\,2^{O(u)}\).
\item The minimum tree size is \(2^{\Theta(L)}\). More precisely,
every interpolant has at least \(3\cdot 2^{L-2}\) leaf occurrences.
\end{enumerate}
In particular the worst-case lower bound is triply exponential in
the input length for tree size, even if the output depth is unrestricted.
\end{theorem}
\begin{proof}
\step{Choosing the next group}
Use the control for the word \(W\) in Theorem~\ref{th:double}.
Replace the two phases in~\eqref{eq:machine} by four tags \(E_i\)
indexed by \(i\in I=\{b,c,d,e\}\), using the four minterms on two
visible letters. Put \(G_i=\{a,i\}\). Use \(b\) for the first step.
Keep \(\Pi\), the marker predicates and the corresponding tests
\(D_i,b^i\) of Section~\ref{sec:control}. The initial requirements are
\[
  \Pi\land D_b\land I_{\rm init}(b^b)
                \land\di{G_b}(M\land E_b\land p),
\]
where \(I_{\rm init}\) denotes the initial predicate. Conjoin
\[
 K_a\bigwedge_{i\in I}\left((M\land E_i\land p)\to
 \left(F(b^i,x)\ \lor\
 \bigvee_{j\in I\setminus\{i\}}\!
     \big(T(b^i,x,b^j)\land D_j\land
           \di{G_j}(M\land E_j\land p)\big)\right)\right).
\]
There are only twelve ordered changes. Gate bits implementing
Boolean circuits are treated as before. In particular at a marked
source only the chosen disjunct needs a true gate computation.

An admissible path begins with \(G_b\), never repeats the preceding
group, and on a step \(G_i\) has \(D_i\) at the source and \(M\land E_i\)
at the target. Lemma~\ref{lem:encode} applies with this change.
Indeed two consecutive groups are incomparable. The path from a
source to any extraneous marked marker contains an edge omitting
the current mover, so the bit vector of that step is read correctly.
The proof of the word criterion gives the visible interpolant
\(\Pi\) conjoined with existence of an admissible path whose binary
word first differs from \(W\) at some position at most \(L\).

\step{Upper estimates}
For each position \(r\) try the allowed next movers. For mover \(j\)
conjoin \(D_j\) with the \(G_j\)-diamond requiring a main target of
tag \(j\) and either a bit different from \(W_r\) or continuation at
position \(r+1\) after mover \(j\). The continuation after \(L\) is
\(\bot\). At the first position only \(b\) is tried. This recursion
has depth \(L\). There are at most four continuation gates per
position and the availability tests can be shared throughout.
The claimed circuit bound follows, as does a tree upper bound
\(O((u+1)3^L)=2^{O(L)}\) by expansion.

\step{A pair of rows for each word}
Take a mover word \(w_1\cdots w_L\) starting with \(b\), in which
each letter differs from the preceding two whenever present. There
are \(3\cdot 2^{L-2}\) choices. Use two rows of positions
\(0,\ldots,L\). Position zero on each row is nonmain. At every
positive position \(r\) put \(M,E_{w_r}\). The second row reads
\(W\), and the first row reads \(W\) with just the last bit changed.
Agent \(a\) is universal. For step \(r\) and each row give \(w_r\)
the class consisting of its two endpoints and one fresh nonmain
marker of every required kind. All marker codes obey the chain in
\(\Pi\). Classes specified for a fixed mover are disjoint.
For each mover pair up all remaining points with their counterparts
in the other row, in two-element equivalence classes. Give any extra
agent the identity. All corresponding points have the same visible
colour except for the two final positions.

An unused mover sees no markers from a main position or a root.
The incoming mover is forbidden by the tag, and in the outgoing
class the only main point of the requested tag is the next one.
Thus admissible paths follow the given row. The displayed interpolant
distinguishes the roots. Assign index \(r\) also to the markers of
step \(r\). Other than universal moves, all steps change the index
by at most one. Corresponding points of index \(i\) agree to rank
\(k\) if \(i+k<L\), by matching corresponding successors or using
the identical target of a universal move. All palettes agree.
This proves the depth lower bound.

\step{Recovering the word from one occurrence}
Take any formula distinguishing the roots. Follow a difference in
truth down its syntax tree at corresponding points, starting at
the roots. At a Boolean node choose a child on which the values
differ. A common knowledge test cannot distinguish points here.
For a group box or diamond there are only the following cases.
\begin{itemize}
\item A universal row or a two-point cross-row pair is identical
at the corresponding points, so cannot distinguish them.
\item An identity step leaves the two points in place.
\item A group with just one mover, possibly accompanied by \(a\),
can use the two corresponding step classes of that mover. There
must be corresponding targets at which its operand differs.
\end{itemize}
These cases exhaust the intersections. Two different step classes
at a point intersect only there. A cross-row pair meets any step
class at that point alone. Intersecting two cross-row pairs gives
the same pair. An extra identity agent forces identity.

Continue to a distinguishing leaf, which must be at the final
position. Read the modalities on the syntax path to this occurrence.
Retain precisely groups of the form \(\{i\}\) or \(\{a,i\}\) for a
mover \(i\), replacing them by \(i\). A retained letter in a
distinguishing evaluation must use a step class, since otherwise
it sees the identical cross-row pair. Compress consecutive equal
letters. Each run uses a single step class, including when a move
stays put or visits a marker. Consecutive runs use incident distinct
steps. Their step indices therefore form a walk from \(1\) to \(L\)
with increments \(+1\) and \(-1\).

The compressed letters determine this walk. Its first two indices
are \(1,2\). At each further step the walk turns back exactly when
the new letter equals the letter two runs earlier, since the two
neighbours of any interior step have distinct letters. Hence every
step index and its letter are recovered, including all \(L\) letters
of \(w\). A fixed leaf occurrence has a fixed syntax path and can
therefore serve at most one word. Counting the words proves the
tree lower bound.
\end{proof}

\begin{cor}[Three moving agents]\label{cor:threeMovers}
The triply exponential lower bound on tree size already holds with
four agents and the pairs \(ab,ac,ad\). More precisely, for the same
\(L\) one may force at least \(2^{\lfloor\sqrt L\rfloor}\) leaves,
still with depth exactly \(L\) and a circuit of size at most
\(L\,2^{O(u)}\).
\end{cor}
\begin{proof}
Use three tags in the preceding construction. The paths used for
the lower bound now require only that \emph{adjacent} letters be
different. Up to the walk on the indices \(1,\ldots,L\), the previous
proof works verbatim. Recovering a turn from the last three letters
can fail. We instead recover the order of the first visits to new
extremes of an integer walk.

Identify \(b,c,d\) with the residues \(0,1,2\) modulo three.
Start a walk \(z_1,\ldots,z_L\) at zero, with increments \(1\) or
\(-1\), and set \(w_i=z_i\bmod 3\). To encode a string of
\(k=\lfloor\sqrt L\rfloor\) bits, use the following rule. For a one
walk directly to one above the maximum visited so far. For a zero
walk directly to one below the minimum. At the \(j\)-th choice
the visited interval has width \(j-1\), so this costs at most \(j\)
steps. Since \(1+k(k+1)/2\leq L\) for the values of \(L\) here,
there is room. Complete the walk to length \(L\) by bouncing between
the last two visited integers, creating no new extreme.

The compressed syntax path of a distinguishing occurrence reads
\[
           w_{r_1},w_{r_2},\ldots,w_{r_t},
   \qquad r_1=1,\quad r_t=L,\quad |r_{i+1}-r_i|=1.
\]
It determines \(z_{r_1},\ldots,z_{r_t}\) uniquely, since the first
integer is zero and each change of residue determines its sign.
The indices may backtrack arbitrarily, but the first visit to any
index precedes the first visit to the next one. Revisits never
set a new extreme. Hence the successive new maxima and minima in
the recovered walk give precisely the encoded bits. A leaf
occurrence can serve only one string. Finally
\(\sqrt L\geq 2^{2^u/2}\), giving the asserted tower height.
\end{proof}

\begin{example}[Reading the choices]\label{ex:records}
The string \(1,0,1\) first gives the integer sequence
\(0,1,0,-1,0,1,2\) and the word \(b,c,b,d,b,c,d\).
A detour from index three to two and back inserts \(1,0\)
after the third integer. It sets no record, so the three choices
are unchanged.
\end{example}

\section{Eliminating movements towards the root}\label{sec:walks}

For a device with \(q\) states, associate to each binary node \(x\)
the following \(q+q^2\) numerical quantities.
\begin{itemize}
\item \(F_i(x)\) is the least cost of a successful walk starting at
\(x\) in state \(i\) and staying in its cone.
\item \(U_{ij}(x)\) is the least cost of a walk starting in the same
way and leaving that cone for the first time in state \(j\) at the
parent. Include the step to the parent in the cost. At the root
these values are infinite.
\end{itemize}
An empty minimum is \(\infty\). We call the symbols \(F_i,U_{ij}\)
goals. The initial goal is \(F_i\) for the initial state.

Each goal \(g\) at \(x\) has a finite list of alternatives of the form
\begin{equation}\label{eq:production}
              c+\sum_{\nu=1}^t g_\nu(xd_\nu),
       \qquad d_\nu\in\{0,1\},\quad c,t\leq q+1 .
\end{equation}
The value is the minimum over finite derivations, which choose an
alternative and recursively derive all listed occurrences. To see the
form of the alternatives, record the visits of a walk to \(x\).
Between visits there is either a local move or a downward move followed
by a child exit, represented by a \(U\)-goal. Finish with a successful
stop, a final departure into a child using an \(F\)-goal, or the
specified upward exit. Repeated visits to \(x\) in the same state can
be removed without increasing cost. Enumerate these local lists with
no repeated state, charging the cost of the local transitions including
departures. Thus there are at most \(2^{\mathrm{poly}(q)}\) alternatives
per local letter, allowing the enumeration of transitions with
identical effect just once. Every derivation describes an actual walk.
Conversely a finite optimal walk yields such a derivation by the
deletion argument applied recursively to its child excursions.

Annotate the input with the goals of value zero at each node. Also
copy the two children's zero-goal lists to each parent, where these
copies can be checked by one downward step. This makes the deletion
of zero goals below a local operation. The
condition that these bits be exact is recognized by a two-way
alternating parity tree automaton of size polynomial in \(q\) and
the local tests. For this check only, use the uncompressed first-step
rules. A local step continues at the same node. A downward step may
lead to a final success in the child or to a conjunction of a child
exit and the remaining task at \(x\). Allow only free moves and
reject an infinite unfolding. This checks finite zero-cost derivability
by finite branching. Use the dual test for its complement. In
particular, the long lists in~\eqref{eq:production} need not be
encoded in the states of the checking automaton.

In~\eqref{eq:production} ignore all children of value zero. Give the
alternative weight one if \(c>0\) or at least two children remain,
and weight zero otherwise. For a finite derivation using the remaining
goals let its height be the maximum sum of these weights on a branch,
including the last alternative. Let \(H_g(x)\) be the minimum height,
taking zero on zero goals and infinity for no finite derivation.
If the original value is \(m_g(x)\), then
\begin{equation}\label{eq:height-cost}
 H_g(x)\leq m_g(x)\leq (2q+2)^{H_g(x)+1}
\end{equation}
on finite values, and finiteness is equivalent.
Indeed, a charged branching with no local cost has a positive
off-branch contribution. This proves the first inequality on every
finite derivation. For the other, restore the ignored zero-cost
proofs. After suppressing free unary vertices there are at most
\(q+1\) children per vertex and at most \(H_g(x)\) charged vertices
on each branch of a minimizing derivation. Each contributes at most
\(q+1\) to the sum. This proves~\eqref{eq:height-cost}.

Add a freely chosen total order on the child-goal pairs at each node.
A one-way path machine in state \(g\) chooses an alternative, pays its
weight and proceeds to its greatest remaining child in this order.
With no remaining child the path succeeds immediately. A zero goal
can succeed for free. Interpret success as a final transition to an
accepting state along either direction. A finite path that succeeds
is thus read along a finite prefix of one branch. The alphabet records
the node label and the direction taken. The number \(l\) of states
is \(O(q^2)\). Write \(h\) for the least cost of a successful path
on any branch, with the order labels held fixed.

For every order, \(h\leq H_{\rm initial}\), by following a minimizing
finite derivation when one exists. Equality is attained by ordering
the children by their true \(H\)-values, breaking ties arbitrarily.
Indeed, at every chosen alternative the parent minimum is at most
its weight plus the maximum of the child minima, using zero for an
empty maximum. Apply this inequality backwards along any successful
finite path. In particular a goal of infinite height cannot lead to
success under this order. Hence the supremum of \(h\) over orders
equals \(H_{\rm initial}\).

The domain of all such decorated trees is a regular language \(R\).
The order bits require only polynomial space in \(q\) at each node.
The checks of the labels and of the two directions of well-foundedness
use a two-way alternating automaton with at most singly exponentially
many states in \(s\). By the conversion of \cite[Theorem 7]{Vardi},
an ordinary nondeterministic parity automaton for \(R\) can be built
within doubly exponential time and size, with only singly exponentially
many priorities. The conversion has an index linear in the original
index. The local tests and the zero-goal check have at most singly
exponential index before conversion. One may serialize and then
contract the finite bit encodings of local letters as in
Theorem~\ref{th:verify}. Explicit enumeration of the letters also works
since the conversion uses a singly exponential number of annotations in
the number of states and priorities, with local transitions evaluated
at the current letter.

\section{A second route to decidability}\label{sec:qualitative}

For existence alone the numerical construction can be replaced
by two standard results on cost automata. We include the reduction to
separate the qualitative result from the quantitative estimates.

For fixed visible and strategy labels \(a,Y\), code a position \((x,t)\)
by the address \(xs_t\), using distinct suffixes of one fixed length.
There is an ordinary MSO test \(\Theta(a,Y,Z)\) asserting that the
positions coded in \(Z\) contain a path from the initial position to
a terminal failure. Use reachability restricted to \(Z\) and require
both endpoints to belong to \(Z\). For an invalid initial choice let
the empty set suffice. Then
\[
             d(a,Y)=\min\{|Z|\mid \Theta(a,Y,Z)\}
\]
by simplicity of a shortest path, counting infinite sets or the
absence of a witness as \(\infty\).

Take a nondeterministic parity automaton for \(\Theta\).
At each node annotate the set of states from which its subtree is
accepted with the \(Z\)-track empty. Correctness is a regular test
and the annotation is unique. On a correct annotation a nondeterministic
\(B\)-co-Büchi cost automaton guesses a finite initial part of a run.
At an active node it can stop if its state is in the annotation or
guess a \(Z\)-bit and a transition. For each child either continue
actively or check membership of the assigned state in the annotation
there and enter an idle state. Require active states to occur only
finitely often on each branch. The active part is finite by finite
branching and all omitted subtrees admit accepting completions.

Charge one on both edges at a marked node or a split with two active
children, and zero otherwise. The \(B\)-cost \(b\) minimizes the
maximum branch charge over accepting runs. If \(d=d(a,Y)\) is finite
then \(b\leq d\leq2^b-1\). For the first inequality retain only paths
to the marks of a minimal witness. Each charged unmarked split on a
branch can be assigned a distinct off-branch mark. For the other
inequality suppress uncharged unary nodes. The remaining charged
nodes have branching at most two with at most \(b\) charges on any
branch. Finiteness of either value implies finiteness of both.

By \cite[extended version, Corollary 14]{CKLV}, based on
\cite[Theorems 3.15 and 4.28]{VB}, this cost has an effectively
equivalent nondeterministic \(S\)-Büchi presentation. Equivalence
means boundedness on exactly the same subsets of inputs. Use the
mixed domination theorem \cite[extended version, Theorem 15]{CKLV}
or \cite[Theorem 4.32]{VB}. It decides whether this \(S\)-cost is
bounded on every subset on which a given nondeterministic
\(B\)-parity cost is bounded. Use a \(B\)-cost zero on the regular
domain of correct annotations with \(a\in D_\pm\) and infinite
elsewhere, leaving \(Y\) free. Proposition~\ref{prop:cost} gives
precisely the existence test. This route uses neither the order
labels nor the game of Section~\ref{sec:tracegame}.

An earlier approach to the quantitative bound used a counter
construction inspired by Manthe \cite{Manthe}. The deposit describes
its text as primarily AI-generated. No result from it is used here.
The two proofs above are independent of that approach.

\section{Reproducible checks}\label{sec:checks}

The electronic supplement contains Python scripts using the standard
library of Python 3.10 or later. Run \texttt{python3 run\_checks.py}
from the \texttt{checks} directory with assertions enabled.
The seventeen suites include the following computations.
\begin{itemize}
\item Partition refinement checks the shared and separate path models
up to length 32, the four-point directed example, and the two-row
witnesses in Section~\ref{sec:finite}. At rank \(430\) the last
model has \(2\,845\) points. Both versions of rank zero give the
same first separation in this model. The two examples from
Theorem~\ref{th:cap} are tested through \(N=80\) with all
three-agent intersections present.
\item Three ways of computing~\eqref{eq:depth} agree for \(120\,760\)
pairs of a labelled laminar family and a depth. The enumeration
covers two through six agents and depths one through twenty. It
also tests~\eqref{eq:triples}. With individual boxes optional,
a second enumeration compares~\eqref{eq:omit} to word optimization
through depth twelve for every forest on at most four agents.
\item For the control in Theorem~\ref{th:double} every first-error
position is tested for \(u=1,2,3,4\). The complete modal rows
are constructed for \(u=1,2\). The larger tests use only the words.
\item Table iteration is checked against Proposition~\ref{prop:exact}
and the prediction for~\eqref{eq:Omega} on all two-world
\(\Kf\) frames of the respective signatures and all valuations of
\(q\). The one-bit sharpness proof of Section~\ref{sec:lower}
is tested on \(176\) partition models with up to \(355\) worlds.
\item The sign construction is checked on all \(256\) length-eight
models. In a product of the two finite transition graphs, reachability
excludes a common signed trace of any length for \(43\,406\)
pairs of record codes. A second product test treats \(141\,326\)
pairs for Appendix~\ref{app:moreagents}. For the one-letter tests
in~\eqref{eq:codefield}, \(1\,762\) field vectors are read back on
\(30\) paired models.
\item The transport equations in~\eqref{eq:beth} and the fixed point
of Example~\ref{ex:recover} are evaluated on all \(1\,024\) two-world
models of the two relations and the visible bit, with arbitrary
relations. The construction of Theorem~\ref{th:restore} is tested on
\(180\) pairs, and the depth gap of Proposition~\ref{prop:linearC}
on \(64\) pairs. For Lemma~\ref{lem:rowrecord}, the record classes
are checked against independently computed rows in \(152\) generated
trees on the \(38\) labelled forests of four agents.
\item For a restricted word domain, the predecessor game of
Lemma~\ref{lem:select} and a direct cycle test agree on all \(729\)
machines of the chosen two-state form, with \(238\) bounded cases.
\end{itemize}
These are finite checks of specific constructions. The supplement
does not implement the full decision procedure. The general claims
rely on the proofs in the text.

\end{document}